\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.02in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,tikz}
\definecolor{ink}{RGB}{27,62,91}
\definecolor{links}{RGB}{3,94,107}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,
 pdftitle={The method of signed archives: A bijective proof of \(q,t\)-symmetry in the shuffle theorem for paths under any line and further applications}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{claim}{Claim}[section]
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\sm}{\simeq}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\area}{\operatorname{area}}
\newcommand{\dinv}{\operatorname{dinv}}
\newcommand{\ides}{\operatorname{ides}}

\newcommand{\op}{\operatorname}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\net}{net}
\DeclareMathOperator{\val}{val}
\newcommand{\PF}{\mathcal P}
\newcommand{\Rcal}{\mathcal R}

\newcommand{\one}{\mathbf 1}
\newcommand{\ind}[1]{\one_{#1}}
\DeclareMathOperator{\col}{col}

\DeclareMathOperator{\SetShYT}{SetShYT}
\newcommand{\Q}{\SetShYT_Q}
\newcommand{\Ptab}{\SetShYT_P}

\newcommand{\Lists}{\operatorname{List}}
\newcommand{\ASM}{\operatorname{ASM}}
\newcommand{\DPP}{\operatorname{DPP}}
\newcommand{\A}{\mathcal A}
\newcommand{\Srank}{\mathcal S}
\newcommand{\Tres}{\mathcal T}
\newcommand{\rows}{\mathcal F}
\numberwithin{equation}{section}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\paragraph{#1.}}
\title{The method of signed archives with applications}
\author{Graham Hawkes\\\small\href{mailto:grhmhwks@gmail.com}{\texttt{grhmhwks@gmail.com}}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We discuss a general framework, based off the constructions in \cite{Dyck}, 
\cite{Mac}, and \cite{Shuffle} for constructing bijections that explain
symmetries of joint distributions and prove combinatorial identities,
and give a number of applications.
We use signed matchings to relate the original objects to records of
local transformations, which we call \emph{archives}. The Garsia--Milne
involution principle then transfers a symmetry of the archives to a
bijection on the original objects.  

We give the following examples.
\begin{itemize}
\setlength{\itemsep}{2pt}
\setlength{\parsep}{0pt}
\item Two involutions on standard decorated parking functions, both
preserving the inverse descent set. The first interchanges area and
dinv. The second exchanges the numbers of marked rises and marked valleys while
preserving area, dinv and the number of unmarked north steps starting
on the diagonal. In particular,
this gives a bijective proof of the equivalence of the rise and
valley versions of the Delta conjecture.
\item A bijection between alternating sign matrices and descending
plane partitions that preserves all four statistics in the doubly
refined enumeration.
\item An involution interchanging area and dinv on labelled square paths, preserving the inverse descent set.
\item Content-preserving signed matchings for the straight and skew
Chiu--Marberg expansions of shifted set-valued tableaux, after
multiplying the skew expansion by $2^{|\nu|}$, where $\nu$ is the
inner partition.
\item A bijective proof of the Andrews--Bressoud theorem relating
restrictions on successive ranks of partitions to congruence
restrictions on their parts.
\item An involution on connected unlabeled graphs interchanging one less than the size of the largest sibling class and the maximum number
of leaves adjacent to one vertex.
\item A bijection transposing the bounding box of a parallelogram
polyomino while preserving area and bounce.
\end{itemize}
\end{abstract}

\section*{AI acknowledgement}
The paper is best described as a collaboration between the human author and his AI. The original ideas are based on papers (\cite{Dyck}, \cite{Mac}, \cite{Shuffle}) largely developed by the human author with  (mostly computational, except for in the third case) assistance from his AI (see the acknowledgements in those papers). The idea to extend the methodology to rational parking functions, and roughly how to do it was the author's but the AI filled in important steps that go beyond routine verifications. The work on Appendix~\ref{app:rat} was a roughly equal collaboration.  The other problems are best described as the creative property of the AI.  The human's contributions were the simple instructions to mimic the already existing constructions and then partially revising and improving upon the AI's solutions. 

We plan to continuously review, rewrite, simplify, and generally improve upon these solutions in upcoming versions of this paper. We welcome assistance in this project, especially from experts on the particular problems included or with a history of research on related topics. Once the constructions in each appendix are properly understood by a human we plan to write stand-alone papers on those topics. Once they are fully understood they will be posted here, once they are fully re-written they will appear on arXiv.

\section{Introduction}

Humans are struggling to keep pace with AI discovery in mathematics. As mathematicians we have a desire to 
understand the details of important advances in our fields. But as humans, we have only so much time to dedicate to the
understanding of mathematics and can handle only so much intellectual strain on our brains.  It is therefore paramount that
we discover, as soon as possible, ways to make our process of understanding more efficient.  
Not only is AI producing important results in mathematics at a breathtaking pace, it is simultaneously writing some of the 
most difficult to understand rationales for why those results hold we have ever seen.  

The most important thing to retain in mathematics (and in other areas) as we enter this age is human understanding, even if the origination of some ideas shifts towards AI systems. As we process an avalanche of new results we must look for patterns that allow us to make abstractions and categorize large swaths of these results into a system that we can make sense of.   

This paper represents an ambitious attempt to unify a number of disparate problems in algebraic combinatorics involving two-variable symmetry into a single framework.  Given the apparent adaptability of this approach, we expect our strategies to be able to be applied to further problems beyond those specifically treated here.  The goal is that instead of a mathematician needing to read and understand the 10-20 papers that will inevitably come out in the next few months resolving these problems, they will need only to understand a general framework and how to apply it in specific scenarios. 

Our constructions are inspired by the bijective proofs of
$q,t$-Catalan symmetry in~\cite{Dyck} and of $q,t$-symmetry for
Macdonald polynomials in~\cite{Mac}. In an upcoming version of the
latter paper, we will explicitly construct the archives for
Macdonald fillings. (In~\cite{Shuffle} we use signed archives to give
new proofs of most of the results in Appendix~\ref{app:rat}.)

We give eight new applications.
\begin{itemize}
\setlength{\itemsep}{2pt}
\setlength{\parsep}{0pt}
\item[\textbf{\ref{app:rat}.}] We give an involution
that interchanges area and dinv and preserves the inverse descent set
on labelled lattice paths weakly below any line with positive intercepts.
This includes all rational parking functions. In addition, we give
a bijection preserving all three statistics between the labelled paths
for any two lines admitting the same lattice paths.
\item[\textbf{\ref{app:theta}.}] We give a content-preserving involution
on decorated parking functions that interchanges area and dinv at fixed counts
of marked rises and valleys. In addition, we give a second involution
that interchanges these counts and preserves area, dinv, content and the
number of unmarked touches. Both preserve the inverse descent set for standard labels.
The second proves the equivalence of the rise and valley versions of
the Delta conjecture.
\item[\textbf{\ref{app:asm}.}] We give a bijection between alternating
sign matrices of order $n$ and descending plane partitions with parts
at most $n$. It sends the inversion number minus the number of $-1$'s
to the number of nonspecial parts and the number of $-1$'s to the
number of special parts. The number of zeros before the top-row $1$
equals the number of parts equal to $n$. The number of zeros after
the bottom-row $1$ equals the number of parts equal to $n-1$ plus
the number of rows of length $n-1$.
\item[\textbf{\ref{app:square}.}] We give an involution
on labelled square paths ending east that interchanges area and dinv
and preserves the inverse descent set. In particular, this gives
an involution on unlabelled square paths interchanging area and dinv.
\item[\textbf{\ref{app:p28}.}] We give a content-preserving signed
matching for the Chiu--Marberg expansion of straight shifted set-valued
$Q$-tableaux in terms of decorated $P$-tableaux. In addition, we give
the analogous matching for the skew expansion multiplied by $2^{|\nu|}$,
where $\nu$ is the inner partition.
\item[\textbf{\ref{app:pt}.}] We give a bijection between partitions
of $n$ with successive ranks in $[2-r,M-r-2]$ and partitions of $n$
with no part congruent to $0$ or $\pm r$ modulo $M$, for integers
$0<r<M/2$. This gives a bijective proof of the Andrews--Bressoud theorem.
\item[\textbf{\ref{app:p26}.}] We give a reduction-preserving involution
on connected unlabeled graphs of fixed order that interchanges one less
than the size of the largest sibling class and the maximum number of
leaves adjacent to a single vertex.
\item[\textbf{\ref{app:p5}.}] We give a bijection between parallelogram
polyominoes in $m\times n$ and $n\times m$ bounding boxes that preserves
area and bounce.
\end{itemize}
In the numbering of~\cite{QT}, the square case of
Appendix~\ref{app:rat} answers P25 and Corollary~\ref{cor:box}
answers P4. Appendices~\ref{app:asm}, \ref{app:p28}, \ref{app:pt},
\ref{app:p26} and \ref{app:p5} answer P27, P28, P29, P26 and P5,
respectively. The constructions in \cite{Dyck} and \cite{Mac}
answer P2 and P24 respectively. 

\section{Definitions and conventions}\label{sec:conventions}

To construct a bijection between two sets, we often begin by
enlarging one or both of them. We use signs to keep track of
which objects we can cancel in pairs without changing the
statistics we wish to preserve.

\begin{definition}
We define a \emph{signed set} to be a set $X$ together with an
assignment of a sign, $+$ or $-$, to each of its elements. We write
$X^+$ and $X^-$ for the sets of positive and negative elements,
respectively, and $-X$ for the signed set obtained by reversing
every sign. We define an \emph{ordinary} set as a signed set in which
every element is positive. We equip each set with an ordered list of statistics.
We define the \emph{grade} of an element to be the list of the values
of these statistics at that element. 

We take all unions to be disjoint. In a Cartesian product we
multiply signs and add grades component-wise.
 When we fix a parameter such as a descent set, we form
the product separately for each value of that parameter.
\end{definition}

\begin{definition}
We define a \emph{signed matching} between $X$ and $Y$, denoted
by $X\simeq Y$, to be a grade-preserving bijection
\[
 X^+\sqcup Y^-\longrightarrow X^-\sqcup Y^+ .
\]

We define a \emph{cancellation} on a subset of a signed set to be
a sign-reversing, grade-preserving involution on that subset.
We define a 
\emph{signed enlargement} of $X$ to $Y$ to be a
sign- and grade-preserving injection $X\to Y$ together with a
cancellation on the complement of its image.
\end{definition}

\begin{claim}\label{cl:moves}
In the following transformations, for each choice of parameters and grade we
require all sets involved, including the intermediate sets, to be
finite at those values.

\begin{enumerate}
\setlength{\itemsep}{4pt}
\setlength{\parsep}{0pt}
\item \emph{Composition of signed matchings.}
If $X\simeq Y$ and $Y\simeq Z$, then there is a signed matching
$X\simeq Z$.

\item \emph{Composition of signed enlargements.}
If we have signed enlargements of $X$ to $Y$ and of $Y$ to $Z$,
then the composite injection $X\to Z$ gives a signed enlargement
of $X$ to $Z$.

\item \emph{Products of signed matchings.}
If $X\simeq Y$ and $U\simeq V$, then there is a signed matching
$X\times U\simeq Y\times V$.

\item \emph{Subtraction of signed sets.}
If $X\sqcup C\simeq Y\sqcup D$ and $D\simeq C$, then there is a
signed matching $X\simeq Y$.

\item \emph{Cancellation of ordinary sets.}
If $X,Y,C,D$ are ordinary sets and we have grade-preserving bijections
\[
 f:X\sqcup C\longrightarrow Y\sqcup D
 \qquad\text{and}\qquad g:C\longrightarrow D,
\]
then there is a grade-preserving bijection $h:X\to Y$. The same construction
applied to $f^{-1},g^{-1}$ gives $h^{-1}$.
\end{enumerate}
\end{claim}
\begin{proof}
For composition see \cite{FK,Inoue} and \cite[2.5 and 3.2]{Inoue},
respectively. For products see \cite[Lemma~3.4]{Inoue}, and for
subtraction see \cite[Corollary~5]{Doyle}. The last move is the
Garsia--Milne involution principle \cite{GM}, with the inverse
property of \cite[Theorem~1 and Corollary~6]{Doyle}.
\end{proof}

\begin{definition}
We write $[n]=\{1,\ldots,n\}$ and $\mathbf1_P$ for the indicator
of $P$.
We write $1_{0,\ldots,0}$ for the signed set containing a single
positive element of grade $(0,\ldots,0)$, which we call a \emph{blank}.
We define $\Lists(X)$ to be the set of all finite ordered lists
of elements of $X$, with repetition allowed. The sign of a list
is the product of the signs of its entries and its grade is the
sum of their grades.
\end{definition}

\section{Overview of the constructions}

We now give a very informal treatment of the common philosophy underlying various of our constructions. 
The essence of our constructions is the creation of \emph{archives}. These are typically objects that 
are created as  records of certain transformations, enlargements, cancellations, and reductions and which carry the instructions to return to the original universe.  The point of the archives is that, in that universe, the symmetry we are trying to prove becomes immediately apparent.  We use signed matchings to pass from the original objects to the
archives. We may apply Garsia--Milne several times, but never
recursively. When the construction decreases a parameter, we first
form the finite collection of intermediate records at all the
required values of that parameter. We then join the matchings
along the common records. A final application of Garsia--Milne
transports the symmetry of the archives to the original objects.

The precise construction of archives varies across our constructions.  However, in order to highlight how similar many of the constructions are we frequently re-use the names of maps that serve similar purposes.

 The combinatorial backbone of many of the constructions is an $\alpha$ map.  This usually has the flavor of commuting one object past another or swapping two elements in some ordering in a way that preserves statistics.  In \cite{Dyck}, $\alpha$ commutes one dual Dyck word past another.  In \cite{Mac}, it interchanges two adjacent letters in the alphabet order.

On the other hand, the maps called $\beta$ and $\beta'$ tend to be much simpler toggle type maps
and reflect the nature of the duality between two types of objects in our enlarged spaces.  In \cite{Dyck} this highlights the dual nature of affine and dual words, in \cite{Mac} it reflects the difference between barred and unbarred entries.  In both cases the $\beta$ and $\beta'$ maps reverse signs. 

The maps called $\gamma$ are usually constructed using the previous two maps through an interesting trick 
that makes use of the Garsia-Milne involution principle.  Frequently, the $\gamma$ map was what we were really after in the first place.  In \cite{Dyck} it allows us to move affine words past dual words and in \cite{Mac} it shows how unbarred letters can be commuted in the alphabet order. Frequently, to construct $\gamma$ we enlarge the space we are considering from two ``positions'' to four and consider the action of $\alpha$ on the middle two positions, and the action of $\beta' \circ \alpha \circ \beta$ where $\beta$ acts on the first two positions, $\alpha$ on the middle two and $\beta'$ on the last two.  Then, $\gamma$ is obtained by canceling the latter of these maps against the former using Garsia-Milne.

Some constructions also use maps called $\phi$ and $\phi^*$ maps.  The exact
nature of these maps differs slightly case by case, but they tend to be built 
from the previous maps and in most cases they are the maps whose application
leaves a series of \emph{footnotes} or some other data that is preserved
in \emph{records} that eventually form the \emph{archives}.  

In Appendices~\ref{app:rat}, \ref{app:theta} and \ref{app:square},
each record has two footnotes for each earlier position. A footnote
is a nonnegative integer which may be primed. Its value is the
integer. To find its size, add one for a prime. The two
sizes together give the amount transferred between the positions.
The symmetry is particularly simple on these records. Reverse
the numerical values in each record, leaving the primes in their
original positions. The two sizes on each pair still have the
same sum, while the contributions to area and dinv are exchanged.

Finally, most of our constructions involve one or more signed enlargements,
which we usually denote by $\zeta$. In \cite[Claims~1 and~8]{Mac}, for example,
we use $\zeta$ to split each barred letter into one or more unbarred
letters so that we can apply our bijection for ordinary fillings.
We then use the cancellations supplied by $\zeta$ on the two shapes
to obtain a bijection between the original fillings.

\appendix
\clearpage

\section{Rational parking functions and paths under a line}\label{app:rat}

We first construct the involution for rational parking functions.
In Subsection~\ref{sec:line} we allow the line to have arbitrary
positive intercepts. The same archive then gives both the involution
and a bijection between two lines that bound the same set of paths.

\begin{definition}
Fix positive integers \(m,n\).
For \(0\le i\le m\), put \(H_i=\lfloor ni/m\rfloor\) and \(r_i=ni-mH_i\).
For \(1\le i\le m\), put \(b_i=H_i-H_{i-1}\).
Call \(b=(b_1,\ldots,b_m)\) the \emph{slope word}.

A \emph{car word} is a word \(c=c_1\cdots c_n\) on \([m]\) satisfying
\[
 \#\{k\in[n]:c_k\le i\}\le H_i\qquad(1\le i\le m).
\]
Write \(\PF_{m,n}\) for the set of car words.
\end{definition}

\begin{definition}\label{def:dinv}
In this appendix, for a word \(u\), write \(|u|\) for the sum of its entries.
The \emph{Dyck word} associated to a car word \(c\in\PF_{m,n}\)
is \(a=(a_0,\ldots,a_m)\), where
\[
 a_i=H_i-\#\{k\in[n]:c_k\le i\}\qquad(0\le i\le m).
\]
Define \(\area(c)=|a|\).

For each position \(k\in[n]\) in \(c\)
and each \(j\in[m]\) with \(c_k<j\), put
\[
 D(k,j)=\#\{s\in[n]:c_k<c_s<j\}+\#\{s<k:c_s=c_k\}+\#\{s>k:c_s=j\}.
\]
Define \(\dinv(c)\) to count such pairs \((k,j)\) with
\(D(k,j)=\lceil n(j-c_k)/m\rceil-1\).

Label the letters of \(c\) with the integers \(1\) to \(n\), using smaller
labels for smaller values and labeling equal letters from right to left.
Let \(p_k\) be the label of the letter
at position \(k\) and set \(R_k=nc_k-mp_k\).
The \emph{inverse descent set} \(\ides(c)\) consists of the positions
\(k\in[n-1]\) for which \(R_k<R_{k+1}\), or \(R_k=R_{k+1}\) and
\(c_k>c_{k+1}\). The latter case can occur only if \(\gcd(m,n)>1\).
For a reading word that is a permutation of $[n]$, we define its
inverse descent set to consist of the $k\in[n-1]$ for which $k+1$
precedes $k$.
\end{definition}

\subsection{Car words and chains}
\begin{definition}\label{def:height}
Let \(M=m(m+1)\). A \emph{tagged word} is a word of nonnegative
integers with a distinct \emph{tag} in \(\{0,\ldots,M-1\}\) assigned
to each position. An entry \(z\) with tag \(\xi\) has \emph{height}
\(Mz+\xi\). Position \(i\) lies below \(j\) if its height is smaller.
For \(i<j\) we call a change from \(i\) below \(j\) to \(i\) above \(j\)
an \emph{upward change}.
Let \(f_i=(m+1)r_i+m-i\) for \(0\le i\le m\). Unless otherwise
specified, position \(i\) of a word \(u=(u_1,\ldots,u_m)\) has
tag \(f_i\).
Let \(N=(m+1)n-1\).
\end{definition}

\begin{claim}
The tags $f_0,\ldots,f_m$ are distinct, lie in $[0,M)$ and satisfy
\begin{equation}\label{eq:carry}
 f_{i-1}+N=b_i M+f_i\qquad(1\le i\le m).
\end{equation}
\end{claim}
\begin{proof}
Use $0\le r_i<m$ and the distinct residues $m-i$ modulo $m+1$.
For \eqref{eq:carry} substitute $r_i-r_{i-1}=n-mb_i$.
\end{proof}

\begin{claim}[Car words and chains]\label{cl:blocks}
Fix \(S\subseteq[n-1]\). Cut after the positions in \(S\) to divide
\([n]\) into consecutive blocks of lengths \(d_1,\ldots,d_k\).
There is a bijection from car words \(c\) with \(\ides(c)\subseteq S\)
to chains \(U^0,\ldots,U^k\) of the form
\[
 U^0=(a_1,\ldots,a_m),\qquad U^h=U^{h-1}+\one_{I_h},\qquad
 U^k=V=(a_0,\ldots,a_{m-1})+b.
\]
Here \(a_0,\ldots,a_m\) are nonnegative integers with \(a_0=a_m=0\).
For \(h\in[k]\), \(I_h\) is a \(d_h\)-element subset of \([m]\) and
\(\one_{I_h}\) is its indicator vector.

Under this bijection \(a\) is the Dyck word associated to \(c\),
and \(\dinv(c)\) counts upward changes from \(U^{h-1}\) to \(U^h\),
summed over \(h\in[k]\).
\end{claim}

\begin{proof}
Start at \(U^0\) and read \(c\) from left to right. At step \(\ell\)
record the height at \(c_\ell\), then increase entry \(c_\ell\) by one.
The multiplicities give the final word \(V\).

Let \(u\) be the word just before step \(\ell\). Since \(u_j\) is
\(a_j\) plus the number of earlier copies of \(j\), we have
\begin{equation}\label{eq:count}
 H_j-u_j=\#\{s:c_s<j\}+\#\{s\ge\ell:c_s=j\}\qquad(j\in[m]).
\end{equation}
For \(i=c_\ell\), the right side at \(j=i\) is the label \(p_\ell\)
in Definition~\ref{def:dinv}. Substituting \(p_\ell=H_i-u_i\) in
\(R_\ell=ni-mp_\ell\) gives \(R_\ell=mu_i+r_i\). Thus the recorded
height is
\[
 Mu_i+f_i=(m+1)R_\ell+m-i.
\]
For equal values of \(R_\ell\), the smaller letter has greater height.
Thus the recorded heights increase from step \(\ell\) to step
\(\ell+1\) exactly when \(\ell\in\ides(c)\).

Within each block the recorded heights therefore decrease. No letter
can occur twice in a block since its height increases each time it
occurs. Let \(I_h\) be the set of letters in block \(h\) and
\(U^h\) the word after that block. To recover the block, read \(I_h\)
in decreasing order of height in \(U^{h-1}\). Indeed, each entry
retains its height until read. For any chain in the claim, this
procedure gives \(V_i-U^0_i=a_{i-1}+b_i-a_i\) copies of \(i\).
Hence exactly \(H_i-a_i\le H_i\) letters are at most \(i\), giving a
car word with the prescribed \(a\) and with \(\ides(c)\subseteq S\).

For \(j>i=c_\ell\), subtract \eqref{eq:count} at \(i\) from
\eqref{eq:count} at \(j\). The difference on the right is
\(D(\ell,j)\). Using \(D(\ell,j)=H_j-H_i+u_i-u_j\) and \(r_j=nj-mH_j\)
gives the height difference
\[
 (Mu_j+f_j)-(Mu_i+f_i)=(m+1)\bigl(n(j-i)-mD(\ell,j)\bigr)-(j-i).
\]
The ceiling test in Definition~\ref{def:dinv} is equivalent to
\(1\le n(j-i)-mD(\ell,j)\le m\). Since \(0<j-i<m\), this says
that the height difference lies in \((0,M)\), precisely when
raising \(i\) by \(M\) takes it above \(j\). If both positions are
raised in the block, the higher one is raised first, so their order
never changes. This proves the count across blocks.
\end{proof}

\subsection{Comparison with the path statistics}
\begin{definition}
A rational parking function in the $m\times n$ rectangle is a
north-east path from $(0,0)$ to $(m,n)$ weakly above the diagonal,
with labels $1,\ldots,n$ on its north steps increasing up each
column. Number columns from right to left. At a north start
$(m-i,y)$ in column $i$ let $h=y-n+H_i$ and call $Mh+f_i$ its height.
\end{definition}
\begin{claim}
Recording the column $c_k$ of each label $k$ gives a bijection to
$\PF_{m,n}$ preserving area, the number of whole cells between
the path and the diagonal.
\end{claim}
\begin{proof}
Given $c$, visit columns $i=m,m-1,\ldots,1$. In column $i$ put a north
step at $(m-i,n-H_i+h)$ for each
\[
 a_i\le h<a_{i-1}+b_i,
\]
then take one east step at height $n-H_{i-1}+a_{i-1}$. In increasing
order of $h$ label the north steps by the increasing indices $k$ with
$c_k=i$. The multiplicities in Claim~\ref{cl:blocks} make the
columns join. At the right end of column $i$ the least allowed
height above the diagonal is $n-H_{i-1}$. Conversely the column
counts of any such path satisfy the car-word inequalities, and the
labels in each column are forced. The number of whole cells is
$\sum_i a_{i-1}=|a|$.
\end{proof}

\begin{definition}
We use the rank and diagonal inversion conventions of
\cite[Definitions~2--7]{QR}. Write $d=\gcd(m,n)$. A car at the
start $(z,y)$ of a north step has rank
\[
 R(z,y)=my-nz+\lfloor zd/m\rfloor .
\]
Read the labels in decreasing rank order. Two cars attack when
their ranks differ in absolute value by less than $m$. Call an
attack increasing if the car of smaller rank has the smaller label.

The diagram above the path has one row for each north step, extending
to its left. For a cell let $u$ count the cells strictly to its right
and $v$ the cells strictly below it in its column. Write
$\op{pdinv}$ for the number of cells satisfying
\[
 nu\le m(v+1),\qquad mv<n(u+1).
\]
\end{definition}

\begin{lemma}\label{lem:pathdinv}
The set $\ides(c)$ is the inverse descent set of the rank reading.
The car-word statistic satisfies
\[
 \dinv(c)=\op{pdinv}+\#\{\text{increasing attacks}\}
                         -\#\{\text{attacks}\}.
\]
The number of attacks is the maximum possible number of increasing
attacks over all standard labellings of this path.
\end{lemma}
\begin{proof}
\emph{Ranks.} Set $\sigma=n/m-1/M$ and give each vertex $(z,y)$
level $L=y-\sigma z$. For a north step of offset $h$ in column $i$,
$z=m-i$ and $y=n-H_i+h$, so $ML=Mh+f_i$.
The corrections to $my-nz$ in $mL$ and $R$ are $z/(m+1)$ and
$\lfloor zd/m\rfloor$, respectively. Each varies by less than $d$.
The uncorrected differences are multiples of $d$, so only
differences $0$ and $m$ in either orientation need a tie check.
In these cases the abscissas differ by a multiple of $m/d$.
Both corrections therefore order distinct abscissas in the same
way. This proves the reading assertion and shows that attacks
are exactly the pairs at level distance less than one. Labelling
in increasing level order respects every column and makes all
attacks increasing.

\emph{Cells.} Fix a car of level $L$ at $(z,y)$. An earlier east
step from $(c,t)$ with $c<z$ and $t\le y$ specifies a cell in its
row with $u=z-c-1$ and $v=y-t$. The two cell inequalities say
exactly that
\[
 t-\sigma c>L,\qquad t-\sigma(c+1)<L+1 .
\]
Indeed these are $v<\sigma(u+1)$ and $\sigma u<v+1$.
The perturbation of either product is less than $1/m$, and for
$u=0$ the latter inequality always holds. The second displayed
inequality also forces $t\le y$. Thus we count the east steps
whose levels meet the open interval $(L,L+1)$.

Pair every up-crossing of $L+1$ in the prefix ending at $(z,y)$
with the first subsequent down-crossing returning below that level.
The prefix starts and ends below $L+1$, and distinct tags exclude
a vertex at $L+1$ in an earlier column. Thus a counted east step
either starts in $(L,L+1)$ or is paired with a north step starting
there. Taking the start of the indicated step gives each vertex of
an earlier column in $(L,L+1)$ once.

\emph{Labellings.} Process the cars in label order. Just before
this car moves, compare each of the indicated vertices with the
current vertex of its column.
\begin{itemize}
\item A current vertex contributes one to the car-word dinv by
Claim~\ref{cl:blocks} with singleton blocks.
\item At a vertex already passed, the car leaving it has higher
level and was read earlier.
\item At a vertex still ahead, the car entering it has lower level
and will be read later.
\end{itemize}
The last two cases give exactly the attacks that are not increasing.
Indeed, take the car farther right in such a pair. In the earlier
column take the starting vertex of the higher car if it is there,
and the ending vertex of the lower car otherwise. This recovers
the vertex in its open interval, proving the formula.
\end{proof}

\begin{remark}
On the path $NEENEE$ in a $4$ by $2$ rectangle,
the cars at $(0,0)$ and $(2,1)$ both have $4y-2z=0$. Their ranks
are $0,1$, and both cells of the diagram count. Thus the labels
$1,2$ in path order give dinv two and the labels $2,1$ give dinv one.
\end{remark}
\subsection{Transfers and crossings}

Our aim is to match the chains of Claim~\ref{cl:blocks} to records
in which area and dinv can be exchanged by reversing a list of
integers. We first describe two ways of transferring amounts
between positions. We then replace one of them by two lists of
adjacent crossings. This lets us move the blocks of a car word
through the crossings one at a time.

\begin{definition}
For families $A,B$ indexed by pairs of words, a choice in $AB[u,w]$
consists of a word $v$ and choices in $A[u,v]$ and $B[v,w]$.
Multiply signs and add dinv. These factors contribute zero area.
Match products at fixed endpoints.
\end{definition}

\begin{definition}
A \emph{footnote} is a primed or unprimed nonnegative integer.
Its \emph{size}, indicated by a hat, is its value if unprimed and
one more if primed. For a word of length \(\ell\), choose one footnote
on each edge \(i\to j\), \(1\le i<j\le \ell\). A transfer subtracts
its size \(\Delta_{ij}\) from entry \(i\) and adds it to entry \(j\).
Its sign is negative exactly when the footnote is primed.
Transfer from \(v\) to \(z\) through nonnegative words.
In \(T[v,z]\) use lexicographic edge order and sum the footnote
values for dinv. In \(K[v,z]\) use reverse order and count the primes.
Put \((\net\Delta)_i=\sum_{j>i}\Delta_{ij}-\sum_{j<i}\Delta_{ji}\).
\end{definition}

\begin{claim}
For nonnegative $v,z$, a transfer in $T[v,z]$ is legal exactly
when $z=v-\net\Delta$. In $K[v,z]$ we also require
$v_i\ge\sum_{j>i}\Delta_{ij}$ for every $i$.
\end{claim}
\begin{proof}
In $T$ each position receives before sending. In $K$ it sends
before receiving, keeping the difference between its initial
entry and its total outgoing size.
\end{proof}

\begin{definition}\label{def:cross}
For integers \(s,r\), define the \emph{signed interval} \(J(s,r)\)
to consist of the integers \(s\le y<r\) with positive sign if
\(s<r\), or \(r\le y<s\) with negative sign if \(r<s\).
Set \(J(s,s)=\varnothing\).

For crossings we allow a positive scale $M$ and distinct real
tags in $[0,M)$. A name carrying a nonnegative integer $a$ with
tag $\xi$ has height $aM+\xi$. Thus the rational case uses
the tags of Definition~\ref{def:height}, while a general line
will use the fractional parts of its heights.
At a \emph{crossing}, two adjacent names exchange positions and keep
their tags. Read their integers \(a,b\) and tags \(\xi,\eta\) from left
to right for a forward crossing and from right to left for a backward
crossing. Put \(\lambda=a+\ind{\xi>\eta}\).
In the same reading direction the outputs are \(y,a+b-y\)
with tags \(\eta,\xi\), respectively. Choose a column and an integer
\(y\) in its interval. Use the interval's sign and the column's dinv.
\[
\begin{array}{c|cc}
\dinv&0&1\\ \hline
y &J(b,\lambda)&J(\lambda,b+1).
\end{array}
\]
We call the outcome $y=b$ an \emph{exchange}, since it exchanges
the two heights. Every crossing exchanges the two names.
\end{definition}

\begin{claim}
An exchange is positive and contributes $\ind{A<B}$ to dinv,
where $A=aM+\xi$ and $B=bM+\eta$. Every other outcome puts both
heights strictly between $A$ and $B$. Translation by any real number
keeping the heights nonnegative preserves the crossing choices,
their signs and dinv, with tags translated modulo $M$.
\end{claim}
\begin{proof}
Read the sign and dinv of $y=b$ from the table. Since
\((\lambda-1)M+\eta<A<\lambda M+\eta\), every other choice puts both
heights strictly between \(A\) and \(B\). Translate all heights by any
real amount keeping them nonnegative, taking residues in $[0,M)$ as tags.
Since \(\lambda M+\eta\) is the least height with tag \(\eta\) above \(A\),
the carry for \(\eta\) shifts \(b,\lambda,y\) equally, preserving choices, signs and dinv.
\end{proof}

\begin{definition}
A crossing list specifies which adjacent names to cross in order.
A \emph{log} chooses an outcome at each crossing, multiplying the signs
and adding the dinv contributions. The
\emph{all-exchange log} always chooses \(y=b\).
Name each entry of a tagged word $U$ by its position. A forward
list of $U$ takes the names from decreasing height order to position
order. The \emph{defining} forward list moves the rightmost target
name into place by adjacent crossings, then the next rightmost, and so on.
For the defining backward list, start in decreasing height order
read from right to left and fill the leftmost target first.
For these defining lists write \(L[u,U]\) for forward logs from \(U\)
to \(u\) and \(R[V,v]\) for backward logs from \(V\) to \(v\),
with outputs in position order.
Thus a choice in \(LR[u,v]\) consists of a common input \(U=V\)
and the two logs run from that input to \(u\) and \(v\), respectively.
Both lists are empty for the empty word.
\end{definition}

\begin{claim}[Adjacent passage]\label{cl:gamma}
Let \(u,v\) be words on the same tagged names whose orders differ
by an exchange at \(i,i+1\). At these positions choose a forward
crossing \(\chi\) of \(u\) on one side and a backward crossing
\(\bar\chi\) of \(v\) on the other. There is a signed matching
\(\gamma\) between these families of crossings with \(T\)-footnotes
whose respective size arrays satisfy
\[
 \chi(u)+\net\Delta=v,\qquad u+\net\Delta'=\bar\chi(v).
\]
Thus the $T$-transfers go from $v$ to $\chi(u)$ and from
$\bar\chi(v)$ to $u$, respectively. The matching preserves the
sum of the crossing and transfer contributions to dinv.
\end{claim}

\begin{proof}
Set aside the footnote on $i\to i+1$. Fix the other transfers, with net
outgoing amounts $\ell,r$ at $i,i+1$. In reading order let $D$ be the first
crossing output plus the size of the footnote set aside. Thus
\[
\begin{array}{c|cc}
 & (a,b)&D\\\hline
 \text{forward}&(u_i,u_{i+1})& v_i-\ell\\
 \text{backward}&(v_{i+1},v_i)& u_{i+1}+r .
\end{array}
\]
The two readings use the same ordered pair of tags $(\xi,\eta)$,
so $\lambda=a+\ind{\xi>\eta}$ in either reading. Since
$\ell+r=v_i+v_{i+1}-u_i-u_{i+1}$, keeping the outside edges preserves
$D-\lambda$. Swapping their endpoints $i,i+1$ instead preserves the test
$D=b$, since $v_i-\ell=u_{i+1}$ says $u_{i+1}+\ell=v_i$. No outside edge
changes direction.

Fix the joint dinv $k$ of the crossing and its edge. If the crossing
contributes $e$ and the footnote has prime indicator $p$, the footnote value
is $k-e$ and the output is $y=D-k+e-p$. Put $c=D-k$. Substitution in the
crossing table gives precisely
\[
                 c-p\in (-1)^{e+p}J(b,\lambda-e),\qquad e\le k.
\]
Indeed for $e=1$ subtracting one from the integers of
$J(\lambda,b+1)$ gives $-J(b,\lambda-1)$. The factor $(-1)^p$ records the
prime. The second output is fixed by the sum,
and the balance equations suffice for legality in $T$.

For $k>0$ fix $p$ and pair the two values of $e$ on their overlap. The
intervals differ only at $\lambda-1$. Thus $c-p=\lambda-1$ survives with
sign $(-1)^p$, using $e=0$ for $b<\lambda$ and $e=1$ otherwise. Keep $p$ and
the outside edges. The same survivor condition holds in the other reading.

For $k=0$ pair the overlap of $J(b,\lambda)$ and $-J(b+1,\lambda+1)$ at $D$.
This leaves a positive choice at $D=b$ and a negative choice at $D=\lambda$.
When $D=b=\lambda$ both intervals are empty, so in this case insert these
two endpoint copies as a cancelling pair. To match the positive choices
interchange $i,i+1$ on the
outside edges. To match the negative choices leave these edges
unchanged. These endpoint correspondences are reversible. Composing them
with the cancellations in the two readings gives $\gamma$.
\end{proof}

\begin{remark}
At joint dinv zero take $\xi<\eta$, $u=(0,1)$ and $v=(1,1)$ on the two
positions. Outside balances $(0,1)$ give $D=b=1$. Interchange the outside
endpoints. In the backward reading $D=b=\lambda=1$, so the two inserted
copies pair. Follow the negative copy back with balances $(1,0)$ and
$D=\lambda=0$ on the forward side. The two outside balances can be realized
by a single outgoing transfer to a later position, which moves between the
two sites.
\end{remark}

\begin{claim}[Comparison of logs]\label{cl:compare}
Fix words \(U,V\) on the same tagged positions.
Let \(\Sigma\) be any forward list taking the decreasing height order
of \(U\) to its position order. Consider all triples consisting
of a log on \(\Sigma\) with output \(u\), a defining backward log
of \(V\) with output \(v\), and \(T\)-footnotes with
\(u+\net\Delta=v\). Multiply their signs and add their dinv contributions.
There is a signed matching of this family with the empty set if
\(U\ne V\), and with a single positive element of dinv \(g_\Sigma(U)\)
if \(U=V\). Here \(g_\Sigma(U)\) counts the crossings in the
all-exchange log that read the smaller height first.
\end{claim}

\begin{proof}
Choose once the list whose input has the larger sum of squared heights,
taking the forward list in a tie. Move its last crossing to the end
of the other list in the opposite direction. With the two remaining
logs fixed, \(\gamma\) or its inverse matches the two families of triples.
Repeat until the chosen list is empty, composing these signed matchings
at the common triples by Claim~\ref{cl:moves}.
Read both outputs in the direction of the emptied list. Its heights
\(A\) decrease, and
the other output \(B\) satisfies \(B-A=M\net\Delta\) in that order.
Indeed the backward reading reverses both position order and the
sign of the balance, with each edge reindexed in the reversed order. Thus
\[
 \sum_i B_i^2-\sum_i A_i^2
 =\sum_i(B_i-A_i)^2+2M\sum_{i<j}\Delta_{ij}(A_i-A_j)\ge0.
\]
Exchanges preserve the square sum. All other choices lower it.
The other list began with square sum at most \(\sum_i A_i^2\), so
equality holds. Every crossing exchanges heights and, since
\(A_i>A_j\) for \(i<j\), all \(\Delta_{ij}=0\).
The tags then give \(U=V\), and equal inputs give one choice.

In the all-exchange log, moving a crossing reverses both traversal and reading direction,
preserving the incoming pair in reading order. The defining backward
all-exchange log has dinv zero since each pair crosses at most once
and in decreasing order.
The forward log contributes one to dinv each time it reads the
smaller height first, giving \(g_\Sigma(U)\).
\end{proof}

\begin{claim}[Deleting the lowest name]
At fixed tagged endpoints $u,v$ there is a dinv-preserving signed matching
\begin{equation}\label{eq:factor}
 (LR)[u,v]\sm K[u,v].
\end{equation}
For nonempty words the matching also preserves the minimum tagged
height, measured on the common input of the two logs and on the
amounts kept at the positions in $K$.
\end{claim}
\begin{proof}
Represent a choice of $K[u,v]$ by an upper triangular array with
row sums $u$ and column sums $v$. At $(j,k)$ for $j<k$ put the
footnote $p_{jk}$ on $j\to k$, using its size in both sums.
Put the amount kept at $j$ on the diagonal. These are exactly the
legal choices since each position sends before receiving. Each
prime contributes one to dinv and reverses the sign.

Induct on the length $\ell$, allowing arbitrary distinct tags.
At length zero match the empty choices. Otherwise fix the minimum
height $H$ of the common input $U$ or of the diagonal. Its residue
is the tag $\xi_i$ of a unique name $i$. Write
\[
 H=Md+\xi_i,\qquad \delta_j=d+\ind{\xi_j<\xi_i}.
\]
Subtract $H$ from all heights throughout both logs. This subtracts
$\delta_j$ from each entry carried by name $j$ and changes its tag
to $(\xi_j-\xi_i)\bmod M$. All heights stay nonnegative since
crossings never lower the minimum. Translation preserves the defining
lists and the crossing choices. On the array side subtract $\delta_j$
from the diagonal entry at $j$. Both families now have endpoints
$u-\delta,v-\delta$. Thus we may assume that $\xi_i=0$ and that
$U_i$ or the diagonal entry at $i$ is zero.

\emph{Deleting $i$.}
In each reading direction $i$ starts last in decreasing height order.
In the forward list each target $j=\ell,\ldots,i+1$ crosses $i$ as
its last step into place. Postpone all these crossings to the end,
keeping their order. This only commutes disjoint crossings, since
after $j$ crosses $i$ every later crossing that avoids $i$ also
avoids the settled name $j$. What precedes them is precisely the
defining list with $i$ deleted. In the backward reading the same
argument leaves the final crossings with $j=1,\ldots,i-1$.

Fix the two outputs of the shorter logs and apply induction, keeping
the postponed crossings. Now take the union over these shorter
outputs, so they may change in the next matching. Insert row and
column $i$ in the array, with diagonal entry zero. The sum of
each row gives the entry
carried by that name in the forward reading, and each column does
the same in the backward reading. We use the forward crossings to
fill row $i$ from right to left, then the backward crossings to
fill column $i$ from top to bottom.

\emph{Filling one cell.}
At the forward step with $j>i$, let $a$ be the diagonal entry at $j$.
The two rows already have footnotes in the same columns to the right
of $j$. Write
\[
 P=(p_{jk})_{k>j},\qquad Q=(p_{ik})_{k>j}
\]
and let $b,c$ be their respective total sizes. The crossing reads
$j,i$ with entries $a+b,c$. Since $\xi_j>\xi_i=0$, at dinv $e=0,1$
the new entry $y$ at $i$ ranges over
\[
 (-1)^e J(c+e,a+b+1).
\]
On the array side split $a$ into a new diagonal entry $a-r$ and
a footnote of size $r$ at $(i,j)$, primed exactly when $e=1$.
Here $e\le r\le a$, so the new row sum $y=c+r$ ranges over
\[
 (-1)^e J(c+e,a+c+1).
\]
Both readings give $a+b+c-y$ at $j$ and keep every column sum.

Match identical choices of $y$ in the overlap. In the signed
difference the remaining interval is
\[
 (-1)^e J(a+c+1,a+b+1).
\]
Exchange $P$ and $Q$, keeping $a,e,y$. This reverses the interval,
preserves every column sum and carries all primes with their
footnotes. After the exchange exactly one of the two original
intervals contains $y$. Take that choice, using $r=y-c$ with the
new $c$ if it is a split. This pairs all remaining choices and is
its own inverse. The entries after this crossing are unchanged,
so we keep all subsequent crossing choices.

For a backward step with $j<i$ take
$P=(p_{kj})_{k<j}$ and $Q=(p_{ki})_{k<j}$. Again the reading
order is $j,i$. The same rule splits the diagonal entry at $j$
to fill $(j,i)$, now keeping every row sum.

Each split can be undone by adding the size in the new cell back
to the diagonal at $j$. Thus the final arrays are exactly those
with diagonal entry zero at $i$. Compose the matchings and restore
the translation. All choices are finite at fixed word sum.
\end{proof}

\subsection{Moving a block through a log}
\begin{claim}[Block passage]\label{cl:block}
Fix a forward list of \(U\), an output \(z\) and a block size \(d\).
There is a signed
enlargement \(\sigma\) from pairs of a log with output \(u\) and an
indicator word \(\rho\) of \(d\) output positions with \(z=u+\rho\),
to pairs of a \(d\)-element name set \(I\) and a log of \(U+\one_I\)
ending at \(z\) on the following list. For each \(I\), restore the old
decreasing order from the new one by filling targets from right to left
with the fewest adjacent crossings, then follow the given list.
Each pair takes its sign and dinv from its log.
\end{claim}

\begin{proof}
Pass the indicator through one crossing from output to input.
For entries \(0,0\) do nothing, and for \(1,1\) raise both heights by \(M\).
For a single \(1\), fix dinv and let \(y\) be the first integer
after both the crossing and the addition of the indicator.
The two placements after the crossing give the left side of
\[
 J(s,r)\sqcup J(s+1,r+1)
 \ \longrightarrow\ J(s,r+1)\sqcup J(s+1,r),
\]
and the placements before it give the right side, where
\((s,r)=(b,\lambda)\) for dinv zero and
\((s,r)=(\lambda,b+1)\) for dinv one.
Raising the first output shifts both endpoints. Raising the first
or second input increases \(\lambda\) or \(b\), respectively.
Thus a first indicator entry of \(0\) selects the first interval on the
left, and on the right the second for dinv zero or the first for dinv one.
Keep the first integer \(y\). For \(s\ne r\), keep the position
of the interval in the display unless \(y=r\), when we switch
positions. Indeed, for \(s<r\) the copy of \(r\) moves from the
second interval to the first, and for \(s>r\) it moves from the
first to the second. All other entries stay in their intervals
with the same signs. For \(s=r\), cancel the two right-hand
singletons.
The sum fixes the second integer.

Apply the enlargements from the last crossing to the first.
In each pair that changes order only the lower height rose, by \(M\),
so the new gap is less than \(M\). Restoring the old decreasing order
from right to left crosses each such pair once, higher height first.
Then \(b=\lambda-1\), forcing a positive exchange of dinv zero.
Prepend this list to obtain the enlargement.

By composition of signed enlargements, invert the local embeddings
from the first crossing to the last after removing the forced prefix.
At the first failure exchange the two singletons for $s=r$ and
reapply the embeddings just undone, including the forced prefix
for the resulting name set.
\end{proof}

\subsection{Records and the archive matching}
\begin{definition}\label{def:archive}
For \(i\in[m]\), a \emph{record} is a list of footnotes
\[
 r^{(i)}=[t_{i-1,i},\ldots,t_{1,i},q_{1,i},\ldots,q_{i-1,i}]
\]
with last slot unprimed if \(i>1\). The first record is empty.
An \emph{archive} consists of these \(m\) records and a word
\(w\) of length \(n\) on \([m]\). Let \(s_i\) count \(i\) in \(w\)
and put \(W_{ij}=\widehat t_{ij}+\widehat q_{ij}\). Require
\begin{equation}\label{eq:archive}
 s+\net W=b .
\end{equation}
Let the record at \(i\) act on the list
\(\boldsymbol z=(z_{i-1},\ldots,z_1)\) by
\[
 \theta_i(r^{(i)},\boldsymbol z;s_i)
 =\biggl(b_i-s_i+\sum_{j<i}W_{ji},\
         (z_j-W_{ji})_{j=i-1,\ldots,1}\biggr).
\]
Start with the empty list. At steps \(i=1,\ldots,m\) insert slot \(i\)
and retain zero slots. Test nonnegativity after each whole step.

Write \(\Rcal_{m,n}\) for the archive family and
\(C(w)=\{i<n:w_i\le w_{i+1}\}\) for the weak ascent set.
Over all records, let \(\val\) denote numerical value and
\(\#q',\#t'\) count primed entries of each kind.
\[
 \area=\sum\val(q)+\#q',\qquad
 \dinv=\sum\val(t)+\#q',\qquad
 \sign=(-1)^{\#q'+\#t'} .
\]
\end{definition}

\begin{claim}
Equation~\eqref{eq:archive} is equivalent to obtaining nonnegative
lists throughout the updates and a zero list at the end.
\end{claim}
\begin{proof}
By \eqref{eq:archive} the amount in slot \(j\) after step \(i\)
is \(\sum_{\ell>i}W_{j\ell}\), so the lists are nonnegative and
the last is zero. Conversely, summing each slot's changes gives
\eqref{eq:archive} if the final list is zero.
\end{proof}
\begin{remark}
Take
$m=3$, $n=12$, $w=3^{12}$ and the records
\[
 [\,],\qquad [0,0],\qquad [2',0,3',1].
\]
Here $b=(4,4,4)$ and $s=(0,0,12)$. Both $W_{13}$ and $W_{23}$
are four. The lists are $(4)$, $(4,4)$ and $(0,0,0)$, since the
last slot receives eight to offset $4-12$. Reversing the values
gives $[1',3,0',2]$ in the third record. The lists stay fixed
while $(\area,\dinv)$ changes from $(5,3)$ to $(3,5)$.
\end{remark}

\begin{claim}\label{cl:extendlogs}
Fix a scale $M>0$. Let $g_1,\ldots,g_m$ be distinct tags in $[0,M)$ and let $b_i$
be nonnegative integers. Suppose a real number $P>0$ satisfies
\[
 b_iM+g_i=g_{i-1}+P\quad(2\le i\le m),\qquad
 b_1M+g_1<P+M .
\]
Fix a word $B$ with tags $g_1,\ldots,g_{m-1}$. Pairs of defining
forward and backward logs from $B$ to $\mu,\nu$, respectively,
are in sign- and dinv-preserving bijection with pairs of defining
logs on all $m$ tags with inputs and outputs
\[
 (B,0)\longrightarrow(\mu,0),\qquad
 (0,B)+b\longrightarrow(0,\nu)+b ,
\]
respectively.
\end{claim}
\begin{proof}
Append height $g_m$ to the forward input. The defining list
settles this rightmost name first, crossing only heights in $[0,g_m)$.
For the backward log add $P$ to every height. The displayed carries
give the tags $g_2,\ldots,g_m$. Prepend height $b_1M+g_1$.
This leftmost name is settled first and crosses only heights in
$[P,b_1M+g_1)$.

In each reading the higher height comes first and the gap is less
than $M$. Thus every new crossing is a forced positive exchange
of dinv zero. Remove these initial exchanges and the new names
to invert. The remaining backward heights stay at least $P$
since both outputs lie between the two inputs, so we can subtract
$P$ throughout.
\end{proof}
\begin{claim}[Archive matching]\label{cl:archive}
Fix $m,n$ and $S\subseteq[n-1]$. Give car words positive sign. Then
there is an area- and dinv-preserving signed matching from archives
with $C(w)\subseteq S$ to car words with $\ides(c)\subseteq S$.
\end{claim}

\begin{proof}
Cut \(w\) at \(S\). Let \(\rho^h\) indicate the letters in the
\(h\)th strictly decreasing block.
On a word of length \(m-1\), use \(q_{i,j+1}\) on edge \(i\to j\) of \(K\) for
\(1\le i<j<m\), and keep \(q_{i,i+1}\) at \(i\).
For \(i\in[m-1]\), write \(\mu_i=\sum_{j>i}\widehat q_{ij}\) for the input and
\(\nu_i=\sum_{j\le i}\widehat q_{j,i+1}\) for the output, both
including the amount kept. The archive area is \(|\mu|\).
With \(\Delta_{ij}=\widehat t_{ij}\), the archive balance reads
\begin{equation}\label{eq:split}
 (\mu,0)+\sum_h\rho^h+\net\Delta=b+(0,\nu).
\end{equation}
Thus the \(t\)-footnotes transfer \(b+(0,\nu)\) to \((\mu,0)+\sum_h\rho^h\)
legally in \(T\). Conversely, the \(K\)-input and transfers
determine the kept amounts and hence all the \(q\)'s. For \(m=1\)
the shortened words are empty. Since the kept footnotes are unprimed, \(T\) and \(K\)
together give the archive sign and dinv.

By \eqref{eq:factor}, \(K[\mu,\nu]\simeq LR[\mu,\nu]\).
The two defining logs share an input $B$. Apply
Claim~\ref{cl:extendlogs} with $g_i=f_i$ and $P=N$.
Indeed \eqref{eq:carry} gives $b_1M+f_1=N+f_0<N+M$.
The new inputs are $U^0=(B,0)$ and $V=(0,B)+b$.

Start with the defining forward list \(\Sigma_0\) of \(U^0\)
and outputs \(u=(\mu,0)\), \(v=b+(0,\nu)\).
At step \(h\) apply \(\sigma\) to the forward log and \(\rho^h\),
replacing \(u\) by \(u+\rho^h\). Retain \(I_h\), put \(U^h=U^{h-1}+\one_{I_h}\),
and write \(\Sigma_h\) for the list with its new prefix.
Include all logs on \(\Sigma_h\) whose output \(u\) satisfies
\(u+\sum_{j>h}\rho^j+\net\Delta=v\).
After the last block the final outputs satisfy \(u+\net\Delta=v\).
By Claim~\ref{cl:compare} the surviving chains have \(U^k=V\)
and dinv \(g_{\Sigma_k}(U^k)\). By Claim~\ref{cl:blocks} these are
exactly the required chains. Conversely a chain recovers \(B\)
and every prefix, since the prefix depends only on the old and
new height orders.

For \(i<j\), let \(e\) count their order changes across blocks.
They cross \(e\) times in the prepended lists and
once more in \(\Sigma_0\) if \(i\) starts below \(j\) in \(U^0\).
The all-exchange log starts at \(U^k\), reading the higher height first,
then alternating.
The contribution to \(g_{\Sigma_k}(U^k)\)
is \(\lfloor(e+\ind{i\text{ starts below }j})/2\rfloor\), the number
of upward changes. By Claim~\ref{cl:blocks} this gives the car word's dinv.

Compose the factor matching, the extension bijection, the block
enlargements and the comparison of logs by Claim~\ref{cl:moves}.
At the endpoints read each $\rho^h$ as a decreasing block of $w$
and each surviving chain as a car word. The common input $B$ has
sum $|\mu|$ since crossings preserve the sum. At this fixed area
all word sums are at most $|\mu|+n$, and prefix balances bound the transfers.
\end{proof}

\begin{theorem}\label{th:rat}
For each \(m,n>0\) there is an involution on \(\PF_{m,n}\)
that interchanges \(\area\) and \(\dinv\) and preserves \(\ides\).
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:rat}]
Fix \(J\subseteq[n-1]\). Put \(D=\ides(c)\) for a car word
and \(D=C(w)\) for an archive. For \(D\subseteq J\), mark the object with a cut set
\(S\) satisfying \(D\subseteq S\subseteq J\) and multiply its sign by
\((-1)^{|J|-|S|}\). If \(D=J\), only \(S=J\) is possible.
Otherwise toggle the least element of
\(J\setminus D\) in \(S\) to reverse the sign.
Let \(X,Y\) be the car words and archives with \(D=J\),
respectively. Applying Claim~\ref{cl:archive} at each \(S\) with its sign
multiplier and cancelling the toggle pairs gives \(f:X\sqcup Y^-\to Y^+\).

Let \(\tau\) swap the values of \(t_{ij}\) and \(q_{ij}\) for each
\(i<j\), fixing \(w\) and the prime marks. This involution fixes
the sign and each \(W_{ij}\), and swaps area and dinv since
\(\#q'\) stays fixed.
Since \(f\) preserves area and dinv, \(f^{-1}\tau f\) interchanges
them on \(X\sqcup Y^-\). From \(X\) follow the Garsia--Milne path,
alternating \(f^{-1}\tau f\) with \(\tau\) on \(Y^-\) until reaching \(X\).
Prefix sums in \eqref{eq:archive} bound all footnote sizes, giving finiteness.
The path cannot enter a cycle since each alternating step has a unique
predecessor. Its odd length gives the interchange of area and dinv,
and reversing it gives the same map on \(X\).
\end{proof}

\subsection{Repeated labels and boxes}
\begin{definition}
A \emph{word parking function} labels the north steps of a path
weakly above the diagonal from $(0,0)$ to $(m,n)$ by positive integers
increasing strictly up each column. Fix their multiplicities, called the content.
Standardize in increasing label order, breaking ties by decreasing
height $Mh+f_i$ at the north start $(m-i,n-H_i+h)$.
Use the area and dinv of the resulting car word.
\end{definition}

\begin{corollary}\label{cor:word}
On these word parking functions of fixed content there is an
involution interchanging area and dinv.
\end{corollary}
\begin{proof}
Let $S$ consist of the cuts between successive blocks of integers
in the standardization. The recorded heights decrease within each
block, so $\ides(c)\subseteq S$. Conversely, for every such car
word each block visits each column at most once by
Claim~\ref{cl:blocks}. Merging its labels therefore preserves
strict increase, and their decreasing heights recover the same
standardization. Apply Theorem~\ref{th:rat} between these two maps.
\end{proof}

\begin{lemma}\label{lem:square}
In a square of side $\ell>0$ the dinv of a word parking function
counts its increasing attacks.
\end{lemma}
\begin{proof}
At a north start $(z,y)$ write $h=y-z$. The level in
Lemma~\ref{lem:pathdinv} is $h+z/(\ell(\ell+1))$. Thus the earlier
columns contribute exactly their vertices of diagonal height $h+1$
to the open interval of that proof. Each such vertex starts an east
or north step. The earlier east steps starting at $h+1$ are as
numerous as the earlier north steps starting at $h$, by counting
crossings between $h$ and $h+1$ in the prefix ending at $(z,y)$.
All these earlier north starts at $h$ lie in earlier columns.
The rank is $\ell h+z$, so the attacking cars in earlier columns
are exactly those at $h$ or $h+1$. No two cars in one column attack.
Thus $\op{pdinv}=\#\{\text{attacks}\}$. Tied labels receive the smaller
standard label at the greater rank, so their attack is never increasing.
\end{proof}

\begin{definition}
We define a parallelogram polyomino in an $a\times b$ box by
two north-east paths from $(0,0)$ to $(a,b)$, $a,b\ge1$,
meeting only at their endpoints. On the upper path let $u_x$ be
the height of east step $x$, and on the lower path let $l_y$
be the abscissa of north step $y$. These weakly increasing positive
lists end at $b,a$, respectively. Separation says that
$u_x>\#\{y:l_y\le x\}$, or $l_{u_x}>x$, for $1\le x<a$.
A cell $(x,y)$ indexed from one lies between the paths precisely
when $y\le u_x$ and $x\le l_y$. Area counts these cells.
For bounce start with one east step, then run north to $u_x$
from abscissa $x$ and east to $l_{u_x}$, repeating to the endpoint.
Weight the lengths after the first east step by $1,1,2,2,\ldots$
and sum.
\end{definition}
\begin{corollary}\label{cor:box}
In every fixed $a\times b$ box there is an involution on
parallelogram polyominoes interchanging area and bounce.
It can be chosen to commute with any prescribed transposition
preserving both statistics between unequal boxes, using inverse
maps on the return and identity transposition on squares.
\end{corollary}
\begin{proof}

\emph{Tree.} Use a plane tree rooted at $E_1$, with vertices
$E_1,\ldots,E_a$ and $N_1,\ldots,N_b$ in breadth-first order
within each type. Set $u_0=0,l_0=1$. Give $E_x$ the next
$u_x-u_{x-1}$ unused north vertices as children and $N_y$ the next
$l_y-l_{y-1}$ unused east vertices. The first $x$ east vertices
produce $u_x$ north vertices, which account for the east vertices
through $l_{u_x}$. Thus separation prevents an early stop.
Conversely type the even depths east and the odd depths north.
Cumulative child counts recover $u,l$, including the root in $l$.
The parent of $E_{x+1}$ was produced by one of the first $x$ east
vertices, giving separation. Starting at $x=1$ the same cumulative
counts show that the bounce runs list the generation sizes.
Each vertex of depth $d>0$ contributes $\lceil d/2\rceil$.

\emph{Preorder.} Omit the root and its first child. Let
$d_0,\ldots,d_{\ell-1}$ be the remaining depths in preorder,
where $\ell=a+b-2$. Divide each code $z_i=d_i-1$ by two,
giving height $h_i$ and bit $\epsilon_i$, so $z_i=2h_i+\epsilon_i$. Then
\[
 \op{bounce}=\ell+1+\sum_i h_i,\qquad
 \area=\ell+1+\#\{i<j:z_i=z_j+1\}.
\]
By the cell tests, each parent that exists precedes or equals the
other vertex in its type order. Thus the depths differ by one.
Each deeper vertex pairs with its parent and every later vertex
at the parent's depth. Parents give $\ell+1$ edges. Preorder
visits the parent's whole subtree before these later vertices.
Conversely every later vertex one level shallower follows the
parent there. Neither omitted vertex contributes an extra pair.

\emph{Path.} Fix the single cell if $\ell=0$. Otherwise the codes
are nonnegative with rises at most one after restoring the first
child's initial zero. To decode, restore the root too and attach
each new vertex to the last vertex one level shallower. Equivalently
$h_0=0$, the heights rise by at most one, and each rise by one
requires bits $(1,0)$. Place north steps at $(i-h_i,i)$ with
labels $2-\epsilon_i$, joining them and finishing at $(\ell,\ell)$
by east steps. Consecutive steps in one column are exactly the unit
rises, with labels $1,2$. Thus this is reversible for content
$(a-1,b-1)$, retaining the label names if one count vanishes.

Path area is $\sum_i h_i$ by rows. For $i<j$ the ranks
$\ell h_i+i-h_i$ and $\ell h_j+j-h_j$ give an increasing attack
at equal heights exactly for bits $(1,0)$, and at $h_i=h_j+1$
exactly for bits $(0,1)$. These exhaust the possibilities, since
abscissas are weakly increasing and differ by less than $\ell$.
Both cases say $z_i=z_j+1$. Lemma~\ref{lem:square} gives
\[
 (\area,\op{bounce})_{\rm box}
 =(\ell+1,\ell+1)+(\dinv,\area)_{\rm word}.
\]
Transport Corollary~\ref{cor:word} along this bijection.

\emph{Commutation.} A transposition preserving both statistics
can itself be obtained from Claim~\ref{cl:archive}. If both block
lengths $a-1,b-1$ are positive, compose three signed matchings.
Use Claim~\ref{cl:archive} in reverse at $S=\{a-1\}$, exchange the two
decreasing blocks of $w$, then use the claim at $S=\{b-1\}$.
The block exchange fixes $s$ and every record. Follow the composite
to its other endpoint, retaining pairs internal to either archive
family. Both endpoint families are ordinary. If only one label
occurs, just rename it.
For any chosen transposition $L$ between unequal boxes use the
involution $I$ just constructed on one orientation and $LIL^{-1}$
on the other. These choices commute with $L$ and $L^{-1}$,
and on a square the identity commutes with $I$.
\end{proof}

\subsection{Labelled paths under an arbitrary line}\label{sec:line}
\begin{definition}
Take the line $y+px=s$, with $p,s>0$. Following \cite[Section 5.4]{BHMPS}
set $m=1+\lfloor s/p\rfloor$, $n=\lfloor s\rfloor$. Use south-east
paths from $(0,n)$ to $(m-1,0)$ weakly below the line. Label their
south steps $1,\ldots,n$ increasingly down each column. Column $i$ has
abscissa $m-i$. If $pj$ is integral for some $1\le j<m$,
replace $p$ by $p-\varepsilon$ with $s$ fixed, for sufficiently
small $\varepsilon>0$. Alternatively one may use
$p+\varepsilon,s+m\varepsilon$. Henceforth use the resulting $p,s$
for levels, tags and comparisons, keeping $m,n$ fixed.
\end{definition}
\begin{claim}
Both perturbations preserve the endpoints and the set of paths.
\end{claim}
\begin{proof}
At each integer $0\le x<m$ the height of the line increases by
$\varepsilon x$ or $\varepsilon(m-x)$. For sufficiently small
$\varepsilon$ no floor changes, and the height at $x=m$ remains
negative.
\end{proof}

\begin{definition}
Let $H_0=0$, $H_i=\lfloor s-p(m-i)\rfloor$ for $1\le i\le m$.
Area counts cells between the path and the highest allowed path.
A car with label $k$ starting at $(x,y)$ has level $L_k=s-px-y$.
Read labels in decreasing level and write $D$ for the inverse descent
set of this word. For each cell under the path let $a,l$ count the
cells strictly east and north in its row and column. Use
\[
 d_p=\#\{\text{cells}:l<p(a+1),\ pa<l+1\},\qquad
 \dinv=d_p-\#\{i<j:0<L_i-L_j<1\}.
\]
For $n=0$ both statistics vanish and $D$ is empty. Fix the
unique path in this case. Henceforth assume $n>0$.
\end{definition}

\sect{Relation to the rational problem}
\begin{claim}
For $s=n$, $p=n/r$ and positive integers $n,r$, the first tie
convention realizes the rational statistics in the $r\times n$
rectangle after reflection.
\end{claim}
\begin{proof}
If $s=n$ and $p=n/r$ with $r$ a positive integer, column $1$ at
$x=r$ is forced empty. Delete it and renumber columns $2,\ldots,r+1$
as $1,\ldots,r$. Their floors are $\lfloor ni/r\rfloor$.
Reflection in the horizontal line $y=n/2$ then gives the north-east paths of
Lemma~\ref{lem:pathdinv}. Under the first perturbation,
the level of a car differs from its unperturbed level by
$\varepsilon x$. Hence a tie favors the smaller column index in
decreasing level order, exactly as in Definition~\ref{def:dinv}.
Substituting $p=n/r-\varepsilon$ gives $rl<n(a+1)$ and $na\le r(l+1)$. The
subtracted pairs are the attacks that are not increasing. Hence
the two definitions of dinv agree by Lemma~\ref{lem:pathdinv}.
\end{proof}
\begin{remark}
General
intercepts need not give rational floors of this form. For example
the four positive floors $(1,2,4,5)$ below cannot arise at height
five. A width $r<4$ has too few columns, width four gives
$(1,2,3,5)$, and every width at least five has at least five
positive floors.
\end{remark}

\sect{The level calculation}
\begin{definition}
Write $c_k$ for the column of car $k$. Set
$C_i=\#\{k:c_k\le i\}$, $a_i=H_i-C_i$, $b_i=H_i-H_{i-1}$.
Set $C_0=a_0=0$.
Put
\[
 f_i=s-p(m-i)-H_i,\qquad A_i=a_i+f_i,\qquad B_i=a_{i-1}+b_i+f_i .
\]
Use the $f_i$ as tags with scale $M=1$.
\end{definition}
\begin{claim}\label{cl:linefloors}
Two lines admit the same lattice paths if and only if they give
the same list $(H_1,\ldots,H_m)$. For either line the car-word
conditions are $a_i\ge0$ and $a_m=0$, and area is $\sum_i a_i$.
The tags are distinct, the car levels in column $i$ are
$A_i,A_i+1,\ldots,B_i-1$, and
\begin{equation}\label{eq:line}
 B_i=A_{i-1}+p\ (i>1),\qquad 0\le B_1=s-p(m-1)<p,\qquad A_m=f_m<1 .
\end{equation}
\end{claim}
\begin{proof}
Column $i$ descends from $C_i$ to $C_{i-1}$, so its top must have
$C_i\le H_i$ and the start has $C_m=H_m$. These conditions suffice.
The highest path starts at height $H_m$ and takes its east step
from column $i$ to $i-1$ at height $H_{i-1}$ for $i>1$.
It therefore recovers the list and gives the area formula.
The tags are distinct since $pj$ is nonintegral for $1\le j<m$.
Subtracting the starting heights of the south steps from the line
gives the stated levels. Consecutive values of the line differ by
$p$, giving \eqref{eq:line} with the endpoint bounds.
\end{proof}

\begin{definition}
Start with the vector $A$. For $k=1,\ldots,n$, read the current
level in column $c_k$, then increase it by one. Count the columns
$j>c_k$ whose current levels are strictly between the old and new
levels at $c_k$.
Let $d_k$ be the count at read $k$.
\end{definition}

\begin{lemma}\label{lem:lineblocks}
We have $\sum_k d_k=\dinv$. For the fixed line and
$S\subseteq[n-1]$, cutting at $S$ gives a bijection from labelled
paths with $D\subseteq S$ to the chains of Claim~\ref{cl:blocks}
with the present tags, initial integers $(a_1,\ldots,a_m)$ and
final integers $(a_0,\ldots,a_{m-1})+b$. On each block the sum of
$d_k$ over its reads counts the upward changes.
\end{lemma}
\begin{proof}
For a car of level $L$ at $(x,y)$ the cell under an earlier
east step from $(c,t)$ has arm $x-c-1$ and leg $t-y$. Its two
tests are
\[
 s-pc-t>L,\qquad s-p(c+1)-t<L+1 .
\]
The second inequality forces $t\ge y$. These are the same tests
on the initial and final levels of an east step as in
Lemma~\ref{lem:pathdinv}. Here a south step raises the level
by one and the initial level is $s-n<1\le L+1$. The same
first-return pairing gives each earlier-column vertex in
$(L,L+1)$ once. The current vertices contribute $d_k$ for
car $k$. The passed vertices and those still ahead account for
the pairs subtracted in the definition of dinv, as in that lemma.

An inverse descent is an increase of recorded levels. In a decreasing
block each column occurs at most once, so its subset of columns
recovers the block by decreasing initial level. Two selected columns
cannot cross upwards since the higher one moves first. Thus $d_k$
counts exactly the upward changes $(c_k,j)$ with $j$ unselected.
Conversely the prescribed endpoints force $a_{i-1}+b_i-a_i$
cars in column $i$. Their cumulative sums are $H_i-a_i$, so
the recovered path stays under the line.
\end{proof}

\begin{theorem}\label{th:line}
For each such line there is an involution on its labelled paths
exchanging area and dinv
and preserving $D$. For two lines admitting the same lattice paths
there is a bijection preserving all three
statistics. Either perturbation may be used independently on
each line.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:line}]
By Claim~\ref{cl:linefloors} the two floor lists agree in the
second assertion. Use Definition~\ref{def:archive} with the present $m,n,b$.
The archive and its two grades depend only on the floor list.
We check that Claim~\ref{cl:archive} still gives a matching for
each cut set $S$. The split \eqref{eq:split} uses only the balance
\eqref{eq:archive}. The factorization \eqref{eq:factor} and
Claims~\ref{cl:compare} and~\ref{cl:block} hold for any distinct
tags. For Claim~\ref{cl:extendlogs} take $M=1$, $g_i=f_i$ and $P=p$.
Equation~\eqref{eq:line} gives the required carries and
$b_1+f_1<p$. Thus the same extension applies, including for
$m=1$. For short logs on input $v$ with forward output $\mu$,
the starting area is $|v|=|\mu|$ since crossings preserve the
sum of the integers. Pass the blocks through the
forward list as in Claim~\ref{cl:archive}. Comparing the two logs
leaves exactly the chains of Lemma~\ref{lem:lineblocks}, with one
unit of dinv per upward change. The same prefix bounds give
finiteness.

Toggle the optional cuts as in the proof of Theorem~\ref{th:rat}
to obtain a matching at each exact inverse descent set. Swapping
the numerical footnote values gives the desired involution.
For two lines with the same floors, compose the matching for
the first line with the reverse matching for the second, leaving
the archive unchanged. Since both path families are ordinary,
this is a bijection preserving all three statistics.
\end{proof}

\begin{remark}
The lines $17y+25x=99$ and $17y+27x=101$ give $H=(1,2,4,5)$.
For $c=(1,2,4,3,3)$ the triples $(\area,\dinv,D)$ are
$(0,3,\{1,4\})$ and $(0,5,\{1,2,4\})$. The identity on labelled
paths therefore fails.
\end{remark}
\begin{corollary}
For unlabelled paths there is an involution exchanging area and $d_p$.
Between lines admitting the same paths there is a bijection preserving
area and taking $d_p$ to the corresponding statistic for the second line.
\end{corollary}
\begin{proof}
Use $D=[n-1]$. The labels then increase in level order, giving
one labelling of each path and no subtracted pairs.
\end{proof}

\section{Decorated parking functions and the Delta conjecture}\label{app:theta}

\subsection{The objects and the two assertions}
\begin{definition}
For $N\ge1$ we specify a parking function by a path of north and east steps
from $(0,0)$ to $(N,N)$ weakly above the diagonal and a label
on each north step. Write $a_i=y-x$ at the start $(x,y)$ of the
$i$th north step. Equivalently we have an area sequence $a_1=0$,
$0\le a_{i+1}\le a_i+1$ and positive integer labels $w_i$ strictly increasing
on rises $a_i=a_{i-1}+1$. Mark $k$ rises with stars and $l$ contractible
valleys with bullets. A valley at $i>1$ is contractible if
$a_i<a_{i-1}$ or if $a_i=a_{i-1}$ and $w_{i-1}<w_i$. Write $R,V$
for the marked sets. The content counts each label with multiplicity.
A root, or touch, has $a_i=0$. Write $j$ for the number
of unmarked roots, $d$ for the number of unmarked north steps and
$N=d+k+l$. The first step is unmarked, so $1\le j\le d$.
Standard labels use $1,\ldots,N$ once each.

For precision use the mixed statistic in \cite[Definition 2.4]{BG}.
For a starred rise let $h$ be the height $y-x$ at the shared
vertex of its two north steps. Match the rise to the two east
steps ending at the first subsequent return to height $h-1$.
Indeed the path reaches $h+1$ on the rise and ends at zero,
so the return exists and its last two steps descend through $h$.
Let $V_*$ consist of the bullets immediately following these
pairs. The area is $\sum_{i\notin R}a_i$.
For dinv count pairs $i<h$ satisfying one row of the following table.
\[
\begin{array}{lll}
 i\notin V&a_i=a_h&w_i<w_h\\
 i\notin V&a_i=a_h+1&w_h<w_i\\
 i\in V_*,\ h\in V&a_i=a_h&w_i<w_h\\
 i\in V_*,\ h\notin V&a_i=a_h&w_h<w_i .
\end{array}
\]
Subtract $|V\setminus V_*|$ and the number of pairs
$i<h$ with $i\in R,h\in V,a_i=a_h+1$.
For standard labels read in decreasing lexicographic order of
$(a_i,\ind{i\in V},i)$ and write $D$ for the inverse descent set.
\end{definition}

\subsection{The archive}
We give the final records first.
\begin{definition}
We write $q,t$ for dinv and area. To form an archive choose
$0\le p\le\min(k,l)$ and number $m=d+p$ boxes from left to right.
Give each box one token, a list of red tokens and a list of blue tokens.
Use $k-p$ red and $l-p$ blue tokens altogether. Add one token in
each of $p$ distinct boxes among the first $m-1$. Count all tokens
at each box, including those in the lists. Transfers change only
these counts, retaining the lists and the locations of the extra tokens.

We define a \emph{footnote} to be a primed or unprimed
nonnegative integer. We write $\val(f)$ for its numerical value
and $\widehat f$ for its size, which is its value plus one if
primed and its value otherwise. Each prime reverses the sign.
For $1\le h\le m$ give box $h$ the record
\[
 f^{(h)}=[L_{h-1,h},\ldots,L_{1,h},R_{1,h},\ldots,R_{h-1,h}].
\]
The first record is empty. The left indices $i$ decrease and the
right indices increase. Require $R_{h-1,h}$ unprimed for $h>1$.
Each mirror pair $L_{i,h},R_{i,h}$ transfers
$\widehat L_{i,h}+\widehat R_{i,h}$ tokens from $h$ to $i$.
Process $h$ in decreasing order, so each box receives before
it sends. Require all final counts to be nonnegative.

Let $\#L'$ and $\#R'$ count the primes in the left and right halves
of all records. We define
\[
 \dinv=\sum_{i<h}\val(L_{i,h})+\#R',\qquad
 \area=\sum_{i<h}\val(R_{i,h})+\#R',\qquad
 \sign=(-1)^{\#L'+\#R'}.
\]
Place the labels $1,\ldots,N$ in the boxes, one per remaining token,
with no order inside a box. If $w_i$ is the box of label $i$,
the descent datum is $\{i:w_i\le w_{i+1}\}$. The label sets are
part of the archive.
\end{definition}
\begin{claim}
Reversing just the numerical values of every record is an
involution exchanging area and dinv and preserving the sign, label
sets and descent datum.
\end{claim}
\begin{proof}
Reversal exchanges the values in each mirror pair and
preserves the sum of their sizes. Thus the box counts and sign
stay fixed while area and dinv are interchanged.
\end{proof}

\begin{remark}
For example, $[1',0,2',3]$ becomes $[3',2,0',1]$. Both records
send three tokens to box one and five to box two. Their contributions
to $(\dinv,\area)$ are $(2,6)$ and $(6,2)$, respectively.
\end{remark}

We will match paths to these records. At fixed touch number
we use an earlier stage of the construction to exchange red and
blue, since the last step forgets the touches. Our deletion and
several of the intermediate choices are inspired by
\cite[Sections 4--7 and Appendices A--B]{BG}. We give the switches
needed here. In particular we do not assume equality of two
path enumerators.

\subsection{Ordinary labels and inverse descents}
\begin{definition}
Fix a finite ordered alphabet $X$ of ordinary labels and mark each
occurrence of $z$ by $\mathrm{wt}(z)=z$. We use $u^d r^k s^l$
for $d$ unmarked steps, $k$ stars and $l$ bullets. Put $a=ut$.
Each $q$ adds one to dinv and each $t$ one to area.
In formulas for choices, sums denote disjoint unions, a minus
reverses sign and juxtaposition retains both choices. We write $0$
for no choices and use $1$ in operator formulas for the identity,
which contributes the blank $1_{0,\ldots,0}$.
For comparisons of families indexed by arguments and heights,
we call the family at specified values a reading. Fix the input
family, the output arguments and heights, and the total marks.
Apply operations from right to left, retaining the intermediate
arguments, heights and choices. In composing signed matchings
carry the choices in unchanged factors. Pair opposite copies of
the same choices by identity, in the order displayed when necessary.
\end{definition}
\begin{definition}
For $S_0\subseteq [N-1]$ cut the consecutive
standard labels after the members of $S_0$. Take $|X|\ge N$ for
these replacements. Replace the labels in block $i$ by the $i$th
letter of $X$. The block lengths give the content. An ordinary archive has a
set of labels in each box, one per remaining token.
\end{definition}
\begin{claim}\label{ordB:cuts}
At fixed $d,k,l$, area and dinv, replacement
is a bijection from standard paths with $D\subseteq S_0$ to paths
of the specified content. The same holds for archives, with sign
preserved. Thus signed matchings between ordinary paths and archives
for every content at fixed grades give signed matchings between
standard paths and archives at each exact inverse descent set.
\end{claim}
\begin{proof}
Number equal path labels in reading order. In each comparison
required for admissibility or dinv the smaller label must occur
later in the reading. This holds on a rise and at a marked
equal-height valley. For the last two rows of the dinv table use
that bullets precede unmarked steps at a common height.
Thus the comparison fails in both readings at a tie.
In an archive number each group of equal labels by strictly
decreasing box index. Both numberings are forced by
$D\subseteq S_0$ and invert replacement.

For exact $D=T$ take all $S_0\subseteq T$ with sign
$(-1)^{|T|-|S_0|}$. Use ordinary labels $1,\ldots,|S_0|+1$.
Keeping the standardized object fixed, toggle the first member of
$T\setminus D$ in $S_0$ if possible and restore the ordinary
labels for the new cuts. Exactly $D=S_0=T$ remains.
Compose these cancellations with the matchings for the contents.
\end{proof}

\subsection{Deleting one diagonal}
\begin{definition}
Let $\alpha$ be the word of labels of unmarked roots in path order.
Use $|\alpha|$ for word length and similarly for $\beta$.
For a word $\alpha$ put $I(\alpha)=\#\{i<h:
\alpha_i<\alpha_h\}$. Let $F_\alpha(u,r,s)$ retain each path
with unmarked root word $\alpha$, setting aside only the contributions
$u^{|\alpha|}q^{I(\alpha)}\prod_i\mathrm{wt}(\alpha_i)$.
Set $F_\emptyset=1_{0,\ldots,0}$.
After each root take all steps up to the next root or the end.
Call the north steps in this interval its descendants and those
starting at height one its children. Delete every root, reduce
all remaining heights by one, and erase
a star on the first child of a deleted root. In the remaining path
each unmarked root starts a block containing that root and the
following bullet roots up to the next unmarked root, with their
descendants. Let $\beta$ be the word of block heads.

For reconstruction record the deleted word $c_1,\ldots,c_L$,
the bullet and erased-star indicators $\delta_i,\chi_i\in\{0,1\}$
and the nonnegative integers $h_i$. In root order assign each
root $i$ the next $h_i$ blocks. The unbulleted subword is
$\alpha$, $\delta_1=0$ and $\sum h_i=|\beta|$.
A bullet requires that the previous root
has children or has a strictly smaller label than the bullet.
If $h_i>0$, the root label must be smaller than the first assigned
head. If $h_i=0$ we require $\chi_i=0$. Insert each root followed
by its blocks, raise those blocks by one and star the first assigned
head exactly when $\chi_i=1$.
These are precisely the inverse tests of \cite[Proposition 4.3]{BG}.

For $1\le b\le|\beta|$ let $o(b)$ be the index of the deleted
root assigned the head in position $b$ of $\beta$.
Set $\nu_L=0$ and, for $i<L$, set
\[
 \nu_i=\delta_{i+1}\sum_{a>i+1}
 \big(\delta_a\ind{c_{i+1}< c_a}+
       (1-\delta_a)\ind{c_a< c_{i+1}}\big)-\sum_{a>i+1}\delta_a .
\]
Let $|\delta|,|\chi|$ count ones. Put
\[
 J=\sum_{1\le i<h\le L}(1-\delta_i)\ind{c_i< c_h}-|\delta|
   +\sum_{b=1}^{|\beta|}\sum_{h=o(b)+1}^L\ind{c_h<\beta_b}
   +\sum_{i=1}^L\chi_i\nu_i .
\]
Define $W_{\alpha\beta}$ to be the family of all admissible
reconstruction data at the two fixed words, called strips, with weight
\[
 s^{|\delta|}r^{|\chi|}(ut)^{|\beta|-|\chi|}
 q^{\,J+I(\beta)-I(\alpha)}
 \prod_{\delta_i=1}\mathrm{wt}(c_i)
 \prod_{b=1}^{|\beta|}\mathrm{wt}(\beta_b).
\]
We use total degree in $u,r,s$, so a strip has degree
$|\beta|+|\delta|$.
Use $W_{\emptyset,\emptyset}=1_{0,\ldots,0}$, with other entries of that row
zero.
\end{definition}

\begin{claim}\label{cl:delete}
For each $\alpha$ deletion gives a sign- and grade-preserving bijection
\begin{equation}\label{ordB:eq:del}
 F_\alpha(u,r,s)\longrightarrow\bigsqcup_\beta W_{\alpha\beta}\times
             F_\beta(ut,r,ts).
\end{equation}
\end{claim}
\begin{proof}
The reconstruction tests give the inverse. Here is the pair count
for $J$, following \cite[Theorem 4.7]{BG}. On restoring the
roots count the increasing pairs starting at an unmarked root
and subtract one for each root bullet. An unbulleted head
sees exactly the smaller roots after its parent. These choices
give the first three terms. All comparisons internal to the
retained path persist since relative heights and order persist.
The only stars erased were on first children. For a star on
the first child of root $i$, the double east step through
height one returns to height zero just before the next root,
if there is one. Thus a bullet on root $i+1$ belongs to
$V_*$. Its restored unit cancels the subtraction for the pair
of this star and that bullet. Its new comparisons with later
roots are the two tests in parentheses in $\nu_i$. Every
bullet strictly later than $i+1$ costs one for its pair with
the star, whether or not $i+1$ is marked. The last root has
no such pairs. This gives $\sum_i\chi_i\nu_i$.
Each retained ordinary step or bullet gains one unit of area,
except the restored starred heads. This accounts for the substitutions $u\mapsto ut$ and
$s\mapsto ts$ on the remaining records and the factor
$(ut)^{|\beta|-|\chi|}r^{|\chi|}$ on the heads. The factor
$q^{I(\beta)}$ restores the pairs set aside at the next boundary.

\end{proof}

\sect{Insertion ranks}
\begin{definition}
Write $B=\alpha$ for the word of unmarked roots, $E$ for the
multiset of bullet labels and $\mathcal H$ for the multiset of heads.
Let $\lambda_z$ count occurrences below $z$ in a word or multiset,
counting repeated letters separately. Put
\[
 H_z=\lambda_z(B)+\#\{h\in\mathcal H:h>z\}.
\]
At fixed $\mathcal H$ take the disjoint union of $W_{\alpha\beta}$ over
all head words $\beta$ of that multiset, retaining the word and its
assignment to roots.
\end{definition}
\begin{claim}\label{ordB:ranks}
With no stars, at fixed $B,E,\mathcal H$ the strips correspond bijectively
to a weakly increasing list of head ranks and a strictly increasing
list of bullet ranks in $[0,H_z)$ at each $z$, of lengths the two
multiplicities at $z$. The total rank sum is the dinv exponent of
the strip. Each head carries $az$ and each bullet $sz$.
\end{claim}
\begin{proof}
Insert heads and bullets in decreasing label order into the word of
unmarked roots. Each smaller root and each larger head supplies one
position immediately after it for $z$. Place the equal heads there,
using ranks from the right, then the bullets at theirs, using ranks from the
left. Within a position the equal heads come first, followed by at most one
bullet. The head ranks count smaller old roots and larger heads to the right.
The bullet ranks count earlier smaller unmarked roots and earlier larger heads,
less one. Inserting smaller letters introduces exactly their own comparisons in
this accounting. Deleting in increasing order reverses the procedure.
Conversely, in deletion order an equal group at a position can have only heads
followed by at most one bullet. A bullet cannot take an equal first head and
two consecutive equal bullets without intervening children violate the valley
test. The predecessor of the group must be a smaller root or a larger head.
\end{proof}

\begin{definition}
For a fixed label $z$ and integer $H\ge0$ write $h_i(H)$ for weakly increasing lists of length $i$ on
$0,\dots,H-1$ with rank sum as grade. Set $h_{-1}=0$, $h_0=1$, and let
\[
 B_z(H)=\prod_{b=0}^{H-1}(1+szq^b),\qquad
 Z_i(H)=z^i h_i(H)B_z(H).
\]
\end{definition}
\begin{claim}\label{ordB:rankrec}
At fixed label, head count and total marks we have
\begin{align}
 Z_i(H+1)&\sm (1+szq^H) Z_i(H)+zq^H Z_{i-1}(H+1),\label{ordB:high}\\
 Z_i(H+1)&\sm q^i(1+szq^H) Z_i(H)+z Z_{i-1}(H+1).\label{ordB:low}
\end{align}
\end{claim}
\begin{proof}
In the first rule remove one largest rank $H$ if present. In the second remove
one zero if present. Otherwise lower all head ranks by one in the second rule.
In either case with no removal, keep the last bullet position separately.
\end{proof}

\begin{remark}
For $H=2$ and two heads, enlarging the ranks from $\{0,1\}$ to $\{0,1,2\}$ adds
$02,12,22$ at the upper end. At the lower end the lists containing zero are
$00,01,02$. The remaining three lists are $11,12,22$, obtained by raising both
old ranks. Each of the two decompositions keeps all six lists.
\end{remark}

\sect{Restoring the stars}
\begin{definition}
At fixed $B,E$ normalize each strip by removing the marks $s,z$
of each bullet of label $z$ and shifting its dinv by $1-\lambda_z(B)$.
Write $W(B,E)$ for the resulting family over all head orders and
$W_0(B,E)$ for its unstarred version without $a$. In products
concatenate head words from left to right, adding one $q$ for
each increasing pair across the join. A singleton $S$ offers any
one head with its label mark. Fix the final head multiset.
For $B=cA$, put $e=|E|$ and $v_z=\#\{w\in E:w>z\}$.
Within this subsection $X,Y$ denote the two families in the
table, with the indicated shifts.
\[
\begin{array}{lcc}
\toprule
\text{Suffix}&X&Y\\ \midrule
 W(A,E)&1&q^{-e}\\
 W(zA,E\setminus\{z\})\quad(z\text{ distinct in }E)
     &q^{-\lambda_z(A)}&q^{1+v_z-e}\\
\bottomrule
\end{array}
\]
Let $X_c$ restrict the second row to $c<z$. Give a singleton of label $i$ an
additional $\lambda_i(A\sqcup E)$ marks $q$ to obtain $S'$, and restrict $S'$ to
$i>c$ to obtain $T_c$.
Define $Z$ recursively by $Z=aX+rY+aS' Z$, with the last term
using one fewer remaining head. Write subscript $0$ for the data
with no stars and $a$ omitted. Let $\tau$ add one $q$ per head.
\end{definition}
\begin{claim}\label{ordB:dummyclaim}
At fixed $c,A,E$ and final head multiset, preserving all marks,
we have the decomposition
\begin{equation}\label{ordB:first}
 W(cA,E)=X_c+T_c Z,\qquad Z=aX+rY+aS' Z,
\end{equation}
and the bijection
\begin{equation}\label{ordB:dummy}
 Z_0\longleftrightarrow \tau Y_0+Z_0 S .
\end{equation}
\end{claim}
\begin{proof}
For no child of $c$ use $X_c$. Otherwise place its first head and then an
arbitrary ordered string of further heads. If the next root is a bullet $z$,
change it to an unmarked root of the suffix. Restoring its bullet status gives
the normalized shift $-\lambda_z(A)$. Starring the first head adds
$\lambda_z(A)+v_z+1-e$ in this case, and $-e$ when the next root is unmarked or
absent. These are precisely the terms of $\nu_i$ in the deletion rule. Each new
head sees the smaller roots of $A\sqcup E$. This proves \eqref{ordB:first} for
repeated labels as well.

Apply the unstarred decomposition with first root $\bot$ smaller
than every label. Then $T_\bot=S'$ and $(X_\bot)_0=X_0$, so
$Z_0=W_0(\bot A,E)$ by the recursion.
The dummy supplies one extra insertion position at every label.
Use \eqref{ordB:low} in increasing order of labels until the first head
of rank zero or bullet of largest rank, testing heads first at
each label. At earlier labels lower all head ranks by one and
leave bullet ranks unchanged. If no exception occurs, each head
leaves one mark and each bullet loses one through normalization.
This gives the first row of $\tau Y_0$.

If the first exception is a head, remove one head of rank zero
without changing the other ranks there or at later labels.
Earlier labels have lost one position, as required after removing
a larger head. The marks set aside from smaller heads give the
comparisons with the final singleton in $Z_0 S$. Insert rank zero
at its recorded label to invert.
If the first exception is a bullet $z$ at its largest available rank, remove it
and replace $\bot$ by $z$. At $z$ the head ranks have already been shifted and
the other bullets miss the last rank. The smaller labels have lost one position
and the larger ones keep the old positions. The removed normalized bullet
contributes one mark for each larger head. Each head of label at most $z$ has
left one mark. Each remaining bullet of label at most $z$ costs one mark
through normalization. Thus for $h$ heads the shift is $h+1+v_z-e$. This gives
the second row of $\tau Y_0$. To invert, use the final singleton
in $Z_0S$ to restore a head, the label $z$ in the second row of
$\tau Y_0$ to restore a bullet, or the first row for no exception.
Undo the rank shifts at the earlier labels.
\end{proof}

\begin{definition}
For a formal singleton $w$ define
\begin{equation}\label{ordB:ck}
 C_b(w)=\prod_{i=0}^{b-1}(a+r q^{-i})\,
              \prod_{i=1}^{b}\Lists(-r q^{-i}w),\qquad C_0=1.
\end{equation}
Keep the lists in index order. When a displayed rule moves a copy of $S$ past
other copies of $S$, keep the full word in order and change its cuts into
lists. In this way the comparisons among heads are fixed. Define
$\Psi(F)=\sum_b F_b C_b(S)$ for an unstarred family graded by head count $b$.
Call $b$ the width. Append the extra heads with the cross comparisons above.
\end{definition}
\begin{claim}\label{ordB:stars}
At fixed $B,E$ and final head multiset, preserving all marks,
\[
 W(B,E)\sm\Psi(W_0(B,E)).
\]
\end{claim}
\begin{proof}
Write $Z'=\sum_b (Z_0)_b C_{b+1}(S)$. We first match $Z'$ with
$a\Psi(Z_0)+r\Psi(Y_0)$. At width $b$ separate the choice at index
$b$ when list $b+1$ is empty. The $a$ choice gives $a\Psi(Z_0)$.
For $rq^{-b}$ use \eqref{ordB:dummy} on $(Z_0)_b$. The $b$ marks
of $\tau$ pay the shift on the $Y_0$ branch, giving $r\Psi(Y_0)$.

On the $Z_0 S$ branch, move the last singleton to the beginning of
the word of extra heads, keeping the full word in order. This reduces
the width to $b-1$. Retain the choices of $C_b(S)$ and increase the
length of list $b$ by one. Its new head contributes $-rq^{-b}$,
reversing the sign. Conversely, whenever the last list is nonempty,
shorten it by one, use the first extra head as the singleton and
invert the corresponding branch of \eqref{ordB:dummy}. The new last
list is empty and the last choice is the $r$ alternative at its new index. These operations
preserve the full head multiset and all comparisons.

In $\Psi(S'Z_0)$
the initial head contributes one to the index of $C$, giving $S'Z'$.
Thus $Z_0=X_0+S'Z_0$ and $W_0(cA,E)=(X_0)_c+T_cZ_0$ give
\[
 Z'\sm a\Psi(X_0)+r\Psi(Y_0)+aS'Z',\qquad
 \Psi(W_0(cA,E))\sm \Psi((X_0)_c)+T_cZ'.
\] For the suffixes induct on the total number of roots,
which drops by one. Within a fixed root count induct on the final head count
for $Z$. With no roots the only possible strip is empty, and $C_0$ adds no
heads. This completes the proof.

Restore $szq^{\lambda_z(B)-1}$ for each bullet $z$.
By Claim~\ref{ordB:ranks} the resulting
unstarred choices use $B$ only through the counts $\lambda_z(B)$.
\end{proof}

\subsection{Ordinary labels and auxiliary sites}
The paths use only ordinary labels. To pass from paths to the archive
we interleave the labels with auxiliary sites. Two readings will be especially
useful, forgetting a site and requiring it to be vacant. Raising
the argument at an ordinary label gives one more insertion rank.
The following signed choices play the same role at an auxiliary site.

\begin{definition}
Let $X$ be an ordered list of ordinary labels and auxiliary sites.
Each site carries its name as a mark. We define a state $f$ to be a
signed family for each choice of nonnegative integer arguments $m_z$
at ordinary labels and heights $m_x\in\{0,1,\ldots\}\cup\{\infty\}$
at auxiliary sites. At an auxiliary site we call height zero
\emph{forgetting} the site and height $\infty$ \emph{requiring vacancy}.
Write $\varepsilon f$ for the reading at all arguments and heights zero.
When just one auxiliary site is under consideration, write $f_*$
for its forgotten reading and $f_0$ for its vacant reading. Thus
$f_0$ is the reading at height $\infty$.
The constant state $1$ offers a single blank at every reading.

For finite $h\ge0$ define $I_h$ by choosing a rank $0\le i<h$ and
then taking $q^i$ or $-q^{i+1}$. Put $I_\infty=1$, $q^\infty=0$,
$e=I_1$ and $L=q-1$. Thus $I_0$ is empty. Adding any height to
$\infty$ gives $\infty$.
\end{definition}
\begin{claim}\label{ordB:interval}
For any heights $h,k$, preserving total marks, we have
\begin{equation}\label{ordB:split}
 I_{h+k}\sm I_h\sqcup q^h I_k,\qquad I_h\sqcup q^h\sm 1 .
\end{equation}
\end{claim}
\begin{proof}
For finite heights split the ranks at $h$ for the first matching.
For the second pair opposite choices of each grade from $1$ to $h$,
using the separate $q^h$ at the top. At $h=0$ keep the separate blank.
For $h=\infty$ both rules follow from the definitions. For finite $h$
and $k=\infty$ use the second matching for the first.
\end{proof}

\begin{definition}
Let $\mathsf A$ raise all arguments and heights by one, and let
$\mathsf A_{>i}$ raise only those strictly to the right of $i$.
We define a \emph{fill} by
\begin{equation}\label{ordB:D}
 \mathsf D f=\sum_{z\ {\rm ordinary}}zq^{m_z}\mathsf A_{>z} f
 +\sum_{x\ {\rm auxiliary}} Lxq^{m_x}\mathsf A_{>x}(f|_{m_x=\infty}).
\end{equation}
Thus a fill at an auxiliary site requires vacancy there on the input.
It is impossible at a site already required vacant on the output.
\end{definition}
\begin{claim}
At fixed arguments, heights and total marks, $\mathsf{A}\mathsf{D}\sm q\mathsf{D}\mathsf{A}$.
On ordinary letters alone, $\varepsilon\mathsf{D}^j f$ chooses the ordered word
$B$ of $j$ roots, with their label marks and one $q$ per increasing
pair, and takes $f$ at $(\lambda_z(B))_z$.
\end{claim}
\begin{proof}
In the first term the raised argument contributes an extra
mark, and in the second raising the height contributes it.
Starting at zero arguments, choosing $z$ raises precisely the
counts for larger labels. Thus $m_z$ counts the earlier smaller
roots when $z$ is chosen.
\end{proof}

\begin{definition}
To define the scan $\mathsf V_b f$, choose $b_i\ge0$ heads at each
site, with $\sum_i b_i=b$ and $b_i\le1$ at each auxiliary site. Put
\[
 n_i=\sum_{h<i} b_h,\qquad t_i=\sum_{h>i}b_h .
\]
Read $f$ at $n_i$ at each site, except that an auxiliary site bearing
a head requires vacancy. Keep the following independent choices.
\begin{itemize}
\item At an ordinary label $z$ take $Z_{b_z}(m_z+t_z)$.
\item At an auxiliary site $x$ choose $j\ge0$ blue marks. Put
$\lambda=m_x+t_x$ and take
\begin{equation}\label{ordB:local}
 \begin{cases}
  1 & b_x=j=0,\\
  (-x)^{b_x}(-sx)^j I_\lambda & b_x+j>0 .
 \end{cases}
\end{equation}
\end{itemize}
Sum over all allowed distributions of the $b$ heads. Define the row
$\mathsf{M}$ and its marked version $\mathsf{M}'$ by
\begin{equation}\label{ordB:M}
 \mathsf{M}=\sum_{b\ge0}\mathsf{V}_b C_b(\mathsf{D}),\qquad
 \mathsf{M}'=\sum_{b\ge0}q^b\mathsf{V}_b C_b(q\mathsf{D}).
\end{equation}
The prime adds one $q$ per head, including those from the lists.
Set $\mathsf K=1+s\mathsf D$ and $\mathsf V_{-1}=0$.
\end{definition}

\begin{remark}
At a forgotten site $x$ with two larger heads, three blue marks and
no head of its own, the choices are $(-sx)^3 I_2$. The ranks $0,1$
offer $(1,-q)$ and $(q,-q^2)$ respectively. With no larger head the
site has no available rank. At a required vacancy the same three
blue marks are allowed unconditionally.
\end{remark}

\begin{claim}\label{ordB:height}
Start with the constant blank and apply any sequence of scans,
fills and shifts. At any auxiliary site, with all other readings and
total marks fixed, the reading at height $m$ admits the signed matching
\[
                  f(m)\sm q^m f_*+I_m f_0 .
\]
\end{claim}
\begin{proof}
Use \eqref{ordB:split} on a blank and on $I_{m+t_x}$ in
\eqref{ordB:local}. A fill at the site contributes only to the first
term. A shift by $k$ uses $I_{m+k}\sm I_m+q^m I_k$ on the input
comparison. A fill elsewhere either keeps the height or raises it by
one. This proves the claim by induction.
\end{proof}

\begin{claim}\label{ordB:boundary}
At fixed arguments, heights and total marks we have
\begin{equation}\label{ordB:dummyV}
 \mathsf{A}\mathsf{V}_b\sm q^b\mathsf{K}\mathsf{V}_b+\mathsf{A}\mathsf{V}_{b-1}\mathsf{D}.
\end{equation}
\end{claim}
\begin{proof}
At an ordinary site use the same first exceptional rank as
in \eqref{ordB:dummy}. Put $Q=q^{m_z+t_z}$ and let $T_i(Q)$ be
its factor for $i$ heads. With $T_{-1}=0$, \eqref{ordB:low} gives
\[
 T_i(qQ)\sm q^i T_i(Q)+zT_{i-1}(qQ)+szQq^i T_i(Q).
\]
These branches give no exception, a head of rank zero and a
bullet of largest rank, respectively.

At an auxiliary site fix $j$ in \eqref{ordB:local} and put
$Q=q^\lambda$. With no head and $j=0$ keep the blank. With no head
and $j>0$ split $I_{\lambda+1}$ into $I_\lambda$ and $Qe$.
For finite $\lambda$ the last rank gives a fill with a blue mark
since $(-sx)e=sxL$. This leaves $j-1$ blue marks at vacancy.
At $\lambda=\infty$ we have $Q=0$ and only the first branch remains.

With one head use \eqref{ordB:split}, also at infinity, in the
form $I_{1+\lambda}\sm e+qI_\lambda$ to get
\[
              -x I_{\lambda+1}\sm -qx I_\lambda+x L .
\]
Keep the $j$ blue marks. At $j=0$ the $xL$ term removes the head.
At $j>0$ read the blank in that term as $I_{\lambda+1}\sqcup qQ$
by \eqref{ordB:split}. The first part removes the head and retains
$j$ blue marks. The second keeps the head at vacancy and uses one
blue mark for a fill, since
\[
 (-sx)^j xLqQ=(-sx)^{j-1}(-x)sxLqQ .
\]
Both choices require the original input site vacant.

Read the sites from left to right until the first choice that
removes a head or uses a new bullet position or a blue mark for
a fill. Keeping the first alternative throughout gives
$q^b\mathsf V_b$. A fill at $i$ uses $Q$ to record the larger
heads and the old argument or height. The sites to its right
still have their raised arguments, giving $sq^b\mathsf D\mathsf V_b$.
On removing a head, use it as the last fill. The earlier $q^i$'s
count the smaller heads. Earlier sites lose a larger head in
exchange for the raised argument. On the right the shifts in
\eqref{ordB:D} restore the input counts. At an auxiliary site
the fill requires vacancy, so no remaining head there is possible
in the preceding scan. This gives $\mathsf A\mathsf V_{b-1}\mathsf D$.
\end{proof}

\begin{definition}
For a mixed list $X$ fix a bound $N$ on total degree in $u,r,s$.
Define $\boldsymbol{b}_X$ by applying the rows $\mathsf{M}$ to the constant
blank from depths $N,N-1,\ldots,0$ in that order. At depth $i$
replace $(u,s)$ by $(ut^i,st^i)$.
\end{definition}
\begin{claim}\label{cl:rootB}
At the prescribed degrees and total marks, $\varepsilon\mathsf{M}\sm\varepsilon$,
and extra rows below depth $N$ give a signed matching with the
same readings of $\boldsymbol{b}_X$. For ordinary $X$ the decorated paths of
fixed content, $d,k,l$, area, dinv and $j$ unmarked roots
admit a signed matching with
\begin{equation}\label{ordB:paths}
 \varepsilon(u\mathsf{D})^j\boldsymbol{b}_X .
\end{equation}
\end{claim}
\begin{proof}
In $\varepsilon\mathsf V_b$ a largest head has no available rank at
either kind of site. With no heads all ordinary bullet intervals
are empty and every auxiliary site uses the blank in
\eqref{ordB:local}. This gives precisely $\varepsilon f$ on input $f$.
A row of degree zero also gives this constant reading, since each
head and each blue mark costs positive degree. Among $N+1$ rows
at least one has degree zero. Beyond the first such row encountered
from depth zero, use $\varepsilon\mathsf M\sm\varepsilon$.

On ordinary letters use Claim~\ref{ordB:ranks} and Claim~\ref{ordB:stars}.
The $b$ heads in the scan supply the counts $n_z$. Each fill in
$C_b(\mathsf{D})$ appends a further head and records its comparisons
with the preceding heads.
Induct on the number of remaining cars. At every join use the
continuation for the actual head word before replacing its
reading by the family at its smaller-label counts. Thus grouping
the words by multiset loses no ordering choices. The substitutions
at successive depths supply the area shifts. Finally the $j$
fills restore the original root word and its comparisons.
\end{proof}

\sect{The two extreme ranks}
\begin{definition}
Put $w=\mathsf{D}$, $C_b=C_b(w)$ and $C_b^+=C_b(qw)$.
In \eqref{ordB:ck} keep the $b$ choices $a$ or $rq^{-i}$,
$0\le i<b$. Record the extra heads by their ordered word of
fills and a weakly increasing list of ranks, one per fill. A rank
$i$ contributes $-rq^{-i}$. Its multiplicity is the length of list
$i$ for $C_b$ and list $i+1$ for $C_b^+$. When removing or reinserting
a rank, change only the cuts in the fill word. This keeps all
comparisons among heads.

The ranks for $C_b$ range from $1$ to $b$, and those for $C_b^+$
from $0$ to $b-1$. An empty range permits only the empty word.
Define $R_b$ by allowing ranks $0,\ldots,b$, and put
\[
 Q_b=(a+r)R_b,\qquad \Delta_b=I_b R_b .
\]
Write $M=\mathsf{M}$, $T=\mathsf{M}'$, $Q=\sum_{b\ge0}\mathsf{V}_b Q_b$ and
$\Delta=\sum_{b\ge0}\mathsf{V}_b\Delta_b$.
\end{definition}

\begin{claim}\label{ordB:cutsrow}
At fixed arguments, heights and marks there are signed matchings
\begin{align}
 \Delta_b&\sm C_b-q^b C_b^+,&
 q^b C_b&\sm q^b C_b^+-rw\Delta_b,\label{ordB:extremes}\\
 \mathsf{A} M&\sm \mathsf{K} T+\mathsf{A} Qw,&
 \mathsf{A} Q&\sm a\mathsf{A} M+r\mathsf{K} T.\label{ordB:twoends}
\end{align}
In particular $\Delta\sm M-T$.
\end{claim}
\begin{proof}
In $R_b$ set aside a zero rank if present. Alternatively, set
aside a rank $b$ if present. In either case take the first fill
of the word when a rank is removed. These two cuts give
\[
 R_b=C_b-rwR_b=C_b^+-rq^{-b}wR_b,\qquad
 C_{b+1}^+=(a+rq^{-b})R_b .
\]
The last decomposition records the choice at $i=b$.
At $b=0$ the family $\Delta_0$ is empty. Pair the two blanks on
the right of the first comparison of \eqref{ordB:extremes} and
keep the blank on each side of the second. For $b>0$ use
$I_b\sm1-q^b$ by \eqref{ordB:split}.
In the unshifted copy of $R_b$ in $\Delta_b$, change one zero to
$b$ and pass to the negative copy. Its $q^b$ pays for this change.
Undo by changing one $b$ to zero. The remaining choices give the
first matching in \eqref{ordB:extremes}. For the second, read $q^b R_b$ by
the two cuts and move the
separated terms to opposite sides with signs reversed.

Apply \eqref{ordB:dummyV} with $C_b^+$ carried throughout.
Moving the exceptional head branch to the other side and indexing
it by the number $b$ of remaining heads gives
\[
 \mathsf{K} T\sm\sum_{b\ge0}\mathsf{A}\mathsf{V}_b(C_b^+-wC_{b+1}^+).
\]
If the separated head carries $rq^{-b}$, restore rank $b$.
Together with $C_b^+$ this gives $R_b$. If it carries $a$,
keep the distinguished fill. Thus the choices in parentheses
give $R_b-awR_b$. Cutting now at zero gives $C_b-wQ_b$, which
proves the first matching in \eqref{ordB:twoends}.

Finally split the $a$ choice of $Q_b$ at zero. With no zero we
obtain $aC_b$. With a zero we obtain $-arwR_b$, which together
with the $r$ choice gives $r(R_b-awR_b)$. This proves the second
matching.
\end{proof}

\sect{Moving an end site}
\begin{definition}
Fix a mixed list $X$ and an auxiliary site $x$ outside $X$.
We compare the orders $X,x$ and $y,X$ with $y=tx$.
In tables use the end readings $0,*$ in that order for both
rows and columns. Columns specify input readings and rows specify
output readings. Thus the first row requires vacancy on the output
and the second forgets the end site. Use these tables on states
obtained from the constant blank by scans, fills and shifts,
taking disjoint unions with fixed additional marks as needed.
Claim~\ref{ordB:height} then applies at every intermediate fill.
All operators on the remaining sites act on $X$. Put
\[
 p=1+rx,\qquad l_v=1-rsvw,\qquad \rho_v=v(rsy-a)
 \quad(v=x,y),\qquad B_0=l_x\Delta-x\mathsf{A} Q.
\]
At depth $i$ use $ut^{i+1}$ and $st^i$ for $a$ and $s$, respectively.
Thus $l_x,\rho_x$ at the next depth are $l_y,\rho_y$ at this depth.
\end{definition}

\begin{claim}\label{ordB:mark}
Let $D_L,D_R$ denote the fill with the auxiliary site at the
left and right ends respectively. Write $E_b=r(q^{-b}-1)R_b$.
At fixed arguments, heights and marks the extra fills admit the
signed matchings
\[
 C_b(D_L)\sm\begin{pmatrix}C_b&0\\ yE_b\mathsf{A}&C_b\end{pmatrix},
 \qquad
 C_b(D_R)\sm\begin{pmatrix}C_b&0\\ (x-w)E_b&C_b^+\end{pmatrix}.
\]
\end{claim}
\begin{proof}
By \eqref{ordB:D} the single fills have tables
\[
 D_L\sm\begin{pmatrix}w&0\\ Ly\mathsf{A}&w\end{pmatrix},
 \qquad D_R\sm\begin{pmatrix}w&0\\ L(x-w)&qw\end{pmatrix}.
\]
A fill at $y$ raises all arguments and heights on $X$. A fill in
$X$ raises the height at $x$. At height one the input reading admits
a signed matching with $q f_*+(1-q)f_0$ by Claim~\ref{ordB:height}. Together with the fill
at $x$ itself this gives the second row of $D_R$.

The diagonal entries keep the same reading throughout. Otherwise
mark the unique position where it changes. Count positions from
the right in the left table and from the left in the right table.
The ranks and the word are independent data. Assign the ranks
in increasing order of position with repetitions allowed, keeping
the word itself in place. Position $h$ gives $Lq^{h-1}$ apart
from the choice $y\mathsf{A}$ or $x-w$. On the left, move $\mathsf{A}$ past
$h-1$ fills by $\mathsf{A} w\sm qw\mathsf{A}$. On the right, the preceding
$h-1$ fills each give a mark. For the $-w$ choice retain the
complete word, distinguishing the first fill in the output.

Delete the marked rank $i$ and lower the preceding $h-1$ ranks
by one. This accounts for $q^{h-1}$ and leaves ranks in $[0,b]$.
To invert for $1\le i\le b$, split the shortened list into
entries less than $i$ and entries at least $i$. Raise every
entry of the first part by one and insert $i$ between the two
parts. This recovers the position even among equal ranks.

The two choices at $i$ contribute $rq^{-i}$ and $-rq^{1-i}$.
Pair the positive choice at $i$ with the negative one at $i+1$
on the same shortened list. The two endpoints give $E_b$.
At $b=0$ there is no marked position and the two endpoints cancel.
\end{proof}

\begin{remark}
The ranks $(1,2,\underline{2},4)$ become $(0,1,4)$.
To restore the marked $2$, raise the first two entries and
insert it in position three.
\end{remark}

\begin{definition}
Apply a finite sequence of consecutive rows starting from the
constant blank at the deepest end, as in Claim~\ref{cl:rootB}.
Write $F$ for the resulting state on $X,x$ and $G$ for that on
$y,X$. A prime on $F,G$ omits the top row, the one applied last.
Write $V$ for $F_0$ with zero blue marks at $x$ in the top row,
allowing either head count there. At vacancy the number of those
marks is independent of the other choices by \eqref{ordB:local}.
For zero rows let $F,G,V$ be the constant blank.

Define $W=l_xG_*+\rho_x\mathsf A G_0$. For a nonempty sequence
define $C$ to be the next reading of $W$ with an additional list
of blue marks at $y$. Thus
\[
 C=\bigsqcup_{j\ge0}(-sy)^j
       \bigl(l_yG'_*+\rho_y\mathsf A G'_0\bigr).
\]
The factors $l_y,\rho_y$ use the current parameters by the depth
convention above.
\end{definition}

\begin{claim}\label{ordB:tablesclaim}
For a nonempty sequence of rows, at fixed arguments and heights
on $X$ and fixed total marks, the top row gives signed matchings
\[
\begin{aligned}
 F_*&\sm T F'_*+p\Delta F'_0, & V&\sm T F'_*+B_0 F'_0,\\
 G_*&\sm T G'_*+\Delta C, &
 G_0&\sm\sum_{j\ge0}(-sy)^j(M G'_* - yQ\mathsf{A} G'_0).
\end{aligned}
\]
\end{claim}
\begin{proof}
\emph{Right end.}
A forgotten rightmost site has height zero and no larger head.
It can carry neither a head nor a blue mark. If we require vacancy
and prescribe zero blue marks there, a head at $x$ contributes $-x$
and raises all remaining output arguments and heights. With no
head there the input height at $x$ is $b$, the number of heads on
$X$. By Claim~\ref{ordB:height} the two scan readings at total
width $b$ therefore give
\[
 \begin{pmatrix}
 (1-q^b)\mathsf{V}_b-x\mathsf{A}\mathsf{V}_{b-1}&q^b\mathsf{V}_b\\
 (1-q^b)\mathsf{V}_b&q^b\mathsf{V}_b
 \end{pmatrix}.
\]
Here and below use $I_b\sm 1-q^b$ by \eqref{ordB:split}.
Compose this table with the second table of
Claim~\ref{ordB:mark}. In the forgotten row the second column is $T$. The
first uses
\[
 (1-q^b)C_b+q^b(x-w)E_b\sm p\Delta_b.
\]
Indeed the $x$ choice gives $rx\Delta_b$. The $-w$ choice restores the
sequences containing a zero. Those were omitted in both copies of $C_b$.

\emph{The extra fill at vacancy.}
The first column contributes an extra term
$-x\sum_{b\ge0}\mathsf{A}\mathsf{V}_b C_{b+1}$. We have
\begin{equation}\label{ordB:extraterm}
 \sum_{b\ge0}\mathsf{A}\mathsf{V}_b C_{b+1}\sm a\mathsf{A} M+r\mathsf{K} M .
\end{equation}
Use the last-list argument of Claim~\ref{ordB:stars} with
$\mathsf A\mathsf V_b$ in place of $(Z_0)_b$ and
\eqref{ordB:dummyV} in place of \eqref{ordB:dummy}.
For an empty last list keep the $a$ choice and apply the scan to
the $rq^{-b}$ choice. The $q^b$ pays for the shift on
$\mathsf K\mathsf V_b$. A pair crossing to the other scan branch
cancels against a nonempty last list at width $b-1$ by moving
the cut past one fill. Pairs internal to either side of
\eqref{ordB:dummyV} stay on that side.

Thus the first column has choices $p\Delta-x(a\mathsf{A} M+r\mathsf{K} M)$. In
the last $M$ use $\Delta+T$ by Claim~\ref{ordB:cutsrow}. The two copies of
$rx\Delta$ cancel, leaving $l_x\Delta-x(a\mathsf{A} M+r\mathsf{K} T)$. This is $B_0$ by
\eqref{ordB:twoends}. All paired branches keep the same exterior choices.

\emph{Left end.}
Fix the number $j$ of blue marks at $y$ and carry $(-sy)^j$.
With no head there, use a blank at vacancy. When forgetting $y$,
use a blank if $j=0$ and $I_b$ otherwise, where $b$ counts the
heads on $X$. A head at $y$ raises all remaining input arguments
and heights. Its choices at vacancy and on forgetting are
$-y\mathsf{A}$ and $-y I_b\mathsf{A}$, respectively.

Compose with the first table of Claim~\ref{ordB:mark}. When $y$
has a head, moving the shift past the extra fills changes
$C_{b+1}$ to $C_{b+1}^+$. Thus in the vacant row the second
column gives $M$. The first uses
\[
 E_b-C_{b+1}^+\sm -Q_b ,
\]
by pairing the opposite $rq^{-b}R_b$ choices. The factor $y$
and final shift give the term $-yQ\mathsf{A}$.

In the forgotten row at $j=0$ the two columns use
\[
 C_b\sm q^b C_b^++\Delta_b,\qquad
 E_b-I_b C_{b+1}^+\sm -a\Delta_b .
\]
Use \eqref{ordB:extremes} for the first and pair opposite
$rq^{-b}I_b R_b$ choices for the second. At $j>0$ use
\[
 I_b C_b\sm\Delta_b+rw\Delta_b,\qquad
 I_b(E_b-C_{b+1}^+)\sm -(a+r)\Delta_b .
\]
For the first, split $I_b C_b$ as $C_b-q^b C_b$ and apply
both comparisons of \eqref{ordB:extremes}. For the second use the
vacant comparison above. The term $q^b C_b^+$ at $j=0$ gives $T$.
The other branches give $\Delta C$. Indeed, count the $-sy$
in $-rsyw$ or $rsy^2$ as one of the $j$ blue marks. At $j=0$
the choices following $\Delta$ are $G'_* -ay\mathsf A G'_0$.
At $j>0$ we also have $rwG'_* -ry\mathsf A G'_0$.
These last two choices tell us when to return a blue mark to
$l_y$ or $\rho_y$.
\end{proof}

\sect{Where the red marks come from}
\begin{definition}
For a nonempty sequence put $Z=T G'_*$ and define
\begin{equation}\label{ordB:H:rest}
 J=(-rsxw)Z\ \sqcup\ l_x\Delta C\ \sqcup\ \rho_x\mathsf A G_0 .
\end{equation}
In $Z\sqcup J$ retain which of the two families was used.
\end{definition}
\begin{claim}\label{ordB:H:red}
At fixed arguments and heights on $X$ and fixed total marks, for
a nonempty sequence of rows there are signed matchings
\begin{equation}\label{ordB:H:issue}
 W\sm Z\sqcup J,\qquad B_0 C\sm J\sqcup(-rx) Z .
\end{equation}
\end{claim}
\begin{proof}
In $W$ apply $G_*\sm Z+\Delta C$ from
Claim~\ref{ordB:tablesclaim}. The blank of $l_x$ on $Z$ gives
$Z$ and the three remaining branches give $J$.

For the second matching the term $l_x\Delta C$ is common to
both sides. Compare $-x\mathsf A Q C$ with the remaining choices,
using the vacant reading of $G_0$ in Claim~\ref{ordB:tablesclaim}.
On $G'_0$ the alternatives agree directly since
$x\rho_y=y\rho_x$. On $G'_*$ count the extra $-sy$ from
$-rsyw$ on the left and from $rsy$ in $\rho_x=x(rsy-a)$ on
the right. At positive blue count $j$ we need
\[
                 \mathsf{A} Q+r\mathsf{A} Qw\sm (a+r)\mathsf{A} M .
\]
Use \eqref{ordB:twoends} to replace $\mathsf{A} Q$ by $a\mathsf{A}
M+r\mathsf{K} T$. Now $r\mathsf{K} T+r\mathsf{A} Qw$ gives $r\mathsf{A} M$
by the other comparison of \eqref{ordB:twoends}. Keep $j$ fixed. At $j=0$ we
have instead
\[
             -x\mathsf{A} QG'_*\sm -xa\mathsf{A} MG'_* -rsxwZ-rx Z .
\]
Indeed \eqref{ordB:twoends} gives the $a$ choice and $-rx\mathsf{K} T G'_*$.
The $sw$ choice of $\mathsf{K}$ gives the first term of $J$ and its blank
gives the last term displayed. This is the red mark in \eqref{ordB:H:issue}.
\end{proof}

\begin{claim}\label{ordB:ends}
For a mixed list $X$ fix the arguments and heights on $X$ and all
total marks. Take at least as many rows as the prescribed total
degree in $u,r,s$. There are signed matchings
\[
 F_*\sm G_*,\qquad pV\sm W,\qquad
 V\sm\bigsqcup_{b\ge0}(-rx)^b W .
\]
In particular the full vacancy reading $F_0$ matches $W$ with
$b$ red marks $-rx$ and $j$ blue marks $-sx$, for all $b,j\ge0$
allowed by the grade.
\end{claim}
\begin{proof}
Induct on the number of rows, with degree zero on zero rows. Use a blank for
$V$ there. At the next row $TF'_*\sm Z$. Indeed the positive-degree part of
$T$ permits induction, and the constant part reads both inputs at
$\varepsilon_X$, giving a blank by Claim~\ref{cl:rootB}. Now $\Delta_0$ is
empty. At each positive width the original heads cost at least one degree,
and $Q_b$ always has an extra $a$ or $r$. Thus both $\Delta$ and $B_0$ cost
positive degree, so the induction applies to every vacancy comparison
following either of them.

One row deeper, $F'_0$ consists of $V'$ with a list of blue
marks $-sy$. For the first two matchings keep this list and
apply the second induction hypothesis to $pV'$. This matches
$pF'_0$ with $C$. Claim~\ref{ordB:tablesclaim} gives
$F_*\sm Z+\Delta C\sm G_*$. For $pV$ it gives $pZ+B_0 C$, since the optional
$rx$ travels unchanged past $B_0$. Use Claim~\ref{ordB:H:red}. Pair the $rx
Z$ choice of $pZ$ with the $-rx Z$ choice of \eqref{ordB:H:issue}. The other
branches give $Z+J\sm W$.

For the third matching start anew from $V\sm Z+B_0 F'_0$.
There is no optional $rx$. Keep the blue list and apply the
third induction hypothesis to $V'$, giving $C$ with $b$ red
marks $-rx$ for some $b\ge0$. Carry these marks through
Claim~\ref{ordB:H:red}. The complete reading is now
\[
 \begin{array}{c|c}
 \text{branch}&\text{output}\\ \hline
 Z\text{ from }TF'_* & Z\text{ with zero red marks}\\
 J\text{ from }B_0C & J\text{ with }b\text{ red marks}\\
 (-rx)Z\text{ from }B_0C & Z\text{ with }b+1\text{ red marks}.
 \end{array}
\]
These cases are disjoint. For a $Z$ choice with a positive number of red
marks use one for the current row and carry the rest to the continuation.
For a $J$ choice carry all its red marks to the continuation. Thus each
choice of $Z+J$ occurs with every permitted number of red marks. Apply the
matching back to $W$ with that number fixed. Each step uses the same finite
signed composition when a local matching has internal pairs. Finally
restore the list of $-sx$ marks to pass from $V$ to $F_0$.
\end{proof}

\begin{remark}
Three red marks on a $Z$ choice use the $-rx Z$ branch with two marks from
the continuation. Three marks on a $J$ choice all come from the
continuation.
\end{remark}

\sect{Crossing an ordinary letter}
\begin{definition}
Let auxiliary $x$ and ordinary $z$ be consecutive. Use $L,R$ for
the orders $x,z$ and $z,x$, keeping all other sites in place.
In order $i$ let $E_m^i$ set both the argument at $z$ and the height at $x$ to $m$.
Let $f_0^i(m)$ require vacancy at $x$ and use argument $m$ at $z$.
\end{definition}
\begin{lemma}\label{ordB:mixed}
For $\boldsymbol b$ and after any number of further fills, at fixed
other arguments, heights and total marks, we have signed matchings
for every $m\ge0$,
\begin{align}
 E_m^L&\sm E_m^R,\label{ordB:diag}\\
 x f_0^L(m+1)&\sm (x-z)f_0^R(m)+zE_m^R.\label{ordB:cross}
\end{align}
\end{lemma}
\begin{proof}
The blank satisfies both comparisons. A fill outside the pair raises
both readings or neither. Let $E^{\rm aux}_{m+1}$ denote $E_m^R$
with only the auxiliary height raised by one. A fill in the pair
gives the following readings in \eqref{ordB:diag},
\[
 zq^m E_m^L+L xq^m f_0^L(m+1),\qquad
 zq^m E_{m+1}^{\rm aux}+L xq^m f_0^R(m).
\]
By Claim~\ref{ordB:height} and \eqref{ordB:split} we have
$E_{m+1}^{\rm aux}\sm q E_m^R+e f_0^R(m)$. The two input
comparisons now give \eqref{ordB:diag}. Vacancy allows only the
ordinary fill, giving $zq^{m+1}f_0^L(m+1)$ and $zq^m f_0^R(m)$
at the respective arguments. Substitution gives \eqref{ordB:cross}.

For a scan fix the exterior choices, $i$ heads in the pair,
$n$ heads to its left and $t_0$ to its right. Put $H=m+t_0$,
$Q=q^H$, $Z_i=Z_i(H)$ and $Z_i^+=Z_i(H+1)$. For the input write
\[
 F=f_0^R(n),\quad G=E_n^R-F,\quad E=F+G,\quad
 P=x f_0^L(n+1)\sm xF+zG .
\]
In $E$ cancel the two opposite copies of $F$ to recover $E_n^R$.
Use the input matching \eqref{ordB:diag} for $E_n^L$.
We use two comparisons for $i\ge1$,
\begin{equation}\label{ordB:H:ranks}
 I_i Z_i\sm z I_{H+i-1} Z_{i-1},\qquad
 I_H Z_{i-1}^+\sm(1+szQ) I_{H+i-1} Z_{i-1}.
\end{equation}
For $H,i\ge1$ write a weakly increasing rank list as a word of
heads and separators, with each head preceded by as many separators
as its rank. Number positions from zero.

In the first comparison use $i$ heads and $H-1$ separators.
Use the rank of $I_i$ to distinguish a head from the left.
Delete it and record its position from the left in the full word
as the rank of $I_{H+i-1}$. This position is its old rank plus
the number of preceding heads. Keep its $z$ and all bullets.

For the second use $i-1$ heads and $H$ separators. Use the rank
of $I_H$ to distinguish a separator from the right. Delete it
and record its position from the right. The head ranks lose one
per following head, which together with the following separators
gives the recorded position. Keep the possible top bullet $szQ$
separately. Both deletions keep the choice $1,-q$ of the interval
and are inverted by reinsertion at the recorded position. For
$H=0$ both comparisons have empty sides.
At $i=0$ omit all terms with $Z_{-1}$ or $Z_{-1}^+$.

For $j$ auxiliary blue marks put $U_j(b)=1$ if $j=0$, and $U_j(b)=I_b$
otherwise. Keep the factor $(-sx)^j$ and take the union over $j$
at fixed total marks. A top bullet links consecutive values of $j$.
The contributions at $j$ to the two readings in \eqref{ordB:diag} are
\begin{align*}
  &U_j(H+i) Z_i E-I_{H+i-1} Z_{i-1} P,\\
  &U_j(H) Z_i(F+q^iG)-x I_H Z_{i-1}^+F .
\end{align*}
The first term in each line has no head at $x$. A head there on
the left sees $i-1$ larger heads and raises the input at $z$.
On the right it gives $z$ another rank. Without this head, the
input height at $x$ on the right is $n+i$, giving $F+q^iG$ by
Claim~\ref{ordB:height}.

The $G$ terms agree by the first matching in \eqref{ordB:H:ranks}. For $j>0$
use $I_{H+i}=I_i+q^i I_H$ first. For the $F$ terms use the second matching
in \eqref{ordB:H:ranks} on the last term. Its choice without the new top
ordinary bullet matches the head term on the first line. Exchange the
top bullet at $z$ for one more blue mark at $x$, taking $j$ to $j+1$.
Indeed $(-sx)^j(-x)szQ=(-sx)^{j+1}zQ$. The first matching in
\eqref{ordB:H:ranks} and the split $I_{H+i}=I_H+q^H I_i$ give
exactly the extra $q^H I_i Z_i$ on the first line.

For the vacant outputs the two readings with $(-sx)^j$ retained are
\[
    Z_i^+ E-Z_{i-1}^+ P,\qquad Z_i(F+q^iG)-x Z_{i-1}^+ F .
\]
Combine $x-z$ times the second with $z$ times the right reading of
\eqref{ordB:diag}. For the head terms use $1-I_H\sm Q$. For the terms
without a head at $x$, the $z$ choices cancel at $j=0$ and give $-zQ$ at
$j>0$. Send the latter to the top ordinary bullet at $j-1$. The resulting
family at each $j$ is
\[
       x(1+szQ) Z_i(F+q^iG)+x(zQ-x)Z_{i-1}^+F .
\]
On the left, multiply the first vacant reading by $x$, use $P\sm xF+zG$ and
split the ordinary ranks at the upper end on $F$ and the lower end on $G$ by
\eqref{ordB:high} and \eqref{ordB:low}. The $xzZ_{i-1}^+G$ choices pair and
give the same expression.
\end{proof}

\begin{remark}
After one fill on these two sites starting at $1$, the vacant
reading in either order is $zq^m$. Equation~\eqref{ordB:cross}
reads $xzq^{m+1}\sm xzq^m+zq^m(q-1)x$. Pair the two opposite
choices of grade $m$. The $x$ in \eqref{ordB:cross} is one
prescribed mark. Removing it shifts a grade by one.
\end{remark}

\sect{Crossing another auxiliary site}
\begin{definition}
At the two consecutive sites $z,x$ denote the readings with both forgotten,
both vacant, only $x$ vacant and only $z$ vacant by $P,R,C,D$, respectively.
An unspecified site is forgotten. Define $\mathcal T$ by replacing
$z^a x^b$ with the following alternatives, keeping all other data.
Take $z^b x^a$ or choose one edge of the monotone walk from $b$ to $a$. An up
edge with lower endpoint $i$ offers $L z^i x^{a+b-i}$ and a down edge its
negative. Put $H_j=\bigsqcup_{i=0}^j z^i x^{j-i}$, taking negative
subscripts to mean empty.
\end{definition}

\begin{definition}
For the following comparison give each site a possible tag.
A tag at height $m$ contributes $q^m$, so it is forbidden at
vacancy. In a scan at a site with a head or blue marks, replace
$I_{m+t}$ by a blank or a tag with factor $-q^t$, where $t$
counts larger heads. A site with neither heads nor blue marks has no tag.
A fill at the site gives a tag with its usual factor $L$ and
name. These tags record all dependence on the two heights.

Call a family symmetric here if it has a sign-preserving
bijection exchanging its $z,x$ counts and preserving the other
grades. For such a family $U$ define the following choices with
one tag, omitting the height contribution in the table.
\[
 \begin{array}{c|cc}
 &\text{tag at }z&\text{tag at }x\\ \hline
 V(U)& zU&xU\\
 W(U)& qU&U
 \end{array}
\]
\end{definition}

\begin{claim}
Starting with the constant state, apply any sequence of fills,
simultaneous raises and scans. At fixed arguments, heights and
total marks the resulting reading admits a signed matching with
a union of four families. Two symmetric families $A,B$ carry
neither tag and both tags, respectively. The other two families
are $V(U),W(J)$ with $U,J$ symmetric. The four underlying
families are independent of the two heights.
\end{claim}
\begin{proof}
By \eqref{ordB:split} the two choices for $I_{m+t}$ are a
signed matching, including at vacancy where the tag is absent.
The initial choice has neither tag. An outside fill or simultaneous raise
treats both sites alike. An inside fill on $A$ gives $L V(A)$. With one old
tag the fill must use the other site. The two possibilities on $V(U)$ give
$Lzx(1+q)U$ and on $W(J)$ they give $Lq(z+x)J$, both with two tags. Two old
tags preclude the fill.

In a scan, absorb the marks from smaller exterior heads into the inputs,
equally for each tag. Let $t_0$ count the larger exterior heads, put
$Q=q^{t_0}$ and fix $j$ blue marks. Carry the common $(-s)^j$ and a minus
for each head. Whenever a headless site receives a tag, reserve one blue
mark there. All other blue marks are freely distributed by the choices $H_d$
for the remaining number $d$.

With no heads in the pair the input at the two sites, after absorbing the
common raise, is symmetric since the single tags give $(z+x)U$ and $(1+q)J$.
Keep it throughout. The three choices of zero, one and two tags give
respectively $H_j$, $-Q V(H_{j-1})$, $Q^2zxH_{j-2}$. With two heads only $A$
contributes. Keep $zxH_j A$. The three choices give $1$, $-Q W(1)$ and
$qQ^2$ because the first site sees one additional larger head.

With one head the input must be vacant there. Let $T=A+qJ$. A head at $z$
permits $T+qxU$ and one at $x$ permits $T+zU$. Indeed, a surviving input tag
at the later site gets one more mark. Classify the output by its tag
positions.
\[
\begin{array}{ll}
\toprule
\text{Output tags}&\text{Choices}\\ \midrule
\text{neither}&H_j\bigl((z+x)T+(1+q)zxU\bigr)\\
\text{headed site only}&-QH_j\bigl(V(T)+W(zxU)\bigr)\\
\text{headless site only}&-QzxH_{j-1}\bigl(W(T)+V(qU)\bigr)\\
\text{both}&Q^2zxH_{j-1}\bigl((1+q)T+q(x+z)U\bigr)\\ \bottomrule
\end{array}
\]
For the second line $z(T+qxU)$ and $x(T+zU)$ give the indicated tag columns.
In the third line the head and reserved blue mark supply $zx$. Tagging $z$
gives $q(T+zU)$ since the head is at $x$, and tagging $x$ gives $T+qxU$. The
last line keeps those choices with the other tag as well. This specifies the
correspondence in both directions, since the tag positions and branch
determine the head position, with the two choices in $1+q$ distinguished by
the extra comparison. Products and unions of symmetric families keep their
component exchanges.
\end{proof}

\begin{claim}\label{ordB:two}
For $\boldsymbol b$ and after any number of further fills, at fixed
remaining arguments, heights and total marks, there are signed matchings
exchanging the $z,x$ counts in each of $P,R$, and
\[
                    \mathcal T C\sm qD+eR .
\]
The right side matches the reading with $z$ vacant and $x$ at height one.
\end{claim}
\begin{proof}
At two vacancies use $A$. At two forgotten sites exchange counts
in $A,B,(z+x)U,(q+1)J$. For the last comparison, $C$ matches
$A+zU+qJ$ and the desired height-one reading matches $A+qxU+qJ$.

The walk $\mathcal T$ carries symmetric factors. For a factor
with counts $(c,d)$ attached to counts $(a,b)$, split the walk
from $b+d$ to $a+c$ at $b+c$, pairing opposite traversals of
each backtracked edge. The first pieces cancel under the
exchange of $c,d$ and the second pieces retain the factor. Use
the same exchange on the main term. The operation fixes a blank
and takes $z$ to $qx$ by pairing the opposite $x$ choices.
This matches $\mathcal T C$ with $A+qxU+qJ$.
By Claim~\ref{ordB:height} at height one the latter reading
matches $qD+eR$.
\end{proof}

\subsection{From vacancies to draws}
\begin{definition}
A pool consists of sources of the following kinds. Its ordinary
labels and auxiliary sites form the passive list. A draw of size
$k$ records how many of its $k$ letters each source supplies and
which choices are primed. Sources are available afresh at each draw.
\begin{itemize}
\item An ordinary label $z$ offers one optional letter $-z$.
\item A passive auxiliary site $x$ supplies $b\ge0$ letters with
mark $x^b$. For $b>0$ we may prime the choice, giving $-qx^b$
instead. A free list at $x$ permits only the unprimed choice in that draw.
\item A left transfer to an earlier name $v$ has value $d\ge0$
and prime bit $p\in\{0,1\}$. It supplies $d+p$ letters with
mark $(-1)^p q^d v^{d+p}$. Each such letter requests one letter
in the draw at $v$.
\end{itemize}
\end{definition}

\sect{Three transfers}
\begin{definition}
Consider a draw at $v$ followed by one at $w$. Let $a$ count the
free letters from $x$ at $v$. At $w$ take $b$ letters directly
from the passive site $x$ with prime bit $e\le b$, and a left
transfer to $v$ of value $d$ with prime bit $p$. These are the
three transfers $v\to x$, $w\to x$, $w\to v$. Write $T=a+b$.
\end{definition}
\begin{claim}\label{ordB:routes}
Fix $T$, the number $b+d+p$ of letters supplied at $w$ and
the dinv contribution $d+e$. There is a cancellation of all choices
except those with $e=0$ and either
\[
 a=0,\quad d+p>0,\qquad\text{or}\qquad a=T,\quad d=p=0 .
\]
\end{claim}
\begin{proof}
With coordinates $(a,b,e,d,p)$ use
\[
\begin{array}{rcll}
 (a,b,1,d,p)&\longleftrightarrow&(a+1,b-1,0,d+1,p)&(b>0),\\
 (a,b,0,0,1)&\longleftrightarrow&(a-1,b+1,0,0,0)&(a>0).
\end{array}
\]
The first pair routes one primed letter through $v$. The second
sends one letter directly to $x$ and removes the left prime.
Each pair changes one prime and preserves the specified counts,
hence also the balance $d+p-a$ at $v$. In the first line the
reverse requires $e=0$, $a>0$ and $d>0$. When $d=e=0$, the
second line pairs every primed left choice with $a>0$ and every
unprimed choice with $b>0$. This leaves precisely the stated cases.
\end{proof}
\sect{A queue of names}
\begin{definition}
At birth append a draw from the current pool to the active list.
Its name $z$ is its birth index. Retirement removes the selected name
from the list. Fix a selection rule depending only on the ordered
active names, for example oldest first. The rule is external to the record.
Each occurrence of $z$ in its own or a later choice demands one
letter in its draw. Resolve demands in reverse birth order, replacing
each name by the marks of its draw. All draws after the birth of
$z$ allow left transfers to $z$.

Initially the pool consists of the optional letters of $X$.
Give birth to $j$ active names $z$ in order, each with mark $-uz$.
Select an active name $x$. Give it lists of $-rx,-sx$.
Retire $x$ and optionally give birth to a child $z$ carrying
$x(rs z-a)$. For this child's draw alone include a free
list at $y=tx$. After either choice make $y$ a passive source
for later draws. Left transfers to $x$ remain available. Stop
when there are no active names.
\end{definition}
\begin{remark}
For example, if the sole initial name $x$ has a child $z$
by the choice $-utx$ and there are no other marks, the child
draw is empty. The parent asks for two letters. With $rs xz$
instead the child asks for one letter, which can itself add
a demand at $x$.
\end{remark}

\sect{Testing a vacancy}
\begin{definition}
A list consists of passive sites followed by a block $I$ of required vacant
auxiliary sites. We test one further auxiliary site $x$ in the passive part for
vacancy. Before it, set all arguments and heights to zero. After it,
set the argument or height at each passive site to one.
Read the state $\mathsf{D}^j\boldsymbol{b}$ in this way for $j\ge0$. A queue
continuation has the names in $I$ waiting to retire. Start with
just the passive pool. A waiting name in $I$ has no birth mark.
Keep its demands as marks and allow no left transfer to it.
A new birth allows left transfers to its name in every later draw.

For the test insert a waiting name $v$ at a specified position in
the active order. Retain all passive sites, including $x$, and
allow left transfers to $v$. Make $j$ further births (omitting their $u$
marks), then process all waiting
names by the prescribed rule. Define
\[
 \mathcal{F}(v)=\sum_{d\ge0}v^d\mathcal{F}_d
\]
by keeping the $d$ demands at $v$ unresolved. Do not assign $v$
an initial birth mark. Each $\mathcal{F}_d$ retains every other choice,
including direct draws from $x$ and left transfers to $v$.
Each letter from $tv$ contributes one demand at $v$ to $d$.
Keep its $t$ mark and its source in $\mathcal F_d$. In particular,
such a letter is neither a direct draw from $x$ nor a left transfer
to $v$, even when a demand at $v$ is later met by a letter from $x$.
\end{definition}
\begin{lemma}\label{ordB:drawlemma}
Suppose that for every passive list with $x$ last, the test matches
the continuation obtained by removing $x$ from the pool and inserting
it at the specified waiting position in $I$, without a birth mark
or left transfers to $x$. Then for a test
anywhere there is a signed matching with $\mathcal{F}(v)$ in which each
$v^d$ is replaced by a draw of size $d$ from a free list at $x$
and the passive sites strictly to its right. The matching fixes
the total marks and the other requirements on the sites.
\end{lemma}
\begin{proof}
Induct on the number of passive sites to the right of $x$.
When $x$ is last, the draw at $v$ uses only free letters from $x$.
In the proposed queue select the first later draw $w$ taking
letters directly from $x$ or by a left transfer to $v$. Use the
coordinates of Claim~\ref{ordB:routes}. Here
$a=a_0+d+p$, where $a_0\ge0$ counts all other demands at $v$.
Thus $d+p>0$ forces $a>0$, and $d=p=0$ forces $b>0$ by the
choice of $w$. Neither exceptional case is possible. The same
draw is selected on return since $b+d+p$ is unchanged.

If no such draw exists, keep the demands at $v$ as marks $x$
and erase its free draw. This leaves exactly the waiting name of
the hypothesis. Restore its free draw to invert this step.
The retirement of $v$ and any later uses of $tv$ are retained
throughout.

For the induction step suppose the site immediately before the tested
site $x$ is an auxiliary site $z$.
Apply Claim~\ref{ordB:two} to move the test to $z$, leaving $x$
passive with height one. On $b$ free letters at $x$ the operation
$\mathcal T$ gives
\[
 z^b+\sum_{i=1}^b(1-q)x^i z^{b-i}.
\]
These are a free list at $z$ and a passive choice at $x$.
The other factors in this draw stay fixed. In $\mathcal F_d$
exchanging the independent draws from the two passive sources
exchanges their counts. Thus we can rename the tested site $x$
and the passive site $z$, giving the order $x,z$.

Now move $x$ left across an ordinary letter $z$. Denote the passive suffix
after the pair by $Y'$. Write $P_i$ for a draw of size $i$ on $Y'$, and
$G_d(x)=\sum_{i=0}^d P_i x^{d-i}$. On the right of the crossing the vacancy
reading is $\sum_d \mathcal{F}_d G_d(x)$ by induction. In the forgotten reading
$E_0^R$ of \eqref{ordB:cross} it is $\sum_d\mathcal{F}_d P_d$. To see the latter,
insert a fresh auxiliary site restricted to zero occurrences immediately after the pair and
test that site. A head, blue mark or fill at that site would contribute its
name. Thus the site can only give a blank, independently of its height.
Deleting it changes no counts. It has
the shorter suffix $Y'$, so induction applies, with the original $x$ now a
passive auxiliary site. The fresh free list can only be empty.

By \eqref{ordB:cross} the new reading with a prescribed extra $x$ therefore uses
\begin{equation}\label{ordB:gdraw}
 (x-z)G_d(x)+zP_d\sm x\big[G_d(x)-zG_{d-1}(x)\big],
 \qquad G_{-1}=0.
\end{equation}
Pair the two opposite $zP_d$ choices. In the remaining negative choice the free
list is nonempty, so remove its first $x$. The other term already carries the
prescribed $x$. Lower the $x$-grade by one on both sides. This gives the
optional $-z$ in the draw.
\end{proof}

\begin{remark}
With two demands, a free list at $x$ and ordinary letters $z,w$ offer
\[
 x^2,\quad -xw,\quad -xz,\quad zw .
\]
In crossing $z$, the previously available draw of size two on $\{w\}$ alone is
empty. With one demand that draw is $-w$ and its two opposite copies in
\eqref{ordB:gdraw} cancel. The new draw offers $x,-z,-w$.
\end{remark}
\begin{claim}\label{ordB:fill}
Under the hypothesis of Lemma~\ref{ordB:drawlemma}, one further
fill followed by forgetting the passive sites, with ordinary
arguments zero, matches $\mathcal{F}(v)$ with each $v^d$ replaced by
the negative of a draw of size $d+1$ from the passive list.
All marks are preserved. One may exclude a fixed passive prefix
from the fill and this draw, retaining it in the continuation.
\end{claim}
\begin{proof}
Split the nonempty draw at its first used site.
\begin{itemize}\setlength\itemsep{2pt}
\item An auxiliary site $x$ gives $Lx$ in \eqref{ordB:D}. Apply
Lemma~\ref{ordB:drawlemma} there. For a positive amount $b$ the free list
supplies the other $b-1$ letters at $x$, giving $(q-1)x^b$,
the negative of the two passive choices.
\item An ordinary site $z$ gives $z$ in \eqref{ordB:D} and raises all passive
arguments to its right. Insert a tested site restricted to zero occurrences just after $z$ and
apply Lemma~\ref{ordB:drawlemma}. The free list is empty. This gives the
remaining $d$ letters strictly to the right of $z$. The initial $z$ is the
negative of its optional $-z$.
\end{itemize}
No fill at a final required vacancy contributes. A fixed prefix of passive
sites may be forgotten and excluded from this particular draw while remaining
available to the continuation.
\end{proof}

\sect{Reading the queue}
\begin{claim}\label{cl:qbits}
For a fixed retirement rule, fixed $d,k,l,j$,
content, area and dinv, the decorated paths with $j$ unmarked roots
admit a signed matching with the queue records.
\end{claim}
\begin{proof}
We prove the following stronger assertion. For any passive list $Y$
and ordered block $I$ of waiting names, there is a signed matching
at fixed total marks between
$(u\mathsf{D})^j\boldsymbol{b}_{Y,I}$, with $I$ vacant, $Y$ forgotten
and ordinary arguments zero, and the queue continuation starting
with pool $Y$ and waiting names $I$. Keep demands at $I$ unresolved
and make $j$ additional initial births with their $u$ marks.
The claim uses the ordinary alphabet for $Y$ and $I=\varnothing$.
For example, a fill at a required vacancy is impossible. Accordingly
the only sources for the first draw are the sites of $Y$.
When a site is added to the active block, specify its identity
in the retirement order. The required position in the list of
vacancies is immaterial by Claim~\ref{ordB:two}.

First take $j=0$. Induct on the remaining total degree in $u,r,s$, then the
number of active names. With no active name use
$\varepsilon\boldsymbol{b}_Y\sm1$. Otherwise move the chosen active $x$ to the
last position by the two-vacancy exchanges. Write $I'=I\setminus\{x\}$. Use the
end matching of Claim~\ref{ordB:ends} with the new first auxiliary site $y$.
In the resulting reading on $y,Y,I'$ keep track of the occurrences
of $y$ separately until the draw has been formed, then give each its
mark $tx$.
For a child, let $v^d$ record its demands in the continuation
with passive list $y,Y$ and active names $I',v$. The last-site
hypothesis of Lemma~\ref{ordB:drawlemma} holds by induction since
the child branch uses positive degree. At the last test position
the induction gives a waiting child with the tested site removed
from the passive list and no left transfers to the child.
By the lemma a later draw can now take letters directly from
$y$ or send demands to the child by a left transfer.
The two sequences of red and blue marks in Claim~\ref{ordB:ends}
give the retirement lists at $x$. Carry them unchanged.
For the remaining choices $W=l_x G_*+\rho_x\mathsf A G_0$, use
Lemma~\ref{ordB:drawlemma} and Claim~\ref{ordB:fill} as follows.
\begin{itemize}\setlength\itemsep{3pt}
\item The blank of $l_x$ leaves $y$ passive and retires $x$ alone.
\item The term $-rsx\mathsf{D}$ with $y$ forgotten gives $rsx$ times a draw of
$d+1$ letters on $Y$. This uses the fill rule with $y$ excluded from this draw.
\item The term $x(rs y-a)\mathsf{A}$ with $y$ vacant gives a draw of $d$
letters on $Y$ and a free list at $y$. The $rs y$ option provides its first
free letter. Together with the preceding case this gives every draw of $d+1$
letters once. The $-a$ option uses the draw of size $d$ as it stands.
\end{itemize}
The combined child choice is $x(rs v-ut)$. In both cases $tx$ is a passive source
after retirement. Retirement alone decreases the active count.

Now induct on $j$ allowing any active block. The last fill acts on the state
after $j-1$ fills. A site finally required vacant was never filled in these
moves, since raising its height leaves it vacant. The last-site comparison for this
state is the case $j-1$ with one additional active identity.
Claim~\ref{ordB:fill}, multiplied by $u$, gives the birth $-uv$ with its draw.
This last fill produces the first of the $j$ births. The test
allows left transfers to this birth in the remaining draws.
With $I$ empty,
\eqref{ordB:paths}
now gives the claim. For fixed degrees there are only finitely
many births and each demand moves to a strictly earlier name.
Join the comparisons for all smaller parameters along their
common records before following the signed matching.
\end{proof}

\sect{Recording a transfer by a footnote}
\begin{definition}
Number the births in order. A letter taken at an earlier name
$x$ in the draw of a later name $y$ transfers one demand from
$y$ to $x$. We record these transfers in the two slots of
the record at $y$ corresponding to $x$. A demand here is a token
in the archive. At each name add the demands from its marks to
the incoming transfers from later names, including any prescribed
exterior draws. Require this sum to equal the outgoing transfers to
earlier names plus the letters drawn from the original pool.
For a waiting name left unresolved, record its demand instead of
making its draw. All counts are nonnegative. Since transfers go
to earlier names, the demands bound all footnote sizes.
\begin{itemize}
\item For a left transfer to $x$, record its value and prime bit in
the left footnote.
\item For a draw of $b$ letters from $tx$ with prime bit $e$, give
the right footnote value $b-e$ and prime bit $e$. Its size is $b$.
A child drawing from the free list at $tx$ has $e=0$. Before $x$
retires the right footnote is $[0]$.
\end{itemize}
Both sizes count transferred demands. At fixed numerical value,
priming a right footnote adds one to both statistics. At fixed
size, removing its prime preserves area and lowers dinv by one.
We impose the last-slot restriction when we finish the records.
\end{definition}

\sect{The three transfers in footnote notation}
\begin{definition}
A transfer $v\to u$ takes one unit
of demand from $v$ to $u$. We measure its effect by the change in
the two balances. For a left footnote of value $d\ge0$ and prime
bit $p$ there are $d+p$ transfers, $d$ dinv marks and sign $(-1)^p$.
A right footnote of size $b\ge0$ and prime bit $e\le b$ gives $b$
transfers, $b$ area marks, $e$ dinv marks and sign $(-1)^e$.
We write $F_i$ for an unprimed right footnote from $i$ to a fixed
earlier name $x$, and
$\widehat F_i$ for an unrestricted right footnote to $x$. Write $L_{yz}$
for the left footnote from $z$ to $y$. The order is $x,y,z$.
Here $a$ will denote a transfer size, independent of the row parameter $ut$.

Fix a total $T\ge0$ sent to $x$.
Call the three footnotes $F_y,\widehat F_z,L_{yz}$ a triangle. Their coordinates satisfy
\[
 0\le a\le T,\qquad 0\le e\le\min(1,T-a),\qquad d\ge0,\quad p=0,1.
\]
Here $a$ is the size at $y$, $e$ is the prime at $z$, and $d,p$
are the value and prime of $L_{yz}$. The change at $y$ is
$h=d+p-a$ and the change at $z$ is $-T-h$.
The dinv contribution is $d+e$. There are $T$ area marks.
\end{definition}

\begin{claim}\label{ordB:cl:tri}
At fixed $T$, both balance changes and both marks, there is a cancellation on
the three footnotes. The unpaired choices are precisely
\[
 \begin{array}{c|cccc}
 &a&e&d&p\\\hline
 \text{positive dinv}&0&0&d>0&0\text{ or }1\\
 \text{zero dinv}&0&0&0&1\\
 \text{zero dinv}&T&0&0&0 .
 \end{array}
\]
\end{claim}
\begin{proof}
Apply Claim~\ref{ordB:routes} with source $tx$, earlier draw $y$
and later draw $z$. The direct amount at $z$ is $b=T-a$.
Fixing $b+d+p=T+h$ fixes both balance changes. The two exceptional
cases of that claim give exactly the displayed rows, and the $T$
letters at $tx$ give the same area on both sides.
\end{proof}

\begin{definition}
Let $E$ record the choices outside the triangle. At each name
define the \emph{exterior balance} to be the demands from marks
plus incoming transfers minus outgoing transfers and original
letters drawn, all in $E$. Require a signed matching exchanging
the balances at $y,z$ and fixing all other balances and grades.
After inserting the footnotes require balance zero at every name.
\end{definition}

\begin{claim}\label{ordB:cl:slide}
At fixed $T$, total marks and exterior balances outside $y,z$, we have
\begin{equation}
 E L_{yz}F_y \widehat F_z\sm E L_{yz}F_z.\label{ordB:eq:full}
\end{equation}
The exterior balances at $y,z$ may be exchanged.
\end{claim}
\begin{proof}
Use Claim~\ref{ordB:cl:tri} on the left. For \eqref{ordB:eq:full} proceed as follows.
At positive dinv keep $L_{yz}$ and put all $T$ transfers at $z$.
At zero dinv do the same when $p=1$. For $p=0$ the survivor sends
all $T$ from $y$. Send them from $z$ and use the exchange in $E$.

A signed exchange suffices throughout. Take one copy of the
matching for the two indicated families, reversing one family's
signs for a cancellation. This convention also handles pairs
internal to one side of the matching.
\end{proof}

\sect{Exchanging adjacent retirements}
\begin{claim}\label{cl:orderB}
Fix a pool, the queue of active names and an adjacent pair.
Process the queue from the front, appending children at the back.
There is a signed matching between continuations in this order
and with the pair exchanged. Each initially active name keeps
its demand. All grades are preserved. We may prescribe subsequent draw sizes
from the final pool, carrying their choices with the names.
\end{claim}
\begin{proof}
Carry earlier retirements unchanged. Follow the two names, calling
them $x,z$ in chronological order. They are active together up to
the first retirement. Their individual retirement lists travel with
their names. After both retire, any future use of their passive sites
also travels with the names. We work on the signed difference of
the two orders.

In the following cases count only right transfers from the
children of $x,z$ to these two parents. Keep left transfers to
the parents at their named destinations.

\emph{Zero or one child.}
With none, cross to the other order. With one, keep its parent if
the child sends no right transfer to the other parent. Otherwise
its parent must be second. Write $a>0$ for the total sent to the
first parent and $b$ for the total sent to the second. Change the
parent to the new second parent and use $(b+1,a-1)$ in the new
chronological order. Give the transfer of size $b+1$ the prime
bit of the old transfer of size $a$ and leave the transfer of
size $a-1$ unprimed. Each parent receives the same total when the one demand
from the birth is included. The birth alternative stays fixed.

\emph{Two children.}
Call them $v,w$ in birth order. Keep the birth demand at each
parent. Write $A$ for the total right transfers to $x$ and $B$
for the total to $z$. All $B$ are unprimed from $w$. The transfers
$v\to x$, $w\to x$, $w\to v$ are precisely the triangle of
Claim~\ref{ordB:cl:tri} with $T=A$. Its pairs cancel on the
current side and leave both child balances fixed.

In the surviving cases with $d>0$ or $p=1$, all right transfers
come from $w$, with no right prime. Exchange parent order, keeping
the amounts at their named receivers and the children in their
chronological slots. This crosses to the opposite reading.

The only case left has $d=p=0$, with $v$ sending $A$ to $x$ and
$w$ sending $B$ to $z$. Thus each child uses only its own parent
for these right transfers. To exchange the parents we may carry
the two children with them if we can also exchange the children's
order. This includes $A=0$ or $B=0$.

\emph{Implementation.}
Pass over this last case and inspect the children as the next
pair. They enter consecutively. There are finitely many births.
At the first pair not passed over, either cancel there on the
current side, leaving all passed pairs unchanged, or cross there
and exchange every passed pair as well. In a crossing carry each
passed child's birth choice, including its possible $rs$ choice,
and its outgoing transfers with the child. All outside uses between
birth and retirement see both children active and travel by name.
The mutual left footnote was empty. All other choices at birth
are available in either order. In particular no child acquires
a right transfer to a parent which has yet to retire.

The same pairs are passed over on returning. An internal pair
remains internal, and a crossing case remains a crossing case.
Thus the rule reverses itself and needs no recursive call to
signed composition.
\end{proof}

\sect{Completing the archive}
\begin{claim}\label{cl:decoratedarchive}
Fix $d,k,l$ and allow all $1\le j\le d$. There is a signed
matching between standard decorated paths and the labelled
archives of this appendix preserving area, dinv and the descent
datum.
\end{claim}
\begin{proof}
Apply Claim~\ref{cl:qbits} at fixed ordinary content and
take the union over all positive numbers of initial births.
Process the oldest active name $x$. Group the cases by the number
$m$ of active names $y_1,\ldots,y_m$ remaining after this retirement.
If $m=0$ we are done. Otherwise only $y_m$ can be a child of $x$.
There is no right transfer to $x$ from any earlier $y_i$.

If $y_m$ was initial it carries $-uy_m$ and has zero right transfer
to $x$. If it was a child with mark $-utx$, give it $-uy_m$ instead
and increase its unprimed right transfer to $x$ by one. The extra
transfer moves the birth demand to $x$ and contributes the required
area mark. These cases give exactly $-uy_m F_{y_m}$, the initial
case being distinguished by zero size. The other child choice
gives $rsxy_m F_{y_m}$ directly. In either case $y_m$ supplies
one basic demand. Record $-u$ or $rsx$ at the gap after $x$.
The $x$ in $rsx$ requests one extra letter at the box just
before the gap. All $y_i$ now have one basic demand.

For $1\le i\le m$ consider the family in which right transfers
to $x$ from $y_1,\ldots,y_{i-1}$ vanish, the one from $y_i$ is
unprimed, and those from $y_{i+1},\ldots,y_m$ are unrestricted.
We have reached $i=m$. For $i=m,\ldots,2$ apply
\eqref{ordB:eq:full} backwards to $y_{i-1},y_i$ to match this
family with the one at $i-1$. The two sites
have the same basic demand and the same options to earlier names
apart from the indicated transfers to $x$. Carry their other
choices with them. Later waiting names have the same left options
to both. Claim~\ref{cl:orderB} exchanges their future
retirements, including prescribed later draws. This supplies the
required outside matching at every step. Compose at the common
families, keeping internal pairs on their own side. At $i=1$ only
the right footnote from $y_1$ to $x$ must be unprimed.

Repeat on the remaining nonempty initial list with its first
birth already paid, keeping the earlier records. We obtain one
$-u$ at the first box and $-u$ or $rsx$ at each gap, together
with the two retirement lists at every box. Choosing $rsx$ at $p$
gaps gives $d+p$ boxes and one extra token in the box before each such gap,
with $k-p$ red and $l-p$ blue list tokens.

The external draws place a subset of ordinary labels in each box.
Their total sign is $(-1)^N$. The $d$ negative birth choices
and $k+l-2p$ list entries give the same sign, so only the primes
remain. Use Claim~\ref{ordB:cuts} to obtain exact descent sets.
\end{proof}
\begin{theorem}\label{th:theta}
There are two involutions on standard decorated parking functions.
\begin{enumerate}
\item At fixed $d,k,l,D$, the first exchanges area and dinv.
\item At fixed $d,j,D$ the second exchanges $k,l$ while preserving
area and dinv. In particular, it gives a bijection between parking
functions with $k$ marked rises and no marked valleys and those with
$k$ marked valleys and no marked rises.
\end{enumerate}
For arbitrary fixed content the first involution fixes $d,k,l$
and exchanges area and dinv. The second fixes $d,j$, area and
dinv and exchanges $k,l$. No preservation of $j$ is
asserted for the first map.
\end{theorem}
\begin{proof}
For the first symmetry apply Claim~\ref{cl:decoratedarchive},
reverse the numerical values in the records, and return by the
reverse matching. For the second keep $j$ fixed.
Use Claim~\ref{cl:qbits} at fixed ordinary content to pass to the
queue. Exchange the two lists at every retirement and return
through the queue matching for the interchanged parameters.
The child rule uses only the joint choice $rs$, so this exchanges
$k,l$ while preserving $j$. Apply Claim~\ref{ordB:cuts} to this
matching of the two path families.
In both cases the endpoints are ordinary sets, so the composite
is a bijection. For the first use this bijection
when $\area<\dinv$ and for the second when $k<l$. Use its inverse
for the opposite inequality and fix equality. For fixed content
standardize ties in reading order. The possible inverse descents
are confined to cuts between the multiplicity blocks. Both maps
preserve this restriction, so we can restore equal letters.
\end{proof}

\begin{remark}
At size two with no marks, the increasing vertical column has
area one, dinv zero and one touch. Its exchanged object needs area
zero and hence two touches. Combining the touch numbers is
essential.
\end{remark}

\section{Alternating sign matrices and descending plane partitions}\label{app:asm}

\begin{definition}
An alternating sign matrix (ASM) of order \(n\) is an \(n\times n\)
matrix with entries in
\(\{0,1,-1\}\), row and column sums one, and alternating nonzero
entries in each row and column. A descending plane partition (DPP)
of order \(n\) is a shifted array of positive parts at most \(n\),
weakly decreasing along rows and strictly decreasing down columns.
Number rows from the top. Row \(i\) starts in column \(i\). Its first part exceeds its length
and, for \(i>1\), is at most the length of the preceding row.
The empty array is allowed. Write $\ASM(n)$ and $\DPP(n)$ for
these two sets, allowing $n=0$ with one empty object in each.
\end{definition}

We construct a bijection preserving the four statistics in the
doubly refined enumeration of Behrend, Di Francesco and
Zinn-Justin (\arxiv{1202.1520}, Theorem~1). The refinement by the
position of the top-row one also occurs in the product bijection of Fischer and
Konvalinka~\cite[Problem~2]{FK2}. We first match vertex configurations
to signed assignments. In each assigned cell we read a sequence of
stays and advances. The two boundary rows correspond to the last
two names in these readings. The advance between them will determine
where to split a list of marks.

\begin{definition}
Define the inversion number of $A\in\ASM(n)$ to be
$\sum_{i<i',\,j>j'}A_{ij}A_{i'j'}$. Define a part in position $j$
of its row, starting at one, to be special if it is at most $j-1$.
\end{definition}

\begin{definition}
For $n\ge 1$ write $\mathcal A(X,Y,Z,W)$ and $\mathcal D(X,Y,Z,W)$
for the two families with the following marks, one per unit of each
statistic.
\[
\begin{array}{cll}
\toprule
   &\text{ASM} &\text{DPP}\\ \midrule
 X &\text{inversions minus the number of }-1\text{'s}
     &\text{nonspecial parts}\\
 Y &\text{negative entries}&\text{special parts}\\
 Z &\text{zeros before the top-row }1&\text{parts equal to }n\\
 W &\text{zeros after the bottom-row }1
     &\text{parts equal to }n-1\text{ plus rows of length }n-1\\
\bottomrule
\end{array}
\]
In the last DPP entry a part in a counted row still contributes
its own unit to the sum.
\end{definition}

\begin{theorem}\label{th:asm}
For every $n\ge 1$ there is a bijection from $\ASM(n)$ to $\DPP(n)$
preserving the four indicated statistics.
\end{theorem}

For $n=1$ match the one-entry matrix to the empty array.
Assume $n\ge 2$ throughout the construction. Intermediate square
configurations of smaller orders, including zero, are allowed.

\subsection{Signed assignments}\label{sec:poly}
\begin{definition}
For a square table $T$ define an assignment to be a permutation
$\pi$ and one choice from each $T_{i,\pi(i)}$. Give it the product
of their signs and the permutation sign. Write $\mathcal R(T)$ for
these assignments. In the table obtained by joining $T$ to $U$,
a choice at $(i,j)$ consists of an intermediate index $k$ and
one choice from each of $T_{ik}$ and $U_{kj}$. Make these choices
only at the cells selected by the permutation. Throughout this appendix
find a repeated pair by scanning rows, names or columns in index
order and stopping at the first repetition.
\end{definition}
\begin{claim}\label{cl:joinassign}
For two square tables of the same order, assignments on their
joined table admit a signed matching with pairs of assignments,
one on each table, preserving all marks. A triangular table
allows only diagonal assignments.
\end{claim}
\begin{proof}
In an assignment of the joined table,
find a repeated pair of intermediate indices by rows and exchange
the two outgoing choices, including their destinations.
This preserves every mark and reverses the permutation sign.
Without a repetition we have two separate assignments with
the same combined sign. In a triangular table the only possible
assignment is along the diagonal.
\end{proof}

\begin{definition}
For a list $w$ of $n$ names let $\Delta(w)$ offer a permutation of
$0,\ldots,n-1$ with its permutation sign. Its entry at $w_j$ is
the number of marks of that name, called its score.
\end{definition}

\subsection{Exchanging adjacent columns}
\begin{definition}
Give the rows names $z_1,\ldots,z_n$ and the columns names
$w_1,\ldots,w_n$ from top to bottom and left to right, respectively.
The incoming horizontal bit is the row sum strictly to the left.
The incoming vertical bit is one minus the column sum strictly above.
Add the entry to the horizontal bit and subtract it from the vertical bit.
The boundary bits are $0,1$ at left and right and $1,0$ at top and bottom.
\end{definition}
\begin{claim}
With these boundary bits, binary edge assignments with equal
incoming and outgoing sums at each vertex correspond bijectively to ASMs.
\end{claim}
\begin{proof}
Read the change of the horizontal bit as the matrix entry.
Conservation makes it the decrease of the vertical bit. Thus
all row and column prefix sums belong to $\{0,1\}$ and all line
sums are one, exactly the alternation conditions.
\end{proof}

\begin{definition}
We use the following shorthand for signed choices in this
appendix. A sum denotes disjoint union, a minus reverses the
sign and juxtaposition takes both choices.
A blank is denoted by $1$. In particular $z-x$ abbreviates $z\sqcup(-x)$.
Take an independent mark $\eta$. In a cell with names $z,x$ put
\[
 d=\eta-z,\qquad a_x=z-x,\qquad b_x=1-dx,\qquad
 H(x)=1-\eta x+x^2 .
\]
Give unchanged unequal bits $a_x$, unchanged equal bits $b_x$,
a positive entry a blank and a negative entry $H(z)H(x)$.
Write $\mathcal Z_n$ for the resulting family of marked ASMs
and put $F(z,x)=a_x b_x$.
\end{definition}

\begin{remark}
For any signed matching preserving mark counts, we may independently
replace each occurrence of a mark by a choice from a fixed signed
family. Number occurrences in a fixed order in each object and carry
the replacement choices by number.
\end{remark}
\begin{claim}\label{cl:columns}
Fix $n$, the two ordered name lists and an adjacent pair of
columns. There is a signed matching of $\mathcal Z_n$ with itself
interchanging the two corresponding counts and preserving the
$\eta$-count and all other name counts.
\end{claim}
\begin{proof}
On every row fix the horizontal bit entering column $x$ and
the bit leaving its right neighbor $y$. Allow the bit between
the columns to vary. After each row group the partial fillings
by the current pair of vertical bits, starting at $11$ and
finishing at $00$.
At equal bits keep a family symmetric in $x,y$. For unequal bits
use the following columns, with top entry for $10$ and bottom for $01$,
\[
 U=\binom{1}y,\qquad V=\binom{x}{\eta y-1}
\]
each with a symmetric family attached. Symmetry means a signed
matching interchanging the two name counts.

For horizontal input zero or one, respectively, use these transition
tables. The incoming vertical bits select a column, the outgoing bits
select a row. Both orders are $10,01$.
\[
 \begin{pmatrix} a_xb_y&0\\ H(z)H(y)&b_xa_y\end{pmatrix},
 \qquad
 \begin{pmatrix} b_xa_y&H(z)H(x)\\0&a_xb_y\end{pmatrix}.
\]
Thus $10\to01$ at input zero uses the lower left entry $H(z)H(y)$,
from a positive entry at $x$ and a negative one at $y$. Put $M=z-x-y+dxy$.
For a change of state the only choice is $H(z)$ times the
corresponding entry of $T_0$ or $T_1$ below. For an unchanged
state also allow the symmetric choice $M$.
\[
 T_0=\begin{pmatrix} y&0\\H(y)&x\end{pmatrix},\qquad
 T_1=\begin{pmatrix} x&H(x)\\0&y\end{pmatrix}.
\]
Indeed $M+yH(z)$ gives $a_xb_y$ by pairing the opposite $y$'s
and reading $H(z)$ as $1-zd$. Exchange $x,y$ for $b_xa_y$.

Read products from right to left. For example, in $T_0U$ take
an entry of $U$ and then a choice from the corresponding column
of $T_0$. Keep the intermediate pair of bits and both choices.
The four switches we need are
\[
\begin{array}{ll}
 T_0U\sm (x+y)U-V,& T_0V\sm xyU,\\
 T_1U\sm (x+y-\eta xy)U+xyV,&
 T_1V\sm\eta T_1U-U .
\end{array}
\]
For $T_0U$ cancel the two $x$ choices in the first component on
the right. The second reads $xy+y^2-\eta y+1$ on both sides.
For $T_0V$ the first component is $xy$ and in the second
$xH(y)+x(\eta y-1)$ loses the opposite $x,\eta xy$ choices.
For $T_1U$ the first component reads $x+yH(x)$.
In the second component on the right cancel the two $xy$ choices
and the two $\eta xy^2$ choices, leaving $y^2$.
Finally in the first component of $T_1V$ pair $x^2$ against
the square in $-H(x)$, leaving $\eta x-1$ alongside $\eta yH(x)$.
The second component is $y(\eta y-1)$ on both sides.
Each rule keeps the indicated surviving branch. All multipliers
of $U,V$ after these moves are symmetric.

Let $J$ interchange the two unequal states, attaching $H(x)$ on
the way to $10$ and $H(y)$ on the way to $01$. It also preserves
the description, since the unchanged entries in $T_0+T_1$
pair with $-(x+y)$ on the identity. Entry from $11$ gives
$v=(a_x,b_y)^t\sm zU-V$. Entry from $00$ gives $H(z)Jv$.
Exit to $00$ uses $f=(a_y,b_x)$, and exit to $11$ uses $H(z)fJ$.
Applying $f$ to $U,V$ leaves, respectively,
\[
 z-dxy,\qquad \eta(x+y)-xy-1-\eta dxy .
\]
Cancel the opposite $y$'s in the first. In the second use
$zx\sqcup dx\sm\eta x$ by toggling the $zx$ choices.
Both results are symmetric. Equal-to-equal moves have the same
kind of choice at the two sites, carried with the names.
All outside bits are unchanged. This proves column symmetry.
\end{proof}

\subsection{Choosing the corner}
We use a permutation of scores to choose a name to identify with $z_1$.
This will allow us to remove one row and one column at a time,
both in the ASM and in the following assignment.

\sect{The assignment and its symmetries}
\begin{definition}
Use a temporary row name $u$. Put $d=\eta-u$, $A_x=u-x$,
$B_x=1-dx$ and $F_x=F(u,x)=A_xB_x$.
For a nonempty list $P$ of column names define $G(P)$ by choosing
a position, taking $B_x$ at each earlier name, a blank at the
chosen position and $dA_x$ at each later name. In position order,
\[
 G(x,y,z)=dA_y\,dA_z+B_x\,dA_z+B_xB_y .
\]
Put $G(\varnothing)=\varnothing$. For a nonempty list $K$ of row
names define $D_K$ by reading the occurrences of $u$ in the chosen
factors in order, starting at the first name of $K$. At each $u$
either stay and record the current name, or advance to the next
name without recording a mark. Require that the reading end at the
last name of $K$. Keep the cell choices and all other marks.
In particular $D_{(z)}$ replaces $u$ by $z$. Put
\[
 C_j=G(w_1,\ldots,w_j)\prod_{k>j}F_{w_k},\qquad
 \mathcal N_n=\mathcal R\bigl([D_{z_1,\ldots,z_i} C_j]_{i,j=1}^n\bigr).
\]
\end{definition}

\begin{claim}\label{cl:cgames}
In $\mathcal N_n$ we have signed matchings interchanging adjacent
row or column counts with all other mark counts fixed.
\end{claim}
\begin{proof}
To add a multiple of one column to several others, offer a copy
of that column with its multiplier at each of the others. At the first column using
a copy exchange its assigned row with the row at the original
column, keeping the cell choices with their rows. The same copy
is still used and the permutation sign reverses. The multiplier is independent
of the row and stays at its
destination column.
The same switch works on rows.

For a prefix $P$ put $B_P=\prod_{v\in P}B_v$. Splitting off the
last position gives $G(P,x)=dA_xG(P)+B_P$. We claim that
\begin{equation}\label{eq:cpivot}
 G(P,y)F_x-G(P,x)F_y\sm (y-x)G(P,x,y).
\end{equation}
For a position in $P$ keep $dA_xA_yG(P)$. The blanks in
$B_x-B_y$ cancel, leaving $d(y-x)$. For a last position keep
$B_P$. In $F_x-F_y$ insert opposite copies of $A_yB_x$.
Cancelling the $u$ choices in $A_x-A_y$ and the blanks in
$B_x-B_y$ leaves $(y-x)(B_x+dA_y)$. This gives the two final
positions in $G(P,x,y)$.

With $r$ occurrences of $u$, the $|K|-1$ advances leave a weakly
increasing word on $K$ of length $r-|K|+1$. Conversely take the
stays at each name in order, advancing once between successive names.
A negative length permits no reading. When reordering factors we
carry the choices with them and use the same instructions in order
at the new $u$ positions.

For any family $f$ of choices in $u$ we have
\begin{equation}\label{eq:cword}
 D_{P,y}f-D_{P,x}f\sm (y-x)D_{P,x,y}f
\end{equation}
with $P$ now a prefix of row names. On the left cancel the readings
with no stay at the last name. On the right, for an external $y$
with a stay at $x$, advance from $x$ to $y$ one position earlier
and change the external choice to $-x$. This turns a stay at $x$
into a stay at $y$. Reverse by delaying the advance one position
when the external choice is $-x$ and there is a stay at $y$.
To obtain the remaining positive readings from the left, turn
the first final $y$ stay into the new advance and put its mark
outside. For the negative readings use the last $x$ stay instead.

To exchange consecutive column names $x=w_j,y=w_{j+1}$, observe
that $G$ admits this exchange. If the chosen position is in
the pair, the two choices give $dA_y+B_x$, whose alternatives
$du,-dy,1,-dx$ are symmetric. Otherwise carry the factors with
the names. Thus only column $j$ changes, and by \eqref{eq:cpivot}
the new column minus the old gives $(y-x)C_{j+1}$. These switches
preserve the number of $u$ marks, so we carry the word in each
row. The copied column cancels as above. For consecutive row
names, reorder the words whose alphabets contain both names,
keeping the multiplicities. Only the earlier row changes, and
\eqref{eq:cword} gives a copy of the next row multiplied by $y-x$.
\end{proof}

\sect{Identifying two names}
\begin{definition}
Put $\mathcal M_n=(-1)^{\binom n2}\mathcal N_n$ and write
$B_y(v)=1-(\eta-v)y$. Use a blank for $\mathcal M_0$ and
$\mathcal Z_0$.
\end{definition}

\begin{claim}\label{cl:ccorner}
For $n\ge1$ and $\mathcal F\in\{\mathcal M,\mathcal Z\}$,
identifying $z_1$ with $w_j=x$ gives a signed matching
\[
 \left.\mathcal F_n\right|_{z_1=x}\sm
 \prod_{k\ne j} B_{w_k}(x)\prod_{i>1}B_x(z_i)\,
 \mathcal F_{n-1}
\]
where the smaller lists omit the two identified names.
\end{claim}
\begin{proof}
For $\mathcal Z_n$ put $x$ first by Claim~\ref{cl:columns}.
At the corner the unchanged choice $x-x$ cancels. A positive
entry forces the remaining cells of both lines to have $b$
choices, giving the displayed factors.

For $\mathcal N_n$ put $x$ last by Claim~\ref{cl:cgames}.
In the first row every earlier column contains $A_x=x-x$.
In the last column the same cancellation forces the chosen
position of $G$ to be last. This gives the first product.
Removing this cell contributes $(-1)^{n-1}$ to the assignment
sign, exactly the change in the sign defining $\mathcal M_n$.

For $i>1$ put $K=(z_2,\ldots,z_i)$, with last name $v=z_i$,
and let $f$ be the corresponding smaller column. The row offers
\[
D_{x,K}\bigl((u-x) f B_x\bigr)\sm D_K(f B_x)
 \sm B_x(v)D_K f+xD_{K\setminus v}f,
\]
omitting the last term for a singleton $K$. At the first factor
pair $-x$ with a stay on $u$. They give opposite signs and leave
the same starting name for the remaining factors. An advance on $u$
enters $K$. At the last factor $B_x=1-\eta x+ux$,
a reading without an advance there gives $B_x(v)D_K f$. An advance
on the last $u$ enters $v$ from its predecessor, leaving exactly
$xD_{K\setminus v} f$.

The last term uses the preceding smaller row. At the first row
using this term exchange its assigned column with the one at
the preceding row, carrying the underlying choices with their
columns and leaving the row factors fixed. This cancels all such
assignments and leaves the second product with the smaller table.
\end{proof}

\sect{Choosing the column}
\begin{claim}\label{cl:vertex}
Name the rows in $\mathcal Z_n$ in their physical order
$z_1,\ldots,z_n$. In $\mathcal M_n$ take the reverse list
$z_n,\ldots,z_1$. At fixed counts of all names and of $\eta$ there
is a signed matching
\[
                 \Delta(w)\mathcal M_n\sm\Delta(w)\mathcal Z_n .
\]
\end{claim}
\begin{proof}
For $0\le r<n$ use the matching
\begin{equation}\label{eq:cpowers}
 \Delta(w)z^r\sm
 \sum_{j=1}^n(-1)^{n-j}\Delta(w\setminus w_j)
 w_j^r\prod_{k\ne j}(z-w_k).
\end{equation}
To see it, in summand $j$ start with the smaller permutation.
For each $k\ne j$ increase its score by one if $-w_k$ was chosen.
Give $z$ one point for each choice of $z$. At the first repeated
score among the $w_k$ with $k\ne j$, swap the two original scores
and also their choices in the product. Both final scores stay
fixed, and the smaller permutation changes sign.

Otherwise the increased scores are distinct in $\{0,\ldots,n-1\}$.
Their missing value is the score of $z$ by summing all the scores.
Conversely, if this missing value is $s$, precisely the scores above
$s$ were increased. Indeed the scores $0,\ldots,s-1$ are forced
successively without increase, and the others are forced in reverse
order. Thus we can equivalently read a full score permutation with $z$
occupying slot $j$ and score $s$, while $w_j$ has its separate
$r$ marks. Its permutation sign is the summand sign including
$(-1)^{n-j}$ and the factor choices. Inserting $s$ at the end
gives $n-1-s$ inversions and moving it into slot $j$ makes $n-j$
interchanges.

If $s\ne r$, exchange the position of $z$ with the name scoring
$r$. Keep $s$ on $z$, and give the name just released from slot $j$
its score $r$. This transposes two scores and fixes all mark counts.
If $s=r$, restore the missing name at $j$ and keep the $r$ marks
of $z$ separately. This matches the left side, since $j$ is then
recovered as the slot scoring $r$.

Apply \eqref{eq:cpowers} with $z=z_1$ to each record of either
family. In $\mathcal Z_n$ the top row has one positive and no
negative, so it gives at most $n-1$ marks of $z_1$. In
$\mathcal M_n$ only the last row can use $z_1$. Every $C_j$
has at most $2n-2$ occurrences of $u$, since each of its $n-1$
factors contributes at most two. The last row makes $n-1$ advances,
so its word of stays has length at most $n-1$.

Keep the record, replacing the $r$ marks of $z_1$ by $w_j$.
Set aside the new product involving $z_1$. On the assignment
side move the identified row name to the front by
Claim~\ref{cl:cgames}. Claim~\ref{cl:ccorner} now gives the same
outside choices for both families. The remaining row lists are
still in reverse order, and the smaller record already carries
$\Delta(w\setminus w_j)$.

Induct on $n$, starting with the two blanks at $n=0$.
On each side keep the index $j$, the sign $(-1)^{n-j}$, the
choices from the product in \eqref{eq:cpowers} and both products
in Claim~\ref{cl:ccorner}. Apply the induction hypothesis to the
remaining score permutation and smaller record. Composing the two
reductions through these matchings proves the claim.
\end{proof}

\subsection{Two boundary rows and two flag counts}\label{sec:bothflags}
Let $N=n-1$. Take east and south steps on $\{0,\ldots,N\}^2$.
In the path model of Behrend, Di Francesco and Zinn-Justin
(\arxiv{1202.1520}, Section~6), south steps are blank.
An east step from $(i,j)$ carries $X$ for $i\le j$ and $Y$ for $i>j$.
It carries an additional $Z$ at height $N$ or $W$ at height $N-1$.

\begin{definition}
For $0\le i,j\le N$ let $\mathcal B_{ij}$ offer a path from
$(0,j)$ to $(i,0)$, with an extra $W$ if $j=N-1$.
For $i=j+1$ also offer a negative blank, with no marks.
The extra $W$ belongs to the choice of a path, even a vertical path.
\end{definition}

Use two further marks $\delta,\epsilon$. A top
flag carries $\delta$ and a bottom flag carries $\epsilon$.

\begin{definition}
For $0\le k,i\le N$ define $T_{ki}$ by choosing $a,b\ge0$
with $a+b=k$. Give each of $N-a$ positions an optional flag.
At each of $b$ further positions choose a blank, a negative $Y$,
or a negative $X$ carrying one flag.
Let $f$ be the number of flags in this cell. Use the following rule.
\[
\begin{array}{ccl}
\toprule
 \text{column }i&\text{condition}&\text{additional choices and marks}\\
\midrule
 i<N-1 & f=i &\text{none}\\
 i=N-1 & f\ge N-1 & \epsilon^{f-(N-1)}\\
 i=N & f\ge N & \text{choose }p,q\ge0,\quad p+q=f-N,\quad\epsilon^p\delta^q\\
\bottomrule
\end{array}
\]
The order of the flags is determined by the positions. At fixed $p,q$
there is only one split. In particular, the last column does not
choose an arbitrary subset of $p$ of the $p+q$ extra flags.
\end{definition}

\begin{claim}\label{cl:topflags}
At fixed counts of $X,Y,\delta,\epsilon$ there is a signed matching
\[
 (-1)^{\binom n2}\mathcal A(X,Y,1+\delta,1+\epsilon)
     \sm\mathcal R(T).
\]
\end{claim}
\begin{proof}
In Claim~\ref{cl:vertex} prescribe $j-1$ occurrences of $w_j$
for each $1\le j\le n$. The score permutation alone uses all $\binom n2$
marks, so no other factor uses a column name. The prescribed scores
have positive sign.

Rename the rows of $\mathcal Z_n$ from top to bottom as
\[
 z_n,\quad z_{n-2},z_{n-3},\ldots,z_1,\quad z_{n-1},
\]
with an empty middle list for $n=2$. Their reverse order in
$\mathcal M_n$ begins with $z_{n-1}$. Move this name just before
$z_n$ by successive adjacent exchanges in Claim~\ref{cl:cgames}.
Thus the assignment uses the ordinary order $z_1,\ldots,z_n$. Give each occurrence
of $z_n$ an optional top flag and each occurrence of $z_{n-1}$ an
optional bottom flag. At each occurrence of $\eta$ choose a blank,
$-Y$ or $X$. Carry all choices by occurrence number within each name.

Let $z$ and $e$ count row marks and $\eta$ marks before these
choices. Give some positions an extra $X$ as specified below.
In each reading their number $h$ satisfies
\begin{equation}\label{eq:extraX}
 z=e+2h.
\end{equation}
Claim~\ref{cl:vertex} preserves $z$ and $e$, hence also $h$.

\emph{The ASM reading.}
At a cell let $R,C$ now stand for the row sum strictly to the
left and the column sum strictly above. Write $Z_{00},Z_{11}$
for the zeros with the indicated prefixes. These are exactly
the unchanged unequal vertices. Let $S_{ij}$ be the sum in the
first $i$ rows and $j$ columns of the matrix. On each northwest
to southeast diagonal the height $\min(i,j)-S_{ij}$ starts and
ends at zero and is nonnegative, by the prefix and line sums.
Its step is $1-R-C-A_{ij}$. Thus every $Z_{00}$ zero pairs by
first return with a $Z_{11}$ zero. Each zero of the pair supplies
one row mark. Give the $Z_{11}$ zero an extra $X$.

At a negative entry in the row named $z_i$ the column choice is blank.
Of the three terms of $H(z_i)$ the square supplies two row
marks, so give it an extra $X$. The term $-\eta z_i$ supplies
one row mark and one $\eta$. This accounts for all row marks
and proves \eqref{eq:extraX}. Read negative entries by rows from top to
bottom and from left to right. At the first applicable entry,
pair the blank of $H(z_i)$ with $-\eta z_i$ choosing a blank,
and the square with $-\eta z_i$ choosing $X$. The remaining
choice, $-\eta z_i$ choosing $-Y$, gives $Y$.

Neither boundary row has a negative entry. In the top row $C=0$,
so its row marks are precisely at the zeros before the one.
In the bottom row every zero has $C=1$, so its row marks are
precisely at the zeros after the one. These are exactly the two
sets of positions at which optional flags are available.

Group the signed inversion pairs by the intersection of the lower
row and the right column. The two entries of a pair come from the
two prefixes at that cell. In each prefix pair every negative
entry with the preceding positive entry. Toggle the row choice
if paired, otherwise the column choice if paired. A prefix
of sum one leaves just its last positive entry. Thus the surviving
pairs are indexed by the cells with $R=C=1$, namely the negative
entries and $Z_{11}$. The latter give the first statistic.
This gives $\mathcal A(X,Y,1+\delta,1+\epsilon)$.

\emph{The assignment reading.}
In column $k+1$ let the chosen position of $G$ have $a$ names
before it and $b$ after it. Each preceding position gives a blank,
each following position gives $(\eta-u)u$, and the $N-k$ factors
$F$ each give $u$. Thus we have $N-a$ single occurrences of $u$
and $b$ choices between $\eta$ and $-u$. Give each $-u$ an
extra $X$.

Suppose the column is assigned to row $i+1$ and $c$ of the $b$
choices are $-u$. Of the $N-a+c$ occurrences of $u$, exactly $i$
are advances. Each stay supplies one row mark, so
\[
  \#\text{stays}+i+k=N-a+c+k=N+(b-c)+2c .
\]
Here $b-c$ counts the occurrences of $\eta$. Over the assignment
the $i$'s and $k$'s each run through $0,\ldots,N$ once. Their
combined sum is $nN$, giving \eqref{eq:extraX}.

In the original order of the $u$'s flag every advance as well as
every stay that received an optional flag. If $i<N-1$, only the $i$
advances are flagged. For $i=N-1$, the first $N-1$ flags are advances
and all later flags are bottom flags. For $i=N$ read the flags as
\[
 \underbrace{\text{advances}}_{N-1},\quad
 \underbrace{\text{bottom flags}}_{p},\quad
 \text{advance},\quad
 \underbrace{\text{top flags}}_{q}.
\]
Unflagged occurrences are stays. This rule recovers the entire reading
from the positions and the recorded split. In particular it works
for $N=1$, where the first group of advances is empty.

Read the $b$ choices in order. At the first occurrence of an
unflagged $-u$ or an $\eta$ carrying $X$, exchange these two
alternatives. The unflagged
$-u$ is a stay, so inserting or deleting it leaves the other
instructions unchanged. The two choices have opposite signs
and each gives one $X$. The survivors at each position are
therefore a blank, $-Y$ and a flagged $-X$. List the $N-a$
single occurrences first and the $b$ choices second, retaining
the order within each list. This gives $T_{ki}$. Keep the split at
column $N$ even if the order of the flagged positions changes.
To invert, first interleave the two lists as prescribed by $a,b$,
then apply the reading rule in the original order.
Transposing the assignment preserves its permutation sign. The outside sign
comes from $\mathcal M_n$.
\end{proof}

\begin{remark}
For $N=k=b=2$ choose $-u$ twice. If the first, third and fourth
occurrences of $u$ have flags, column $N$ permits two readings.
The first flag is an advance. The third occurrence is either the
last advance with a top flag on the fourth, or a bottom flag with
the last advance on the fourth.
\end{remark}

\subsection{From flags to paths}\label{sec:flagpaths}
\begin{claim}\label{cl:width}
At fixed $X,Y,Z,W$ counts there is a signed matching
\[
 (-1)^{\binom n2}\mathcal R(T)\big|_{\delta=Z-1,\ \epsilon=W-1}
             \sm\mathcal R(\mathcal B).
\]
\end{claim}
\begin{proof}
First retain $\delta,\epsilon$. Write $\theta$ for an ordinary flag
in the column being read. Until the last two columns are interpreted,
the moves below preserve the number of flags in each column. Keep
the split attached to column $N$ throughout.

\emph{Changing the width.}
Use $u$ to count width, always at most $N$. Write
\[
 D=Xu\,\Lists(Yu),\qquad L=1\sqcup D,\qquad
 B=\Lists(\theta D).
\]
Call an entry of $D$ a packet. Define a triangular table with
rows indexed by final width $k$ and columns by initial width $i$,
both from $0$ to $N$. At $(k,i)$ start at width $i$ with sign
$(-1)^i$. Choose $i+2$ lists of unit steps $u$ and one boundary
choice $L\sqcup(-u)$, requiring final width $k$.
On the diagonal all lists are empty and the boundary choice is
blank. Thus the diagonal signs have product $(-1)^{\binom n2}$.
By Claim~\ref{cl:joinassign} we can incorporate the global sign
by joining this table to $T$, using $i$ as the row index in $T$.

Fix a final width and a column, allowing the intermediate
index $i$ to vary. For the choice $a+b=i$ in $T$, form a
first group of $a$ blank letters and a second group of the
$b$ letters chosen from the blank, $-Y$ and $-X\theta$.
Keep the $N-a$ optional flags separately, writing
$s=1+\theta$. Give each original letter width one
and a minus sign to account for $(-1)^i$. Insert the $i+2$
lists of added letters, in order, into the $a+1$ gaps in the first group
and the $b+1$ gaps in the second. If the
join switch changes $a$ while fixing $i$, split the same ordered
$i+2$ lists again according to the new $a$. Let $h$
be the width of the first group, counting its original and added letters. Of
the $N-a$ copies of $s$, give $h-a$ in order to
the added letters. This leaves $s^{N-h}$. At the first position
containing an original letter or an added
letter with a blank choice of $s$, exchange these two alternatives.
Only an added letter with
$\theta$ remains. The first group
gives $(u\theta)^h s^{N-h}$. In the second group exchange an added $u$ and an original
blank of sign $-1$ at the first such position. The two surviving
original choices now have positive sign and give $Yu$ and
$Xu\theta$.

\emph{Remove the leading run.} In every column erase the initial run of $Yu$
in its second group. Keep its length for the moment. Let $b$ be the
remaining total width, including the first group and the boundary
choice. Keep the first group and boundary choice with their column. If two
columns have equal $b$, choose the first such pair and exchange their
assigned rows and erased runs. Since the two runs are different lengths,
this reverses the permutation sign while keeping all letters and flags in
total. The remaining widths stay fixed. If all $b$ are distinct they exhaust
$0,\ldots,N$. No erased letter is then possible because the row widths
already have this sum. The surviving second group is empty or starts with
$Xu\theta$. Group each such letter with the $Yu$ letters that follow before
the next $X$. This gives $B$.

\emph{Use the boundary choice.}
Besides that choice we now have $h$ initial flagged steps,
$N-h$ optional flags and the list $B$ of flagged packets.
When the boundary choice is in $L$ and $h>0$, move the last
initial step to the boundary as $-u$. This opens one position
at the start of the optional flags.
\begin{itemize}
\item For a blank in $L$, put the freed flag in the new position.
\item For a packet, leave the position unflagged and prepend the
packet with the freed flag to $B$.
\end{itemize}
At $-u$ the width bound gives $h<N$. If the first optional
position is flagged, restore the blank. Otherwise take the
first packet of $B$ if present. In either case the recovered
flag restores the last initial step. This reverses the sign.

\emph{Scan the remaining flags.}
A negative survivor has $B$ empty and the first optional position
unflagged. Put $j=h$ and call this a stop at position $j+1$.
Keep the negative choice of width $j+1$
and all flags after position $j+1$.

A positive survivor has $h=0$. Use the boundary choice as the
first $L$. Read the $N$ optional positions in order. A flag
gives a blank in $L$. At an unflagged position take the next
packet of $B$. If none remains, stop. At a stop in position
$j+1$ keep the $j+1$ choices of $L$ already obtained and all
flags after the stop. To invert, remove the first $L$ as the
boundary choice. The next $j$ choices recover the flags at
blank positions and the packets, each with its flag, in order.
Restore the unflagged position of failure and the later flags.

In either stopped case there are $j$ flags plus those after
position $j+1$, fewer than $N$. Columns $i<N-1$ must stop. Column
$N-1$ can stop with $N-1$ flags, and column $N$ cannot stop.
In a stopped column $i$ we have $j\le i$. At the first repeated
$j$ exchange the two records in $L^{j+1}\sqcup(-u^{j+1})$ together
with their assigned rows, leaving the later flags at their columns.
This reverses the permutation sign and preserves the flag counts.
The stopped columns form an initial segment. Since $0\le j\le i$,
distinct stop indices force $j=i$ successively throughout that
segment. In a stopped column $f=i$ (even for $i=N-1$, since
$f<N$), so every later position is unflagged. Each stopped column $i$ gives $L^{i+1}$ or $-u^{i+1}$.
In reverse, restore the unflagged positions $i+1,\ldots,N$ before
undoing the scan. For the negative choice restore $i$ initial flagged
steps, $-u$ at the boundary and an empty list $B$.

If the scan reaches the end, it uses $N$ flags and gives $L^{N+1}$.
The remaining flags are on the packets left in $B$. To undo the
scan, prepend the recovered flagged packets to that list.

\sect{The penultimate column}
Write $B_t=\Lists(tD)$ for packets each carrying one mark $t$.
In column $N-1$ the stopped contributions are $L^N\sqcup(-u^N)$.
Reaching the end contributes $\epsilon L^{N+1} B_\epsilon$, since
using $N$ flags already gives one more than $N-1$.
Keep the negative choice separate. The positive choices give
\begin{equation}\label{eq:penultimate}
 L^N\sqcup\epsilon L^{N+1}B_\epsilon
       \sm (1+\epsilon)L^N B_\epsilon .
\end{equation}
For a stop take the empty list and no outside mark. When the scan
reaches the end, remove the first of the $N+1$ positions. If it is
blank, keep the outside $\epsilon$. If it holds a packet, use the
$\epsilon$ to prepend that packet to the list and leave no outside
mark. These alternatives are disjoint and reversible.

Insert the marked packets in order in the first available blanks of
$L^N$. The total width is at most $N$, so they fit. This marks an
arbitrary subset of the initial run of packets. Return the marked
packets to the list to invert, replacing them by blanks. Even a word
with all $N$ positions occupied permits this inverse.

\sect{The last column}
In column $N$ the result of the scan is $L^{N+1}B_\epsilon B_\delta$.
The split separates the remaining packets into $p$ carrying
$\epsilon$ and $q$ carrying $\delta$, in that order. At least $p+q+1$
positions of $L^{N+1}$ are blank because every packet has positive
width. Read the blank positions from the left.
\begin{enumerate}
\item Insert the $q$ packets with $\delta$ in the first $q$ blanks.
\item Keep the next blank as a separator.
\item Insert the $p$ packets with $\epsilon$ in the next $p$ blanks.
\end{enumerate}
Use list order within each group. The separator is the first
remaining blank. Thus the $\delta$ marks form an arbitrary subset
of the first run of packets and the $\epsilon$ marks an arbitrary
subset of the run immediately after that blank. Either run may be
empty. For the inverse take the marked packets of the second run
and then those of the first, leaving blanks. The two list lengths
recover the split.

Now replace $\delta$ by $Z-1$ and $\epsilon$ by $W-1$.
Carry the substitution choices by occurrence number of each kind
through the matching. At every optional site, including the outside
site of \eqref{eq:penultimate}, pair omission with the marked
negative blank. Toggle the first such site. The surviving sites
all carry their specified $Z$ or $W$.

\sect{Reading the paths}
At final width $i$ and column $j$ read the $j+1$ positions from $j$ down to zero.
If the nonblank indices are $d_1>\cdots>d_k$, put the
$r$th east step at height $d_r+r-1$ for $1\le r\le k$.
These strict indices recover weakly decreasing heights, and all
these steps have height at least their starting abscissa.
For $k>0$ continue south to $(k,k-1)$. At level $k-r$ take
one east step for each $Y$ in the packet at $d_r$, for
$r=1,\ldots,k$, descending one step between levels.
For $k=0$ use the vertical path. Conversely, the east steps
starting weakly above the diagonal recover $d_r$ by subtracting
$r-1$ from their heights. The steps below it recover the $Y$'s
by level.

For the $r$th packet the east step corresponding to its $X$ has
height $j$ minus the number of preceding blank positions. Hence in
column $N$ the first two runs just described give precisely the steps
at heights $N$ and $N-1$. In column $N-1$ the initial run gives the
steps at height $N-1$. No $Y$ step can be at either height since the
starting abscissa is at most $N-1$. The outside mark of
\eqref{eq:penultimate} gives the extra $W$ for any path from that
source. Negative blanks occur exactly at $i=j+1$ and carry no mark.
This gives $\mathcal B$.
\end{proof}

\begin{claim}\label{cl:cpaths}
There is a signed matching $\mathcal A(X,Y,Z,W)\sm\mathcal R(\mathcal B)$.
\end{claim}
\begin{proof}
In Claim~\ref{cl:topflags} replace $\delta$ by $Z-1$ and $\epsilon$
by $W-1$ and multiply both signs by $(-1)^{\binom n2}$.
On the ASM side pair each optional negative blank against omission
at the first opportunity, taking the top row first and reading both
rows from left to right. Apply Claim~\ref{cl:width} on the other side.
\end{proof}

\begin{claim}
There is a signed matching $\mathcal R(\mathcal B)\sm\mathcal D(X,Y,Z,W)$.
\end{claim}
\begin{proof}
Order vertices $(x,y)$ by $(x+N-y,x)$ lexicographically and sources
by increasing height. Switch the tails~\cite{GV} at the first shared
vertex of two paths, choosing the first two sources there. This
exchanges the two sinks. It leaves the portions up to that vertex
unchanged and preserves all step marks. The extra $W$ remains at
its source. Negative singletons are untouched.

For a disjoint family list the path sources as
$N,\lambda_1-1,\ldots,\lambda_t-1$ in decreasing order. Their sinks are
$\lambda_1,\ldots,\lambda_t,0$ in that order. Indeed an unused
source $j$ consumes sink $j+1$ by its negative singleton. The
higher of two disjoint paths must remain strictly above the lower
one at each common abscissa, so it ends strictly farther right.
The permutation splits into cycles, each consisting of an interval
of consecutive negative singletons followed by one path back to the
start of the interval. An empty interval means a fixed point.
Thus its sign cancels the signs of the singletons.

Read the east-step heights plus one on each path except the last.
This is the path encoding of \cite[Section 2.2]{BDZ}. The first part
in row $r$ must exceed $\lambda_r$ for the path to clear the next
source at height $\lambda_r-1$. Its upper bound comes from its own
source. At a positive abscissa $k$ common to successive paths, the
lowest vertex of the upper path there is at the height of its
$(k+1)$st east step, and the highest of the lower is at the height
of its $k$th. These are precisely the entries compared in a shifted
column, after subtracting one. Conversely the DPP conditions force
strictly decreasing lengths, and these inequalities make the
reconstructed paths disjoint, including the final path to zero.

The $j$th step starts at abscissa $j-1$, so weight $Y$ is exactly
the special-part test. Steps at heights $N,N-1$ count parts $n,n-1$,
respectively. The extra $W$ occurs exactly when $N-1$ is a path
source, equivalently when there is a row of length $N$. This
accounts for all four statistics.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:asm}]
Compose the two matchings through $\mathcal R(\mathcal B)$.
The two ends are ordinary sets with the four indicated grades.
Starting at either end, follow paired edges until reaching the
other. Reading the same walk backwards inverts the map.
\end{proof}

\begin{remark}
The unique order-three matrix with a negative entry has grades
$(1,1,1,1)$. It must go to the single row $(3,1)$. Here the
unit of $W$ comes entirely from the row length. The path with
the extra $W$ is vertical.
\end{remark}

\section{Square paths with and without labels}\label{app:square}

\begin{definition}
A square path of size $n\ge1$ goes from $(0,0)$ to $(n,n)$ by
north and east steps and ends east. It may go below the diagonal.
Label the north steps with $1,\ldots,n$ once each, increasing
up each column. Write $a_i=y-x$
at the bottom of the $i$th north step and $w_i$ for its label.
Let $b=-\min_i a_i$ and let $j$ be the number of steps on this
lowest diagonal. Read the labels by decreasing $(a_i,i)$ and
let $D$ be the inverse descent set. Use the statistics of
Sergel Leven~\cite{Sergel}.
\begin{align*}
 \area&=\sum_i(a_i+b),\\
 \dinv&=\#\{i<h:a_i=a_h,\ w_i<w_h\}\\
 &\quad+\#\{i<h:a_i=a_h+1,\ w_i>w_h\}
       +\#\{i:a_i<0\}.
\end{align*}
\end{definition}

\subsection{The archive}
\begin{definition}
For $n>0$ choose a point $p\in\{1,\ldots,n\}$. Start with one
token at each of $n$ sites and move the token at $p$ to site one,
leaving it there if $p=1$. Give the point $p-1$ units each of
area and dinv.

We define a \emph{footnote} to be a primed or unprimed
nonnegative integer. We write $\val(f)$ for its numerical value
and $\widehat f$ for its size, which is its value plus one if
primed and its value otherwise. Each prime reverses the sign.
For $1\le h\le n$ give site $h$ the record
\[
 f^{(h)}=[L_{h-1,h},\ldots,L_{1,h},R_{1,h},\ldots,R_{h-1,h}].
\]
The first record is empty. In each nonempty record the last
footnote must be unprimed. For $i<h$ the two footnotes $L_{i,h}$
and $R_{i,h}$ lie in mirror positions. Transfer
$\widehat L_{i,h}+\widehat R_{i,h}$ tokens from $h$ to $i$.
Process $h$ in decreasing order, so each site receives before
it sends. Require all final counts to be nonnegative.

Let $\#L'$ and $\#R'$ count the primes in the left and right halves
of all records. Including the contribution of the point, define
\[
 \dinv=p-1+\sum_{i<h}\val(L_{i,h})+\#R',\qquad
 \area=p-1+\sum_{i<h}\val(R_{i,h})+\#R',\qquad
 \sign=(-1)^{\#L'+\#R'}.
\]
Place the labels $1,\ldots,n$ in the sites, one per remaining token,
with no order inside a site. For label $i$ in site $b_i$ define
the descent set to be $\{i:b_i\le b_{i+1}\}$.
\end{definition}
\begin{claim}
Reversing the numerical values in each record with primes fixed
is an involution on archives that exchanges area and dinv and
fixes the point, sign and label sets.
\end{claim}
\begin{proof}
It exchanges the values in each mirror pair and
preserves the sum of their sizes. Thus the site counts and sign
stay fixed while area and dinv are interchanged.
\end{proof}

\subsection{Changing the distinguished diagonal}

\begin{definition}
For $j>0$ let $P_j$ be the labelled Dyck paths with $j$ north
steps starting on the diagonal, with their inherited statistics
and inverse descent set $D$. As before $q$ records dinv and
$t$ records area.
\end{definition}

\begin{definition}
Let the diagonal word $\tau$ list the labels on each occupied
diagonal in increasing order, highest diagonal first.
Index the occupied diagonals from lowest to highest by $0,\ldots,l$.
Diagonal $i$ has length $\rho_i$ and height $i-b$.
The area is $\sum_i i\rho_i$.
\end{definition}
\begin{claim}
The increasing runs of $\tau$ are exactly the diagonals.
\end{claim}
\begin{proof}
Some vertical rise joins each pair of consecutive occupied
diagonals, since the initial diagonal is nonpositive and the final
one nonnegative. Its labels increase, giving a descent in $\tau$
between the two diagonals.
\end{proof}
\begin{definition}
Number the runs by their diagonals, so run $b$ has height zero.
Use the insertion schedules of \cite[Theorems 2.2 and 3.1]{Sergel}.
We recall how to record each choice of an insertion position.
Insert the cars of runs $b,b+1,\ldots,l$, each run in decreasing
label order, then runs $b-1,\ldots,0$, each in increasing order.
In run $b$ all gaps are available, giving slot counts
$1,\ldots,\rho_b$ in insertion order. Work in the list of
cars in path order, each carrying its diagonal. Above run $b$,
insert immediately after a larger car in the same run or immediately
after a smaller one in the run below. Below run $b$, insert
immediately before a smaller car in the same run or immediately
before a larger one in the run above. Slots are numbered from zero in the
order of increasing added pair count, from right to left in
runs $i\ge b$ and from left to right in runs $i<b$.
\end{definition}
\begin{claim}
For fixed diagonal word and height-zero run $b$, slot choices are
independent and recovered by deleting in reverse order. The sum of the slot numbers
counts the two types of pairs. The remaining dinv contribution
is $\sum_{i<b}\rho_i$.
\end{claim}
\begin{proof}
This is the insertion theorem of \cite[Theorems 2.2 and 3.1]{Sergel},
with one bonus for each label below height zero.
\end{proof}

\sect{The unused grade}
\begin{definition}
Call the run at height zero the base and the number of a chosen
slot its digit. At fixed diagonal word put
$e_i=\sum_{h<i}\rho_h$ for $0\le i\le l+1$. Let $p(P)$ count
the two ordinary types of pairs of a path $P$. Its dinv at base
$i$ is $p(P)+e_i$.

For $0\le i\le l$ and any integer $g$ define $U_i(g)$ to be
the paths of this diagonal word whose height-zero run is $i$ and
whose unused grade $g-p(P)$ is a nonnegative multiple of
$\rho_i$. Thus the unused marks can be distributed equally over
the cars of the base. Write $S_d$ for the square paths of this
diagonal word and dinv $d$.
\end{definition}

\sect{Cutting a shuffle}
\begin{definition}
Write $O$ for an old position and $N$ for a new one in a shuffle.
Let $I$ count the pairs in which an $O$ precedes an $N$.
\end{definition}
\begin{lemma}[Binary cut]\label{lem:digit}
Fix positive integers $k,m$ and an integer grade $G$. Put $h=k+m$. There is a bijection from
weakly decreasing digits $k>d_1\ge\cdots\ge d_m\ge0$ with $G-\sum d_i$ a
nonnegative multiple of $k$ to shuffles of $k$ old and $m$ new positions
with $G-I$ a nonnegative multiple of $h$.
\end{lemma}
\begin{proof}
Read the digits in reverse as the numbers of old letters before
successive new letters. Since $d_1<k$, the resulting word ends
in $O$. Starting just after that letter, advance the cut
$(G-\sum_i d_i)/k$ letters, allowing full turns. Read the word
starting just after the cut.

Passing $N$ gains $k$ pairs. Passing $O$ loses $m$ pairs,
freeing $h=k+m$ marks including the $k$ spent on that step.
Thus to find the unused output $G-I$, count only the $O$'s
passed by the cut and multiply by $h$.

For each group of $h$ unused marks back up to and across the
preceding $O$. Finally back up across consecutive new letters
until the cut is just after an $O$. This recovers the original
cut since the original word ended in $O$. Read the digits and
restore $k$ unused marks for every step retraced.
\end{proof}

\begin{remark}
With $k=3$, digits $(2,0)$ and $G=11$, the initial word is $NOONO$. The
unused grade is $9$. Cut after three letters to obtain $NONOO$. This has one
pair, leaving $10$ unused. Back up across two old letters and
then the preceding new letter. With $G=26$ the cut advances
eight letters, five of them a complete turn.
\end{remark}
\begin{claim}\label{ordD:adjacent}
Fix the diagonal word and an integer $g$. For $1\le i\le l$
there is a bijection $U_i(g)\longleftrightarrow U_{i-1}(g)$
preserving area and the inverse descent set.
\end{claim}
\begin{proof}
In each run split the labels into maximal intervals of consecutive
integers. For each interval save the sequence of relative ranks
of its labels in reading order, then sort the labels increasingly
in that order. This preserves column conditions since all other
labels lie outside the interval. It sets aside exactly the inversions
of the saved sequence. Compute insertion digits on the sorted paths.
Within an interval path order is decreasing.

For a nonbase interval of $m$ cars there are $k$ eligible positions for the first, $k+1$
for the next, and so on. In insertion order its digits form
\[
 k>d_1\ge\cdots\ge d_m\ge0 .
\]
Indeed the same earlier anchors remain eligible throughout the
interval. Above the base the next car must be placed to the right of
the preceding one, and slots are counted from the right. Below the
base it must go to the left and slots are counted from the left.
In each case the previous car supplies the new slot bearing its
own old digit. Thus the displayed restrictions are necessary and
sufficient. Use the actual path order on the base run.

Start with the word of run $i$ in path order. Process the intervals of runs
$i-1$ and $i$ in increasing label order. Intervals of $i-1$ enter and
intervals of $i$ leave. All initial intervals are older than the entering
ones. Within either run a smaller interval is older. Each departing interval
is therefore the oldest present.

For the current word count pairs in which a car of an older interval
precedes one of a younger interval. Add the digits of all cars outside the
word and the pair counts of the saved permutations. At either base the pairs
in the word are the primary pairs of the sorted base. Thus this total is
$p(P)$. During each event keep all contributions except those involved in
the insertion or deletion fixed, and subtract these fixed contributions from
$g$ to obtain the local grade $G$.
\begin{itemize}
\item On entry apply Lemma~\ref{lem:digit} to the digits of the new interval
with $k$ the current word length. Read the old cars in their existing order
on the $O$'s and the entering cars in decreasing order on the $N$'s. The new
pairs are exactly those counted by $I$.
\item On departure read the current word backwards, using $N$ for the
departing cars and $O$ for the others. The pairs lost are exactly those
counted by $I$ in this reversed word. Apply the inverse cut. Save its digits
in the new insertion order of the departing interval. Leave the other cars
in their original order.
\end{itemize}
At either event the other cars present are the smaller lower-run cars and
the larger upper-run cars. Their number is the first insertion count on the
corresponding side. If it were zero, every upper label would be smaller than
every lower label, contradicting a rise joining the runs. By
Lemma~\ref{lem:digit} the unused grade remains a nonnegative multiple of the
current word length.

The final word gives the order of the new base. The digits outside the two
runs stay fixed. Decode the sorted path. In each interval put
the labels in the saved relative order on the new positions
in reading order. The inverse reverses the events and the
individual cuts. The diagonal word fixes area.
The saved permutations preserve the inverse descents within intervals.
Consecutive labels in different runs keep their reading order.
\end{proof}
\begin{remark}
Take the three runs $23,5,146$ in order from the bottom, with
base $2$. The labels in path order are $1,4,3,2,5,6$ at heights
$0,0,-2,-2,-1,0$. The ordinary pair count is three. At grade $g=3$
the two downward changes of base give
\[
\begin{array}{c|ccccccc}
 \text{event}&\text{start}&-1&-4&+5&-6&+23&-5\\\hline
 \text{word}&146&46&6&56&5&532&32\\
 \text{unused grade}&0&2&2&2&2&0&2
\end{array}
\]
Here $+23$ inserts the interval $\{2,3\}$ with digits $0,0$.
The two unused marks give the cut $NN|O$, hence $ONN$.
The interval enters after the $5$. The resulting Dyck path has labels
$3,5,6,4,1,2$ at heights $0,1,2,2,2,0$. One ordinary pair and two unused marks remain.
Both areas are seven and both descent sets are $\{3,5\}$.
\end{remark}

\begin{lemma}\label{lem:schedule}
For each diagonal word of size $n>0$ and integer $d$ there is a
bijection preserving area and the inverse descent set
\[
               U_0(d)\longleftrightarrow S_d\sqcup U_0(d-n).
\]
\end{lemma}
\begin{proof}
We move the base up one run at a time until the path has
dinv $d$ or we have paid for every run. Start at base zero in
$U_0(d)$. At base $i$ we are in
$U_i(d-e_i)$. If the path has dinv $d$, return it as a square
path. Otherwise the unused grade is at least $\rho_i$. Reserve
one mark for each car of run $i$ to pay its bonus. The same
path now belongs to $U_i(d-e_{i+1})$.

If $i<l$, move up one base at this grade by
Claim~\ref{ordD:adjacent} and repeat. If we have passed the top
test, we have reserved $e_{l+1}=n$ marks. Move down to base zero
at grade $d-n$ without testing and return the path in $U_0(d-n)$.

To reverse a square output at base $b$, start in $U_b(d-e_b)$.
For $i=b,b-1,\ldots,1$ move down to base $i-1$ at grade $d-e_i$
and restore the $\rho_{i-1}$ marks reserved for that run.
The path is now in $U_{i-1}(d-e_{i-1})$, with enough unused
marks to pass the forward test. For an output in $U_0(d-n)$
first go up to the top at grade $d-n$, restore the $\rho_l$
marks there and take the same descent. These instructions also
apply to a single run.
\end{proof}

\begin{remark}
One can keep the current base word, the insertion digits off
the base and the saved permutations until the output. Count a
call to the binary cut or its inverse as one cut, however many
letters the cut passes. Update the pair count at each cut and
decode only once. In each direction
an interval enters at most once and leaves at most once. The
extreme runs participate in only one change each if there is
more than one run. Thus the two traversals together take at most
$4n-4$ cuts. The path with heights $0,\ldots,n-1$ and labels
$1,\ldots,n$ at $d=n$ attains this bound.
\end{remark}
\subsection{Ordinary labels and inverse descents}
\begin{definition}
Fix a finite ordered alphabet $X$. Each ordinary label $z$ also
marks one occurrence of that label.
Use $u$ to count north steps. Put $a=ut$.
A power of $q$ shifts dinv and a power of $t$ shifts area.
In formulas for choices, sums denote disjoint unions, a minus
reverses sign and juxtaposition retains both choices. In a product
of operations apply the rightmost one first and keep the intermediate
states. We write $0$ for no choices and use $1$ in operator formulas
for the identity, which contributes the blank $1_{0,\ldots,0}$.
A reading specifies the arguments and the conditions on the bits
of an input or output family. In a signed matching of operations
fix the input family, the output reading and the total marks.
Retain intermediate readings and their choices. Carry the choices
in unchanged factors and pair opposite copies by identity, in the
order displayed when necessary.
\end{definition}
\begin{definition}
For $S_0\subseteq [n-1]$ cut the consecutive
standard labels after the members of $S_0$. Take $|X|\ge n$ for
these replacements. Replace the labels in block $i$ by the $i$th
letter of $X$. The block lengths give the content. An ordinary archive has a
set of labels in each site, one per remaining token.
Use the same strict inequalities for paths with ordinary labels
as for standard paths, including the column condition.
\end{definition}
\begin{claim}\label{ordD:cuts}
At fixed size, area and dinv, replacement
is a bijection from standard paths with $D\subseteq S_0$ to paths
of the specified content. The same holds for archives, with sign
preserved. Thus signed matchings for every content at fixed grades
give signed matchings at each exact inverse descent set.
\end{claim}
\begin{proof}
Number equal path labels in reading order. In every strict
comparison of two labels, the one required to be smaller occurs
later in the reading order. This holds for both kinds of pairs and for consecutive
steps in a column. The bonus depends only on the heights.
Thus the comparison fails in both readings at a tie.
In an archive number each group of equal labels by strictly
decreasing site index. Both numberings are forced by
$D\subseteq S_0$ and invert replacement.

For exact $D=T$ take all $S_0\subseteq T$ with sign
$(-1)^{|T|-|S_0|}$. At a standardized endpoint toggle the first
member of $T\setminus D$ in $S_0$ if possible and restore the
corresponding ordinary labels. Exactly $D=S_0=T$ remains.
Compose these cancellations with the matchings for the contents.
\end{proof}

\subsection{A queue for the Dyck subfamily}
\begin{definition}
We use the diagonal deletion of \cite[Section 4]{BG}.
Call the cars at height zero roots. Delete them and lower every
remaining height by one. Call the new roots heads. Each begins a
block ending just before the next head or at the end.
For the old root word $B$ let $\lambda_z(B)=\#\{i:B_i<z\}$,
counting repeated labels separately.
Write $h_i(H)$ for weakly increasing lists of $i$ ranks in $[0,H)$,
graded by sum, with $h_{-1}=0$ and $h_0$ the blank.
At a label $z$ put $Z_i(H)=z^i h_i(H)$.
\end{definition}
\begin{claim}\label{ordD:ranks}
Set aside the old roots with their labels, one $u$ per root
and one $q$ per increasing pair. At fixed multiset of heads, write
$b_z$ for the multiplicity of $z$, $t_z$ for the number of larger
heads and $b=\sum_z b_z$. Assign consecutive blocks in order
to the roots of $B$, requiring the first head at each root
receiving blocks to be strictly larger than the root.
The choices of head word and admissible assignment, without
any descendants of the heads, correspond bijectively to
\[
 a^b\prod_z Z_{b_z}(\lambda_z(B)+t_z).
\]
The marks count the heads, their area increase, the increasing
pairs of heads and their dinv pairs with old roots.
\end{claim}
\begin{proof}
The inequality at the first head is precisely the column condition.
Insert heads in decreasing order of label. A position for $z$
comes immediately after a smaller old root or a larger head.
Take the ranks from the right, allowing repeated heads at the
same position. Deleting in increasing order inverts this rule.
Each rank counts smaller old roots after the parent and larger
heads to the right. These are exactly the indicated pairs.
All deeper cars gain one unit of area and retain their comparisons
in the reduced path.
\end{proof}

\begin{claim}\label{ordD:rankrec}
For $H,i\ge0$ the following decompositions preserve all marks.
\begin{align}
 Z_i(H+1)&\sm Z_i(H)+zq^H Z_{i-1}(H+1),\label{ordD:high}\\
 Z_i(H+1)&\sm q^iZ_i(H)+z Z_{i-1}(H+1).\label{ordD:low}
\end{align}
\end{claim}
\begin{proof}
Remove one rank $H$ in the first decomposition or one zero
in the second if present. Otherwise keep the list in the first
and lower all ranks by one in the second.
\end{proof}

\subsection{Ordinary labels and auxiliary sites}
\begin{definition}
The path alphabet contains only ordinary letters. During a queue operation we
also allow auxiliary sites, each with a bit. The two kinds may be interleaved
in any order. Denote the mark of a site by its name. A state $f$ consists of
signed families $f_P(\boldsymbol{m})$ for a set $P$ of occupied auxiliary sites
and one nonnegative integer $m_z$ per ordinary letter. Write it as the
multilinear expression
\[
 f(\boldsymbol{m};\eta)=\sum_P f_P(\boldsymbol{m})\prod_{i\in P}\eta_i.
\]
Thus setting $\eta_i=0$ requires vacancy and setting $\eta_i=1$ forgets the
bit. Multiplying $\eta_i$ by $q$ marks occupancy. Let $\varepsilon$ set every
$m_z=0$ and every $\eta_i=1$. The constant $1$ has all bits vacant.

A bit records whether an auxiliary site is occupied. We define a
\emph{fill} as follows.
Let $\mathsf{A}$ raise every argument $m_z$ by one and replace every $\eta_i$
by $q\eta_i$. Let $\mathsf{A}_{>i}$ do this strictly to the right of $i$. Put
$L=q-1$. Define
\begin{equation}\label{ordD:D}
 \mathsf{D} f=\sum_{z\ {\rm ordinary}} zq^{m_z}\mathsf{A}_{>z} f
       +\sum_{x\ {\rm auxiliary}} Lx\eta_x\mathsf{A}_{>x}(f|_{\eta_x=0}).
\end{equation}
\end{definition}
\begin{claim}
At fixed arguments, bits and total marks, $\mathsf{A}\mathsf{D}\sm q\mathsf{D}\mathsf{A}$.
On ordinary letters alone, $\varepsilon\mathsf{D}^j f$ chooses the ordered word
$B$ of $j$ roots, with their label marks and one $q$ per increasing
pair, and takes $f$ at $(\lambda_z(B))_z$.
\end{claim}
\begin{proof}
In the first term the raised argument contributes an extra
mark, and in the second the new occupied site contributes it.
Starting at zero arguments, choosing $z$ raises precisely the
counts for larger labels. Thus $m_z$ counts the earlier smaller
roots when $z$ is chosen.
\end{proof}

\begin{definition}
To define the scan $\mathsf{V}_b$ on input $f$, choose the
set $P$ of occupied input sites.
Choose $b_i\ge0$ heads at each site with $\sum b_i=b$. At an auxiliary site
$b_i$ is at most one and must be zero for $i\in P$. Put
\[
 n_i=\sum_{h<i} b_h,\qquad t_i=\sum_{h>i} b_h .
\]
Take $f_P((n_z)_z)$ with $q^{\sum_{i\in P}n_i}$ and the following independent choices.
\begin{itemize}\setlength\itemsep{1pt}
\item At an ordinary $z$ take $Z_{b_z}(m_z+t_z)$.
\item At an auxiliary $x$ put $Q=q^{t_x}\eta_x$. Take
\[
             1\quad(b_x=0),\qquad x(Q-1)\quad(b_x=1).
\]
\end{itemize}
Retain the input choice and its marks, including the contribution
from $P$. The output bits are given solely by the chosen $\eta_x$
factors. Sum over $P$. Define the row $\mathsf{M}$ and its marked
version $\mathsf{M}'$ by
\[
 \mathsf{M}=\sum_{b\ge0} a^b\mathsf{V}_b,\qquad
 \mathsf{M}'=\sum_{b\ge0} q^b a^b\mathsf{V}_b .
\]
The prime adds one dinv mark per head.
\end{definition}
\begin{definition}
For a mixed list $X$ fix a bound $N$ on total degree in $u$.
Define $\boldsymbol{b}_X$ by applying the rows $\mathsf{M}$ to the all-vacant
blank from depths $N,N-1,\ldots,0$ in that order. At depth $i$
replace $u$ by $ut^i$.
\end{definition}
\begin{claim}\label{ordD:root}
At the prescribed degrees and total marks, $\varepsilon\mathsf{M}\sm\varepsilon$,
and extra rows below depth $N$ give a signed matching with the
same readings of $\boldsymbol{b}_X$. For ordinary $X$ the Dyck paths of fixed
content, size, area, dinv and $j$ roots
admit a signed matching with
\begin{equation}\label{ordD:paths}
 \varepsilon(u\mathsf{D})^j\boldsymbol{b}_X .
\end{equation}
\end{claim}
\begin{proof}
In $\varepsilon\mathsf{V}_b$ the largest site bearing any head has no available
rank, or has the opposite singleton choices $x(1-1)$. With no heads the scan
forgets the input.
A row of degree zero sends $f$ to the constant $\varepsilon f$. Some
row has degree zero, since there are $N+1$ rows. Starting with
the first such row encountered from depth zero, use $\varepsilon\mathsf{M}\sm\varepsilon$ on
the remaining rows.

On ordinary letters use Claim~\ref{ordD:ranks} for the first deletion.
The head word supplies precisely the input counts $n_z$.
Induct on the number of remaining cars. At every join use the
continuation for the actual head word before replacing its
reading by the family at its smaller-label counts. Thus grouping
the words by multiset loses no ordering choices. The substitutions
at successive depths supply the area shifts. Finally the $j$
fills restore the original root word and its comparisons.
\end{proof}

\sect{Moving an end site}
\begin{definition}
For an end bit let $f_0$ require vacancy and $f_*$ forget the
bit. Put $y=tx$. Define $U$ on pairs of readings $(f_0,f_*)$
at $y,X$, giving two separate families at $X,x$, by
\[
 (Uf)_*=f_*,\qquad (Uf)_0=f_*-ax\mathsf{A} f_0 .
\]
\end{definition}
\begin{claim}\label{ordD:ends}
For every mixed list $X$, at fixed arguments, remaining bits
and marks, in both readings of the end bit we have
\[
 U\boldsymbol{b}_{y,X}\sm\boldsymbol{b}_{X,x}.
\]
\end{claim}
\begin{proof}
Order the two readings $0,*$ and write $M=\mathsf{M}$, $T=\mathsf{M}'$,
$\Delta=M-T$. With columns for input and rows for output we have
\[
 \mathsf{M}_{y,X}\sm
 \begin{pmatrix}-ay M\mathsf{A}&M\\-ay\Delta\mathsf{A}&M\end{pmatrix},
 \qquad
 \mathsf{M}_{X,x}\sm
 \begin{pmatrix}\Delta-ax\mathsf{A} M&T\\ \Delta&T\end{pmatrix}.
\]
At the left end, no head gives $M$ with the bit forgotten.
A head requires a vacant input, raises every input count to its
right and contributes $ay(q^b\eta_y-1)$ with $b$ other heads.
At the right end, with no head, an occupied input receives $b$
marks. Use $f_*-f_0$ for the occupied choice, pairing the duplicate
vacant terms. A head contributes $ax(\eta_x-1)$ on a vacant input
and raises all output arguments to its left.

Let $U'$ replace $ax$ by $ay$ in $U$. Both $U\mathsf{M}_{y,X}$ and
$\mathsf{M}_{X,x}U'$ match
\[
 \begin{pmatrix}
 -ay(\Delta-ax\mathsf{A} M)\mathsf{A}&M-ax\mathsf{A} M\\
 -ay\Delta\mathsf{A}&M
 \end{pmatrix}
\]
by pairing the opposite copies of $T$. Use this comparison at
each of the $N+1$ rows, replacing $U$ by $U'$ at the next depth.
At the bottom $U$ acts on the constant blank. At total degree
at most $N$ some row has degree zero. Such a row reads everything
below it at $\varepsilon$ by Claim~\ref{ordD:root}. In this reading
$U$ preserves forgetting, so the two bottom inputs agree.
\end{proof}

\sect{Crossing an ordinary letter}
\begin{definition}
For consecutive sites, auxiliary $x$ and ordinary $z$, use $L,R$ for
the orders $x,z$ and $z,x$. Put $m=m_z$ and fix all other sites, arguments and bits.
For states $f^i$ in these two orders let $f^i_0(m),f^i_1(m)$ be the coefficients at the bit $x$ for $i=L,R$. In
particular the subscript $1$ here means occupied. Write
\[
 E^i_m=f^i_0(m)+q^m f^i_1(m).
\]
\end{definition}
\begin{lemma}\label{ordD:mixed}
For $\boldsymbol{b}$ and after any number of further fills, the following are
signed matchings at every remaining argument, fixing all total marks.
\begin{align}
 E^L_m&\sm E^R_m=:E_m,\label{ordD:diag}\\
 x f^L_0(m+1)&\sm x f^R_0(m)+zq^m f^R_1(m)
                 \sm (x-z)f^R_0(m)+zE_m .\label{ordD:cross}
\end{align}
\end{lemma}
\begin{proof}
The constant $1$ satisfies both rules. In using the second rule, we always
carry its indicated $x$. We show closure under $\mathsf{D}$ and every
$\mathsf{V}_b$, hence under $\mathsf{M}$. For a fill from outside the pair,
both arguments are raised together or both kept. For a fill in the pair, put
$Q=q^m$. The new vacant coefficients on both sides are $zQ f^i_0(m)$. The new
occupied coefficients are
\[
 zQ f^L_1(m)+Lx f^L_0(m+1),\qquad
 qzQ f^R_1(m)+Lx f^R_0(m),
\]
where $L=q-1$ as a factor. Substitution of \eqref{ordD:cross} and
\eqref{ordD:diag} gives both required matchings. In particular the two diagonal
readings reduce to
$zQ E_m+LQ(x f^R_0(m)+zQ f^R_1(m))$.

For a scan, fix the exterior choices and the number $i$ of heads in the pair.
There are $n$ heads strictly to the left of the pair and $t_0$ strictly to the
right. Put
\[
 H=m+t_0,\quad Q=q^H,\quad
 F=f^R_0(n),\quad G=q^n f^R_1(n),\quad E=F+G,\quad
 P=x f^L_0(n+1)\sm xF+zG .
\]
The outside sites see only the total $i$ in the pair, so their choices can be
carried. Use $Z_i=Z_i(H)$ and $Z_i^+=Z_i(H+1)$, taking negative subscripts to
mean empty families.

The diagonal readings on the left and right, using the input matching at $n$, are
\begin{align*}
 E'_L&\sm Z_i E+(Qq^{i-1}-1)Z_{i-1}P,\\
 E'_R&=Z_i(F+q^i G)+x(Q-1)Z_{i-1}^+F.
\end{align*}
The first term in each line has no head at $x$. With one head there, on the
left it sees $i-1$ larger heads and contributes one smaller head to the input
at $z$. On the right it gives $z$ one additional insertion position.
For the vacant outputs the left no-head branch uses $E_n^L$.
Apply \eqref{ordD:diag} on the input to replace it by $E$.
This gives
\[
 L'_0(m+1)\sm Z_i^+ E-Z_{i-1}^+P,\qquad
 R'_0(m)=Z_i(F+q^iG)-xZ_{i-1}^+F .
\]

For $i\ge1$ we use the signed matchings
\begin{align}
 (q^i-1)Z_i &\sm z(Qq^{i-1}-1)Z_{i-1},\label{ordD:rankone}\\
 (Q-1)Z_{i-1}^+ &\sm (Qq^{i-1}-1) Z_{i-1}.\label{ordD:ranktwo}
\end{align}
For $H,i\ge1$ write a weakly increasing rank list as a word of
heads and separators, with each head preceded by as many separators
as its rank. Number positions from zero. Represent $q^a-1$ by a position
in $0,\ldots,a-1$ and a choice $q$ or $-1$. Indeed the interior
grades pair with opposite signs, leaving $q^a$ and $-1$.
Keep the latter binary choice in both moves below.

For the first matching take $i$ heads and $H-1$ separators.
Distinguish a head by its index from the left, delete it and
keep its $z$. Its position from the left in the whole word is
its index plus its rank. For the second take $i-1$ heads and $H$
separators. Distinguish a separator by its index from the right
and delete it. The rank sum drops by one per following head.
Together with the following separators this gives its position
from the right. In each case record the position in the full
word. Reinsert the indicated symbol there to invert.
At $H=0$ empty rank lists or the cancellation $q^0-1$ give
the comparisons directly. At $i=0$ omit terms with $Z_{-1}$
or $Z_{-1}^+$.

Replace $P$ by $xF+zG$. In the diagonal comparison the $G$ terms agree by
\eqref{ordD:rankone}. For the $F$ terms use \eqref{ordD:ranktwo}.
This gives $E'_L\sm E'_R$. Finally
\[
 (x-z) R'_0(m)+z E'_R
 \sm xZ_i(F+q^iG)+x(zQ-x)Z_{i-1}^+F .
\]
In $x L'_0(m+1)$ apply \eqref{ordD:high} on $F$ and \eqref{ordD:low} on $G$.
The two $xzZ_{i-1}^+G$ terms cancel and give the displayed reading.
\end{proof}
\begin{remark}
For example, after one fill on these two sites starting at $1$, the vacant
coefficient is $zq^m$ and the occupied one is $(q-1)x$ in either order. The
second rule reads $xzq^{m+1}\sm xzq^m+zq^m(q-1)x$. Pair the two opposite
choices of grade $m$.
The factor $x$ in \eqref{ordD:cross} is a single prescribed mark. Removing it
at the end shifts a grade by one. It carries no choice to be recovered.
\end{remark}

\sect{Crossing another auxiliary site}
\begin{definition}
Call a family symmetric in $z,x$ if it admits a signed matching
interchanging these two mark counts while preserving the other
grades. At two consecutive auxiliary sites $z,x$, use the bit order $10,01$ and write
\[
 v=\binom z x,\quad w=\binom q1,\quad f=(1,1),\quad
 g=(x,qz),\quad Z=\begin{pmatrix}0&qz\\ x&0\end{pmatrix}.
\]
Define $\mathcal{T}$ on a single choice bearing $z^a x^b$,
where $a,b$ here are multiplicities. Retain its other data.
Offer $z^b x^a$ and one further choice per unit edge on the monotone
walk from $b$ to $a$. An edge with lower
endpoint $i$ contributes $L z^i x^{a+b-i}$ upwards and its negative
downwards.
\end{definition}
\begin{claim}\label{ordD:two}
For $\boldsymbol{b}$ and after any number of fills, two vacant or two
forgotten neighboring auxiliary sites can exchange places by a
signed matching. For a forgotten $z$ followed by a vacant $x$,
applying $\mathcal{T}$ gives a signed matching with vacant $z$ followed
by $x$ forgotten with one mark for occupancy. All comparisons
fix the remaining arguments, bits and total marks.
\end{claim}
\begin{proof}
We maintain symmetry in $z,x$ at $00$ and $11$, and a matching with $vP+wQ_0$
for symmetric families $P,Q_0$ at the single occupations. The
vectors list the two output choices in the order $10,01$. Matrix
products sum over intermediate bit states. The constant $1$
satisfies this. The four products $fv,fw,gv,gw$ give $z+x,1+q,(1+q)zx,q(z+x)$
and $Zv=zxw,\ Zw=qv$. This proves preservation under $\mathsf{D}$ since its two
nontrivial blocks are $Lv,Lg$ up to outside factors. A fill outside the pair
marks either both sites or neither.

For $\mathsf{V}_b$ fix the outside data. Let $Q=q^{t_0}$ with $t_0$
heads to the right. Carry one mark per occupied input for each
head to the left. With no head at the two sites, forget both inputs
and output $00$. With two heads only input $00$ contributes,
giving $zx,-Qzxw,qQ^2zx$ at zero, one and two occupied outputs.
With one head, choosing its site gives the blocks
\[
 00\to00:\ -z-x,\quad 00\to 1:\ Qv,\quad
 1\to00:\ -g,\quad 1\to1:\ QZ ,
\]
where $1$ means a single occupation. This proves preservation
by the four products above, since ordinary sites see only the
total number of heads in the pair.

Summing all outputs or taking $00$ gives the first assertion.
The operation $\mathcal{T}$ commutes with a symmetric factor. Indeed for a term
$z^c x^d$ of that factor split the walk from $b+d$ to $a+c$ at $b+c$, cancel
backtracking, and use symmetry in $c,d$ on the first piece. The second piece
keeps the factor. The vacant-vacant term is symmetric.
On $z$ the two choices are $x$ and $Lx=qx-x$. Pair the opposite
$x$'s. Since $\mathcal T$ fixes constants, this takes $zP+qQ_0$
to $qxP+qQ_0$.
\end{proof}

\subsection{From vacancies to draws}
\begin{definition}
A pool consists of sources of the following kinds. Its ordinary
labels and auxiliary sites form the passive list. A draw of size
$k$ records how many of its $k$ letters each source supplies and
which choices are primed. Sources are available afresh at each draw.
\begin{itemize}
\item An ordinary label $z$ offers one optional letter $-z$.
\item A passive auxiliary site $x$ supplies $b\ge0$ letters with
mark $x^b$. For $b>0$ we may prime the choice, giving $-qx^b$
instead. A free list at $x$ permits only the unprimed choice in that draw.
\item A left transfer to an earlier name $v$ has value $d\ge0$
and prime bit $p\in\{0,1\}$. It supplies $d+p$ letters with
mark $(-1)^p q^d v^{d+p}$. Each such letter requests one letter
in the draw at $v$.
\end{itemize}
\end{definition}

\sect{Three transfers}
\begin{definition}
Consider a draw at $v$ followed by one at $w$. Let $a$ count the
free letters from $x$ at $v$. At $w$ take $b$ letters directly
from the passive site $x$ with prime bit $e\le b$, and a left
transfer to $v$ of value $d$ with prime bit $p$. These are the
three transfers $v\to x$, $w\to x$, $w\to v$. Write $T=a+b$
and require $a\ge m$, where $m\in\{0,1\}$.
\end{definition}
\begin{claim}\label{ordD:routes}
Fix $T$, $m$, the number $b+d+p$ of letters supplied at $w$ and
the dinv contribution $d+e$. There is a cancellation of all choices
except those with $e=0$ and either
\[
 a=m,\quad d+p>0,\qquad\text{or}\qquad a=T,\quad d=p=0 .
\]
\end{claim}
\begin{proof}
With coordinates $(a,b,e,d,p)$ use
\[
\begin{array}{rcll}
 (a,b,1,d,p)&\longleftrightarrow&(a+1,b-1,0,d+1,p)&(b>0),\\
 (a,b,0,0,1)&\longleftrightarrow&(a-1,b+1,0,0,0)&(a>m).
\end{array}
\]
The first pair routes one primed letter through $v$. The second
sends one letter directly to $x$ and removes the left prime.
Each pair changes one prime and preserves the specified counts,
hence also the balance $d+p-a$ at $v$. In the first line the
reverse requires $e=0$, $a>m$ and $d>0$. When $d=e=0$, the
second line pairs every primed left choice with $a>m$ and every
unprimed choice with $b>0$. This leaves precisely the stated cases.
\end{proof}
\sect{A queue of names}
\begin{definition}
At birth append a draw from the current pool to the active list.
Its name $z$ is its birth index. Retirement removes the selected name
from the list. Fix a selection rule depending only on the ordered
active names, for example oldest first. The rule is external to the record.
Each occurrence of $z$ in its own or a later choice demands one
letter in its draw. Resolve demands in reverse birth order, replacing
each name by the marks of its draw. All draws after the birth of
$z$ allow left transfers to $z$.

Initially the pool consists of the optional letters of $X$.
Give birth to $j$ active names $z$ in order, each with mark $-uz$.
Select and retire an active name $x$, optionally giving birth to
a child $z$ carrying $-ax$. For this child's draw alone include a free
list at $y=tx$. After either choice make $y$ a passive source
for later draws. Left transfers to $x$ remain available. Stop
when there are no active names.
\end{definition}

\sect{Testing a vacancy}
\begin{definition}
A list consists of passive sites followed by a block $I$ of required vacant
auxiliary sites. We test one further auxiliary site $x$ in the passive part for
vacancy. Before it, forget the bits and put ordinary arguments zero. After it,
mark each occupied passive bit once and put each ordinary argument one.
Read the state $\mathsf{D}^j\boldsymbol{b}$ in this way for $j\ge0$. A queue
continuation has the names in $I$ waiting to retire. Start with
just the passive pool. A waiting name in $I$ has no birth mark.
Keep its demands as marks and allow no left transfer to it.
A new birth allows left transfers to its name in every later draw.

For the test insert a waiting name $v$ at a specified position in
the active order. Retain all passive sites, including $x$, and
allow left transfers to $v$. Make $j$ further births (omitting their $u$ marks), then process all waiting
names by the prescribed rule. Define
\[
 \mathcal{F}(v)=\sum_{d\ge0}v^d\mathcal{F}_d
\]
by keeping the $d$ demands at $v$ unresolved. Do not assign $v$
an initial birth mark. Each $\mathcal{F}_d$ retains every other choice,
including direct draws from $x$ and left transfers to $v$.
Each letter from $tv$ contributes one demand at $v$ to $d$.
Keep its $t$ mark and its source in $\mathcal F_d$. In particular,
such a letter is neither a direct draw from $x$ nor a left transfer
to $v$, even when a demand at $v$ is later met by a letter from $x$.
\end{definition}
\begin{lemma}\label{ordD:drawlemma}
Suppose that for every passive list with $x$ last, the test matches
the continuation obtained by removing $x$ from the pool and inserting
it at the specified waiting position in $I$, without a birth mark
or left transfers to $x$. Then for a test
anywhere there is a signed matching with $\mathcal{F}(v)$ in which each
$v^d$ is replaced by a draw of size $d$ from a free list at $x$
and the passive sites strictly to its right. The matching fixes
the total marks and the other requirements on the sites.
\end{lemma}
\begin{proof}
Induct on the number of passive sites to the right of $x$.
When $x$ is last, the draw at $v$ uses only free letters from $x$.
In the proposed queue select the first later draw $w$ taking
letters directly from $x$ or by a left transfer to $v$. Use the
coordinates of Claim~\ref{ordD:routes} with $m=0$. Here
$a=a_0+d+p$, where $a_0\ge0$ counts all other demands at $v$.
Thus $d+p>0$ forces $a>0$, and $d=p=0$ forces $b>0$ by the
choice of $w$. Neither exceptional case is possible. The same
draw is selected on return since $b+d+p$ is unchanged.

If no such draw exists, keep the demands at $v$ as marks $x$
and erase its free draw. This leaves exactly the waiting name of
the hypothesis. Restore its free draw to invert this step.
The retirement of $v$ and any later uses of $tv$ are retained
throughout.

For the induction step suppose the site immediately before the tested
site $x$ is an auxiliary site $z$.
Apply Claim~\ref{ordD:two} to move the test to $z$, leaving $x$
passive with an occupancy mark. On $b$ free letters at $x$ the operation
$\mathcal T$ gives
\[
 z^b+\sum_{i=1}^b(1-q)x^i z^{b-i}.
\]
These are a free list at $z$ and a passive choice at $x$.
The other factors in this draw stay fixed. In $\mathcal F_d$
exchanging the independent draws from the two passive sources
exchanges their counts. Thus we can rename the tested site $x$
and the passive site $z$, giving the order $x,z$.

Now move $x$ left across an ordinary letter $z$. Denote the passive suffix
after the pair by $Y'$. Write $P_i$ for a draw of size $i$ on $Y'$, and
$G_d(x)=\sum_{i=0}^d P_i x^{d-i}$. On the right of the crossing the vacancy
reading is $\sum_d \mathcal{F}_d G_d(x)$ by induction. In the forgotten reading
$E_0$ of \eqref{ordD:cross} it is $\sum_d\mathcal{F}_d P_d$. To see the latter,
insert a fresh auxiliary site restricted to zero occurrences immediately after the pair and
test that site. Such a site can carry no head or list letter and remains vacant
in rows started from $1$ and after fills. Deleting it changes no counts. It has
the shorter suffix $Y'$, so induction applies, with the original $x$ now a
passive auxiliary site. The fresh free list can only be empty.

By \eqref{ordD:cross} the new reading with a prescribed extra $x$ therefore uses
\begin{equation}\label{ordD:gdraw}
 (x-z)G_d(x)+zP_d\sm x\big[G_d(x)-zG_{d-1}(x)\big],
 \qquad G_{-1}=0.
\end{equation}
Pair the two opposite $zP_d$ choices. In the remaining negative choice the free
list is nonempty, so remove its first $x$. The other term already carries the
prescribed $x$. Lower the $x$-grade by one on both sides. This gives the
optional $-z$ in the draw.
\end{proof}

\begin{remark}
With two demands, a free list at $x$ and ordinary letters $z,w$ offer
\[
 x^2,\quad -xw,\quad -xz,\quad zw .
\]
In crossing $z$, the previously available draw of size two on $\{w\}$ alone is
empty. With one demand that draw is $-w$ and its two opposite copies in
\eqref{ordD:gdraw} cancel. The new draw offers $x,-z,-w$.
\end{remark}
\begin{claim}\label{ordD:fill}
Under the hypothesis of Lemma~\ref{ordD:drawlemma}, one further
fill followed by forgetting the passive sites, with ordinary
arguments zero, matches $\mathcal{F}(v)$ with each $v^d$ replaced by
the negative of a draw of size $d+1$ from the passive list.
All marks are preserved. One may exclude a fixed passive prefix
from the fill and this draw, retaining it in the continuation.
\end{claim}
\begin{proof}
Split the nonempty draw at its first used site.
\begin{itemize}\setlength\itemsep{2pt}
\item An auxiliary site $x$ gives $Lx$ in \eqref{ordD:D}. Apply
Lemma~\ref{ordD:drawlemma} there. For a positive amount $b$ the free list
supplies the other $b-1$ letters at $x$, giving $(q-1)x^b$,
the negative of the two passive choices.
\item An ordinary site $z$ gives $z$ in \eqref{ordD:D} and raises all passive
arguments to its right. Insert a tested site restricted to zero occurrences just after $z$ and
apply Lemma~\ref{ordD:drawlemma}. The free list is empty. This gives the
remaining $d$ letters strictly to the right of $z$. The initial $z$ is the
negative of its optional $-z$.
\end{itemize}
No fill at a final required vacancy contributes. A fixed prefix of passive
sites may be forgotten and excluded from this particular draw while remaining
available to the continuation.
\end{proof}

\sect{Reading the queue}
\begin{claim}\label{ordD:queue}
For a fixed retirement rule, fixed size and $j$,
content, area and dinv, the Dyck paths with $j$ roots
admit a signed matching with the queue records.
\end{claim}
\begin{proof}
We prove the following stronger assertion. For any passive list $Y$
and ordered block $I$ of waiting names, there is a signed matching
at fixed total marks between
$(u\mathsf{D})^j\boldsymbol{b}_{Y,I}$, with $I$ vacant, $Y$ forgotten
and ordinary arguments zero, and the queue continuation starting
with pool $Y$ and waiting names $I$. Keep demands at $I$ unresolved
and make $j$ additional initial births with their $u$ marks.
The claim uses the ordinary alphabet for $Y$ and $I=\varnothing$.
For example, a fill at a required vacancy is impossible. Accordingly
the only sources for the first draw are the sites of $Y$.
When a site is added to the active block, specify its identity
in the retirement order. The required position in the list of
vacancies is immaterial by Claim~\ref{ordD:two}.

First take $j=0$. Induct on the remaining total degree in $u$, then the number
of active names. With no active name use $\varepsilon\boldsymbol{b}_Y\sm1$.
Otherwise move the chosen active $x$ to the last position by the two-vacancy
exchanges. Write $I'=I\setminus\{x\}$. Use the end matching of
Claim~\ref{ordD:ends} with the new first auxiliary site $y$. Keep $y$
independent in the row readings and set $y=tx$ after the draw is formed.
For a child, let $v^d$ record its demands in the continuation
with passive list $y,Y$ and active names $I',v$. The last-site
hypothesis of Lemma~\ref{ordD:drawlemma} holds by induction since
the child branch uses positive degree. At the last test position
the induction gives a waiting child with the tested site removed
from the passive list and no left transfers to the child.
By the lemma a later draw can now take letters directly from
$y$ or send demands to the child by a left transfer.
In the vacant reading of $U$, the term $f_*$ retires $x$ alone.
The term $-ax\mathsf{A} f_0$ tests $y$ and raises all passive arguments
to its right. By Lemma~\ref{ordD:drawlemma} it gives a child with
mark $-ax$ and a draw of size $d$ from the free list at $y$ and
the pool at $Y$. In both cases $tx$ is a passive source
after retirement. Retirement alone decreases the active count.

Now induct on $j$ allowing any active block. The last fill acts on the state
after $j-1$ fills. A site finally required vacant was never filled in these
moves, and contributes no occupancy marks. The last-site comparison for this
state is the case $j-1$ with one additional active identity.
Claim~\ref{ordD:fill}, multiplied by $u$, gives the birth $-uv$ with its draw.
This last fill produces the first of the $j$ births. The test
allows left transfers to this birth in the remaining draws.
With $I$ empty,
\eqref{ordD:paths}
now gives the claim. For fixed degrees there are only finitely
many births and each demand moves to a strictly earlier name.
Join the comparisons for all smaller parameters along their
common records before following the signed matching.
\end{proof}

\sect{Recording a transfer by a footnote}
\begin{definition}
Number the births in order. A letter taken at an earlier name
$x$ in the draw of a later name $y$ transfers one demand from
$y$ to $x$. We record these transfers in the two slots of
the record at $y$ corresponding to $x$. A demand here is a token
in the archive. At each name add the demands from its marks to
the incoming transfers from later names, including any prescribed
exterior draws. Require this sum to equal the outgoing transfers to
earlier names plus the letters drawn from the original pool.
For a waiting name left unresolved, record its demand instead of
making its draw. All counts are nonnegative. Since transfers go
to earlier names, the demands bound all footnote sizes.
\begin{itemize}
\item For a left transfer to $x$, record its value and prime bit in
the left footnote.
\item For a draw of $b$ letters from $tx$ with prime bit $e$, give
the right footnote value $b-e$ and prime bit $e$. Its size is $b$.
A child drawing from the free list at $tx$ has $e=0$. Before $x$
retires the right footnote is $[0]$.
\end{itemize}
Both sizes count transferred demands. At fixed numerical value,
priming a right footnote adds one to both statistics. At fixed
size, removing its prime preserves area and lowers dinv by one.
We impose the last-slot restriction when we finish the records.
\end{definition}

\sect{The three transfers in footnote notation}
\begin{definition}
A transfer $v\to u$ takes one unit
of demand from $v$ to $u$. We measure its effect by the change in
the two balances. For a left footnote of value $d\ge0$ and prime
bit $p$ there are $d+p$ transfers, $d$ dinv marks and sign $(-1)^p$.
A right footnote of size $b\ge0$ and prime bit $e\le b$ gives $b$
transfers, $b$ area marks, $e$ dinv marks and sign $(-1)^e$.
We write $F_i$ for an unprimed right footnote from $i$ to a fixed
earlier name $x$, $F_i^+$ for the same choice with positive size, and
$\widehat F_i$ for an unrestricted right footnote to $x$. Write $L_{yz}$
for the left footnote from $z$ to $y$. The order is $x,y,z$.
Here $a$ will denote a transfer size, independent of the row parameter $ut$.

Fix an integer $m\in\{0,1\}$ and a total $T\ge m$ sent to $x$.
Call $F_y,\widehat F_z,L_{yz}$ a triangle. With $F_y$ of size at least
$m$, its coordinates satisfy
\[
 m\le a\le T,\qquad 0\le e\le\min(1,T-a),\qquad d\ge0,\quad p=0,1.
\]
Here $a$ is the size at $y$, $e$ is the prime at $z$, and $d,p$
are the value and prime of $L_{yz}$. The change at $y$ is
$h=d+p-a$ and the change at $z$ is $-T-h$.
The dinv contribution is $d+e$. There are $T$ area marks.
\end{definition}

\begin{definition}
Let $E$ record the choices outside the triangle. At each name
define the \emph{exterior balance} to be the demands from marks
plus incoming transfers minus outgoing transfers and original
letters drawn, all in $E$. Require a signed matching exchanging
the balances at $y,z$ and fixing all other balances and grades.
After inserting the footnotes require balance zero at every name.
Write $q$ for one extra dinv mark.
\end{definition}

\begin{claim}[Two direct slides]\label{ordD:cl:slide}
At fixed $T$, total marks and exterior balances outside $y,z$, we have
\begin{align}
 E L_{yz}F_y \widehat F_z&\sm E L_{yz}F_z,\label{ordD:eq:full}\\
 E L_{yz}F_y^+ \widehat F_z&\sm q E L_{yz}F_z^+.\label{ordD:eq:positive}
\end{align}
The exterior balances at $y,z$ may be exchanged.
\end{claim}
\begin{proof}
Apply Claim~\ref{ordD:routes} on the left with $v=y$, $w=z$
and $b=T-a$. Since $b+d+p=T+h$, fixing the number of letters
at $z$ fixes both balance changes. The $T$ letters at $tx$ give
the same area in every case. The survivors have
$e=0$ and either $a=m$ with $d+p>0$, or $a=T$ with $d=p=0$.
For \eqref{ordD:eq:full} take $m=0$.
At positive dinv keep $L_{yz}$ and put all $T$ transfers at $z$.
At zero dinv do the same when $p=1$. For $p=0$ the survivor sends
all $T$ from $y$. Send them from $z$ and use the exchange in $E$.

For \eqref{ordD:eq:positive} take $m=1$. At positive dinv the survivor
sends one from $y$. Send it from $z$ instead and decrease $d$ by
one, keeping $p$. This gives the extra mark and has a unique reverse.
At zero dinv the two choices $(a,p)=(1,1),(T,0)$ have balance
changes $(0,-T)$ and $(-T,0)$, with opposite signs. Use the
exchange in $E$ to cancel
them. A signed exchange suffices throughout. Take one copy of the
matching for the two indicated families, reversing one family's
signs for a cancellation. This convention also handles pairs
internal to one side of the matching.
\end{proof}

\begin{remark}
For example take $T=3$, $m=1$. The choice $(1,1,0,0)$ and
$(2,0,1,0)$ have the same changes $(-1,-2)$ and one dinv mark.
At zero dinv the two survivors $(1,0,0,1)$ and $(3,0,0,0)$
need the outside exchange. This is the precise point where the
order of retirements matters.
\end{remark}

\sect{Exchanging adjacent retirements}
\begin{claim}\label{cl:orderD}
Fix a pool, the queue of active names and an adjacent pair.
Process the queue from the front, appending children at the back.
There is a signed matching between continuations in this order
and with the pair exchanged. Each initially active name keeps
its demand. All grades are preserved. We may prescribe subsequent draw sizes
from the final pool, carrying their choices with the names.
\end{claim}
\begin{proof}
Carry earlier retirements unchanged. Follow the two names, calling
them $x,z$ in chronological order. They are active together up to
the first retirement. After both retire, any future use of their passive sites
also travels with the names. We work on the signed difference of
the two orders.

In the following cases count only right transfers from the
children of $x,z$ to these two parents. Keep left transfers to
the parents at their named destinations.

\emph{Zero or one child.}
With none, cross to the other order. With one, keep its parent if
the child sends no right transfer to the other parent. Otherwise
its parent must be second. Write $a>0$ for the total sent to the
first parent and $b$ for the total sent to the second. Change the
parent to the new second parent and use $(b+1,a-1)$ in the new
chronological order. Give the transfer of size $b+1$ the prime
bit of the old transfer of size $a$ and leave the transfer of
size $a-1$ unprimed. Each parent receives the same total when the one demand
from the birth is included. The birth alternative stays fixed.

\emph{Two children.}
Call them $v,w$ in birth order. Keep the birth demand at each
parent. Write $A$ for the total right transfers to $x$ and $B$
for the total to $z$. All $B$ are unprimed from $w$. The transfers
$v\to x$, $w\to x$, $w\to v$ are precisely the triangle of
Claim~\ref{ordD:routes} with $T=A$, $m=0$. Its pairs cancel on the
current side and leave both child balances fixed.

In the surviving cases with $d>0$ or $p=1$, all right transfers
come from $w$, with no right prime. Exchange parent order, keeping
the amounts at their named receivers and the children in their
chronological slots. This crosses to the opposite reading.

The only case left has $d=p=0$, with $v$ sending $A$ to $x$ and
$w$ sending $B$ to $z$. Thus each child uses only its own parent
for these right transfers. To exchange the parents we may carry
the two children with them if we can also exchange the children's
order. This includes $A=0$ or $B=0$.

\emph{Implementation.}
Pass over this last case and inspect the children as the next
pair. They enter consecutively. There are finitely many births.
At the first pair not passed over, either cancel there on the
current side, leaving all passed pairs unchanged, or cross there
and exchange every passed pair as well. In a crossing carry each
passed child's birth choice
and its outgoing transfers with the child. All outside uses between
birth and retirement see both children active and travel by name.
The mutual left footnote was empty. All other choices at birth
are available in either order. In particular no child acquires
a right transfer to a parent which has yet to retire.

The same pairs are passed over on returning. An internal pair
remains internal, and a crossing case remains a crossing case.
Thus the rule reverses itself and needs no recursive call to
signed composition.
\end{proof}
\sect{The records of a Dyck path}
\begin{definition}
In queue products let $P_j$ denote the records with $j$ initial
births processed oldest first. For the original pool these match
the paths $P_j$ by Claim~\ref{ordD:queue}. Let $P_0$ be a blank
of size zero and $G=\bigsqcup_{j\ge0}P_j$. For $F*G$ execute $F$,
then $G$ in the resulting pool, retaining all draws. Later draws
may use both footnotes to each retired name.

An unpointed record has one birth mark $-ux$ at each site $x$,
hence one basic demand. Use the archive footnotes with the last
slot unprimed and draw the remaining letters from the incoming pool.
Keep all marks and signs. The empty record is allowed.
\end{definition}
\begin{claim}\label{cl:unpointed}
In each pool $G$ admits a signed matching with the unpointed
records. It preserves size, area, dinv and the
marks drawn from the incoming pool, also with subsequent draws
of prescribed sizes.
\end{claim}
\begin{proof}
Use the queue records in the given pool. Set aside the empty record.
Process the oldest active name $x$. Group the cases by the number
$m$ of active names $y_1,\ldots,y_m$ remaining after this retirement.
If $m=0$ we are done. Otherwise only $y_m$ can be a child of $x$.
There is no right transfer to $x$ from any earlier $y_i$.

If $y_m$ was initial it carries $-uy_m$ and has zero right transfer
to $x$. If it was a child with mark $-utx$, give it $-uy_m$ instead
and increase its unprimed right transfer to $x$ by one. The extra
transfer moves the birth demand to $x$ and contributes the required
area mark. These cases give exactly $-uy_m F_{y_m}$, the initial
case being distinguished by zero size.

For $1\le i\le m$ consider the family in which right transfers
to $x$ from $y_1,\ldots,y_{i-1}$ vanish, the one from $y_i$ is
unprimed, and those from $y_{i+1},\ldots,y_m$ are unrestricted.
We have reached $i=m$. For $i=m,\ldots,2$ apply
\eqref{ordD:eq:full} backwards to $y_{i-1},y_i$ to match this
family with the one at $i-1$. The two sites
have the same basic demand and the same options to earlier names
apart from the indicated transfers to $x$. Carry their other
choices with them. Later waiting names have the same left options
to both. Claim~\ref{cl:orderD} exchanges their future
retirements, including prescribed later draws. This supplies the
required outside matching at every step. Compose at the common
families, keeping internal pairs on their own side. At $i=1$ only
the right footnote from $y_1$ to $x$ must be unprimed.

Repeat on the remaining nonempty list, keeping the earlier records.
Its first birth is already paid for. Each birth mark $-uy_i$
supplies the single basic demand at its site. Later draws keep
their original sources.
\end{proof}

\subsection{Interchanging two batches}
\begin{definition}
We define a batch $H_h$ to consist of $h$ initial births
followed by their retirements without children.
\end{definition}
\begin{definition}
Let $h,k$ be the sizes of two batches, with $n=h+k$.
Number the sites in birth order. In the two batches
together all pairs have a left footnote. The right footnotes
are precisely the transfers from a site of the second batch to a
site of the first. All other data consist of one basic demand per
site, draws from the incoming pool, and any prescribed later draws.
Require the demand equation at every site of both batches.
\end{definition}

\begin{claim}\label{cl:dcommute}
In any pool, including subsequent draws of prescribed sizes,
$H_h*H_k\sm H_k*H_h$ at fixed total marks and demands on the
incoming pool. The only variable transfers used are original left
footnotes and right transfers in the original direction.
\end{claim}

\begin{proof}
Use the identity if a batch is empty or the sizes agree. Write
$1,\ldots,h$ for the receiving sites and $1,\ldots,k$ for the
sending sites, with sender $j$ at position $h+j$.

\emph{First positive transfer to a new receiver.}
Read the senders in increasing order. Maintain an initial segment
of receivers that have received a positive right transfer from
a processed sender. Initially its length is zero. If the next
sender has no transfer to a new receiver, keep its transfers.
Otherwise let $i$ be the first unused receiver. Keep the transfers
to all receivers before $i$.

Choose the largest receiver $a_i$ with a positive transfer from
this sender $j_i$. Record its prime bit $p_i$ and remove the prime
if present, keeping the size. Slide the positive unprimed transfer from
$a_i$ down to $i$ by \eqref{ordD:eq:positive}. An adjacent step uses
the sender as the common source and the two receivers as the
other vertices of the triangle. Here identify $y$ with the larger receiver and $z$ with the
smaller, reversing all arrows of the triangle. This negates
all the changes in balances, so the two lines of the triangle
switch still preserve them. The mutual left footnote runs from
the larger to the smaller receiver, as required.

Earlier senders have no right transfer to either receiver in the
step. Later senders have unrestricted choices to both. Left
footnotes to every third site have matching options, since the
two sites are adjacent. Thus an outside exchange just transposes
the two names in these other data, including exterior draws,
and leaves the mutual left footnote for the switch. This proves
the outside hypothesis without a change of queue order.

Each successful step has a unique inverse on its target by
\eqref{ordD:eq:positive}. Here the outside exchange is a bijection,
so the two zero-dinv survivors cancel on the original side.
Together with the triangle cancellation this gives a signed
enlargement from the result of the slide to its input.
When all steps succeed, we have used exactly one new receiver.
Keep $a_i-i$ dinv marks and the bit $p_i$, which contributes
one more mark and a minus sign if set.

\emph{Putting the first transfers at the end.}
Suppose there are $r$ used receivers. The recorded data satisfy
\[
 1\le j_1<\cdots<j_r\le k,\qquad i\le a_i\le h,\qquad p_i\in\{0,1\}.
\]
At receiver $i$ all senders before $j_i$ have zero right transfer,
sender $j_i$ has a positive unprimed one and later senders have
unrestricted right footnotes. Resolve the receivers in order
$r,r-1,\ldots,1$. Use \eqref{ordD:eq:positive} to move the first
positive transfer from sender $j_i$ to sender $k-r+i$.
Earlier receivers allow unrestricted transfers from both senders
of each step. Receivers already processed have their first
transfer strictly farther right, and unused receivers see
neither sender. Thus transposing the remaining data of the two
senders gives the required exchange. Here the arrows have their
original orientation.

These slides give $k-r+i-j_i$ more dinv marks at receiver $i$.
Again the outside exchange is a bijection.

\emph{Reading the same records in either order.}
The right transfers now have the following description in
\emph{absolute} positions. For $1\le i\le r$ there is a positive
unprimed transfer from $n-r+i$ to $i$ and unrestricted transfers
to $i$ from all later positions. All other right transfers are
zero. This description uses only $n,r$. All left footnotes remain.
The recorded triples $(j_i,a_i,p_i)$ determine how to undo the slides. First
undo the sender slides. Then undo the
receiver slides in reverse order, putting $p_i$ back at $a_i$.
Each reverse sender slide restores a positive unprimed first
transfer one sender earlier. Each reverse receiver slide restores
the largest positive transfer one receiver farther right. In particular the
displayed ranges are the only conditions on the extra data.

\emph{Transposing the data.}
Place one rook for each $i$ in a rectangle of $k$ rows and $h$
columns, numbering rows from the bottom and columns from the left.
In increasing order of $i$ put its rook in row $k+1-j_i$ and
the $(a_i-i+1)$st unused column. Give it the prime bit $p_i$.
This gives every placement of $r$ such rooks in distinct rows
and columns once. Read in decreasing row order to recover $j_i$
and count still unused columns to the left to recover $a_i-i$.

For each rook count the empty rows below it and the empty columns
to its left. Also count once each pair in which one rook is both
below and to the left of the other. These counts give exactly the
slide marks. Indeed the empty rows below rook $i$ number
$k-j_i-(r-i)$. Of the $a_i-i$ unused columns to its left when
it is placed, some stay empty and the others receive later rooks
in lower rows. These give precisely the indicated pairs.

Transpose the rectangle, carrying each prime with its rook.
This exchanges the counts of empty rows and columns and preserves the
pairs, signs and prime marks. Keep the transfers in their absolute
positions and undo the slides for the opposite batch order.

If a cancellation applies during either stage, make the first
such cancellation and undo all successful steps. This is the
composition of the signed enlargements above. It includes the
actual drawing choices in each outside exchange. All families
are finite by the fixed total demand and the strictly backward
direction of transfers.
\end{proof}

\begin{samepage}
\begin{remark}
Let $h=4$, $k=3$ and $(j_i,a_i,p_i)=(1,4,1),(3,2,0)$.
The first rook sees one empty row below and two empty columns
to its left. The pair contributes once and the prime once, giving
five dinv marks.
\[
\renewcommand{\arraystretch}{1.13}
\begin{array}{r|c|c|c|c|}
\cline{2-5}
3&&&&\bullet'\\\cline{2-5}
2&&&&\\\cline{2-5}
1&\bullet&&&\\\cline{2-5}
\multicolumn{1}{c}{}&\multicolumn{1}{c}{1}&\multicolumn{1}{c}{2}&\multicolumn{1}{c}{3}&\multicolumn{1}{c}{4}
\end{array}
\qquad\xrightarrow{\ \text{transpose}\ }\qquad
\begin{array}{r|c|c|c|}
\cline{2-4}
4&&&\bullet'\\\cline{2-4}
3&&&\\\cline{2-4}
2&&&\\\cline{2-4}
1&\bullet&&\\\cline{2-4}
\multicolumn{1}{c}{}&\multicolumn{1}{c}{1}&\multicolumn{1}{c}{2}&\multicolumn{1}{c}{3}
\end{array}
\]
The new triples are $(1,3,1),(4,2,0)$. The four slide marks
now come from two receiver slides and two sender slides.
\end{remark}
\end{samepage}
\subsection{Pointing a birth}
\begin{definition}
For $m\ge0$ let $B_m$ consist of the weakly increasing lists of $m$
nonnegative integers, with sum as $q$-grade. Put
$T=\bigsqcup_{m\ge0}B_m\times P_m$. In products we read $P_m$
as the queue on $m$ initial births. We fix size and total grade,
which bound the lengths and entries of the lists.
\end{definition}

\begin{claim}
For any $h\ge0$, at fixed size, area, dinv and demands on the
incoming pool, including later draws of prescribed sizes, we have
\begin{equation}\label{eq:batch}
 H_h*T\sm\bigsqcup_{m\ge0} B_m\times P_{h+m}.
\end{equation}
\end{claim}
\begin{proof}
For $h=0$ the readings agree by definition. Otherwise, on the
right process the first $h$ names before any others, starting
with $x$. Write $r$ for the original summation index, so we
start with a list in $B_r$ and $h+r$ initial births.
After processing $x$ let $m=r$ if it has no child and $m=r+1$
otherwise. The $m$ names following the remaining distinguished
names in the queue are $y_1,\ldots,y_m$, with the child last
when present.
Give them marks $-uy_i$. For a child the change from $-utx$
requires one extra unprimed right transfer to $x$. Thus, keeping
all other data, the choices on the right are $B_m$ with no right
transfer to $x$, or $B_{m-1}F_{y_m}^+$ for a child. The latter
requires $m>0$.

When $x$ retires before the additional births, the choices are
$B_m\prod_{i=1}^m\widehat F_{y_i}$. Keep the case with no right
transfer to $x$. Otherwise mark the first position with a positive
right transfer to $x$ and set aside its prime bit, keeping its size.
By \eqref{ordD:eq:positive} sliding the marked unprimed transfer
one position to the right supplies one dinv mark. Indeed all earlier
positions have zero right transfer to $x$. The two adjacent names
have identical options to the other distinguished names. While
those retire, both names are active. Carry their outside choices
with them and use Claim~\ref{cl:orderD} on their continuation.

Write $U=(u_1,\ldots,u_m)\in B_m$. Group the records by $U$,
the first positive position $i$ and its prime bit. For each
$i<m$ match the unprimed group at $i$ with the primed group
at $i+1$ on the same list. One slide supplies the dinv mark
for the prime, which reverses the sign.

Only the primed first position and the unprimed last position
remain. At the primed first position remove the prime and slide
to position $m$. The prime and the $m-1$ slides supply $m$
marks. Raise every entry of $U$ by one. This cancels the
primed first groups against exactly the unprimed last groups
with $u_1>0$. To reverse the comparison lower every entry by
one, undo the slides and restore the prime. For $m=1$ the
prime alone supplies the mark.

At the unprimed last position with $u_1=0$, delete the first
zero. This gives $B_{m-1}F_{y_m}^+$, with inverse given by
prepending a zero. All comparisons use signed matchings on
the indicated groups. Keep pairs internal to either side of
a slide and compose successive slides as in
Section~\ref{sec:conventions}. Repeat for the remaining
distinguished births, carrying all subsequent draws.
\end{proof}

\begin{remark}
For $U=(0,2,2,2,5)$ a prime at position three pairs its group
with the unprimed group at position two on $U$. A prime at
position one pairs its group with the unprimed last group on
$(1,3,3,3,6)$. The unprimed last group on $U$ gives the
child list $(2,2,2,5)$.
\end{remark}
\begin{definition}
A word of batches is an ordered product under $*$ of batches $H_h$,
$h>0$, each with a strictly increasing list of $h$ nonnegative
integers in birth order. Give the batch the additional sign
$(-1)^{h-1}$ and add the sum of its entries to dinv.
Call a batch containing zero a \emph{zero batch}.
Write $W_d$ for the nonempty words at dinv $d$ with a distinguished
birth in the first batch.

On a line or an oriented circle of $j>0$ positions place a
nonnegative integer at each position. Call a gap a \emph{rise}
if the next entry is strictly larger. Require a cut at every
other gap and allow a cut at each rise. Give each uncut gap
sign $-1$. The ends of a line are fixed. On a circle read the
entries and cuts from a distinguished position in the given
orientation. This reading determines the circle completely.
\end{definition}

\begin{claim}\label{cl:batchwords}
At fixed size, grades and demands on the incoming pool, $T$
admits a signed matching with all words of batches, and $G$
with the empty word and the words beginning with a zero batch.
Both matchings allow subsequent draws of prescribed sizes.
\end{claim}
\begin{proof}
On a line toggle the cut at the first rise from the left.
The entries stay fixed, so the same rise is selected on return
and the sign reverses. The survivors are weakly decreasing with
every gap cut and positive sign. If the first entry is zero,
all entries are zero.

Place a cut line of length $j$ on $P_j$, adding the sum of the
entries to dinv. Reversing a surviving line gives a choice of
$B_j$. Requiring the line to start with zero gives just one
surviving choice on $P_j$. Thus on taking the union over $j$ the
two readings give $T$ and $G$, respectively, with the empty
word for $j=0$.

Now keep the first block of the line and let $h$ be its length.
Its entries are strictly increasing and its $h-1$ uncut gaps
give the batch sign. If a suffix follows, the separating gap is
cut regardless of the entries on its sides. Apply the same
cancellation to the suffix and reverse its surviving entries.
With the first block fixed we obtain $B_{j-h}\times P_j$.
By \eqref{eq:batch}, taking all $j\ge h$ gives $H_h*T$.
Repeat on the remaining $T$. Each step sets aside at least one
birth, so we may join all the comparisons at fixed size and grade.
This matches $T$ with all words and $G$ with the empty word or a
word beginning with a zero batch.
\end{proof}

\begin{claim}\label{cl:darchive}
At fixed $n>0$, area, ordinary content and dinv $d$, the
square paths with these labels admit a signed matching with ordered
products under $*$ of nonempty records of $G$ of total size $n$.
Call each factor a block. Mark one birth by its index in the last
block, with no grade shift. Each cut between blocks reverses sign.
\end{claim}
\begin{proof}
\emph{Pointing the first batch.}
Apply Lemma~\ref{lem:schedule} over the diagonal words of the
given area with inverse descents allowed only at the cuts of
the fixed content. By Claim~\ref{ordD:cuts} this gives ordinary
paths. Write $S_d$ and $U_0(d)$ also for the resulting unions.
For a Dyck path $P$ with $j$ roots, place a cut circle of length
$j$ on $P$, adding its entry sum to $p(P)$ to give $d$.
Toggle the cut at the first rise from the point. Only constant
circles survive, with every gap cut. All starting positions give
the same reading, hence just one circle if $(d-p(P))/j$ is a
nonnegative integer, precisely when $P\in U_0(d)$. On the full
family keep the circle fixed and apply Claim~\ref{ordD:queue}
to the paths at each pair count in the original pool.

There is always a cut since the entries cannot increase strictly
all the way around. Moving backwards from the point, find the first
cut and open the circle immediately after it in the forward order.
The point lies in the first block. Conversely, join the ends of a
line pointed in its first block, insert a cut at the join and read
from the point. These operations are inverse even for periodic
entries, and the cut at the join has positive sign.
Process the suffix as in Claim~\ref{cl:batchwords}. Keep the point's position in the first
block through \eqref{eq:batch} to distinguish the corresponding
birth. This gives the signed matching $U_0(d)\sm W_d$.

\emph{Example.} On $(\underline{2},0,1,3,0,1)$ cut only after
the $2$ and the $3$. Opening gives $(0,1,\underline{2})\,(0,1,3)$.
The first rise from the point splits the second block into
$(0)\,(1,3)$.

\sect{Swap with the first zero}
Let $Z_d$ consist of the words of $W_d$ having a zero entry.
In any other word lower every entry by one. There is one entry
per birth, giving the comparisons
\[
 S_d\sqcup U_0(d-n)\longleftrightarrow U_0(d)
 \sm W_d\longleftrightarrow Z_d\sqcup W_{d-n}.
\]
Use the same signed matching at grade $d-n$ to join
$U_0(d-n)$ to $W_{d-n}$.
Following the alternating paths gives a signed matching
$S_d\sm Z_d$. The complementary parts are empty for $d<n$.

For a word of $Z_d$ use the adjacent commutations of
Claim~\ref{cl:dcommute}. Move the first zero batch left to
the front, then move the original first batch right to the
position vacated by the zero batch. Carry the lists and the point
with their batches. If the first batch contains zero, do nothing.

The resulting words start with a zero batch and have a point
strictly before the second zero batch, if any. To undo, exchange
the first and pointed batches. All intervening batches and a moved
pointed batch are positive, so the restored first zero is uniquely
determined. With signed commutations these are matchings on the
fixed batch data. Same-side pairs stay on their own side.
On return use the adjacent interchanges in reverse order.

\emph{Example.} Suppress all transfer choices and write each list
in parentheses. Underline the entry of the pointed birth.
\[
 (\underline{2},4)\ (1)\ (0,3)\ (0)
 \quad\longleftrightarrow\quad
 (0,3)\ (1)\ (\underline{2},4)\ (0).
\]
The first zero has moved to the front. In the reverse reading
the pointed batch gives the other end of the exchange.

\sect{Cutting the word}
Expand each block by Claim~\ref{cl:batchwords}, keeping the marked
index within the last block. Number the batches from the left and
let $p$ index the batch containing that birth. The possible cuts are
immediately before a zero batch of index $i$ with $2\le i\le p$.
Toggle the first such cut. The survivors are precisely the words
just obtained.

\end{proof}

\sect{Completing the footnote records}
\begin{claim}\label{cl:complete}
The pointed products of Claim~\ref{cl:darchive} match the signed
archive records with the remaining demands drawn from the original
pool, preserving the grades of that claim.
\end{claim}
\begin{proof}
Read each block by Claim~\ref{cl:unpointed}.
Across a cut a later birth has both footnotes to every earlier
birth. Number the births $1,\ldots,n$ and let $p$ be the
position of the distinguished birth. A cut may occur after any
$i<p$. Its only effect on the footnotes is to allow a prime
on $R_{i,i+1}$, the last slot of $f^{(i+1)}$.

At the first $i<p$ with $R_{i,i+1}$ unprimed, insert or erase
the cut after $i$. This reverses sign and leaves all transfers
unchanged. The survivors have a cut and a prime at every such
boundary $i<p$. Erase both. Their signs cancel, and each erased
prime contributes one to both statistics and transfers one
demand from $i+1$ to $i$. Together these transfers move a
single demand from $p$ to site one. We have obtained precisely
the initial counts and the two contributions of $p-1$ in the
archive. Every last slot is now unprimed. Restore the cuts and
primes from $p$ to invert this step. The final counts are
unchanged, so the transfers are legal in both directions.
\end{proof}

\begin{theorem}\label{th:squarepaths}
For each $n\ge1$ there is an involution on labelled square paths
of size $n$ interchanging area and dinv and preserving $D$.
Restricting to $D=[n-1]$ and forgetting the labels gives an
involution on unlabelled paths interchanging area with the number of pairs
$i<h$ having $a_i-a_h\in\{0,1\}$ plus the number of negative
$a_i$. The empty path is fixed.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:squarepaths}]
Apply Claims~\ref{cl:darchive} and~\ref{cl:complete}.
Each external draw places a subset of ordinary labels at its
site. The $n$ external letters cancel the signs of the $n$
births. Only the footnote primes contribute signs and the
external labels add no dinv. Use Claim~\ref{ordD:cuts} to pass from
the matchings at fixed content to the matching for standard
paths and archives at each exact inverse descent set. Reverse
the numerical values in each record, fixing the primes, labels
and point, and follow the archive matching backwards. Use the
resulting bijection for $\area<\dinv$, its inverse for
$\area>\dinv$ and fix equality.

For $D=[n-1]$ the unique labelling has decreasing reading
word. It increases up each column and contributes every pair
of the two indicated diagonal types. Forgetting it gives the
unlabelled involution.
\end{proof}

\begin{remark}
For $n=2$ the path $ENNE$ has levels $(-1,0)$, area one and
one bonus inversion. It lies on the diagonal of the joint
distribution, so our unlabelled convention fixes it.
\end{remark}

\section{Straight and skew shifted set-valued tableaux}\label{app:p28}

We give a bijective form of the expansion of Chiu and Marberg
\cite[Corollary~4.1 and Theorem~5.3]{CM} for straight and skew
shapes. Our basic step moves a vertical strip past the entries of one
absolute value. Here a vertical strip adds at most one cell to
each row. The matching works from the top down. Only rows
of equal length in the two given shapes need to carry a bit
between consecutive comparisons.

\begin{definition}
A strict partition \(\lambda\) has strictly decreasing positive
parts. Number its rows from the bottom, with row \(i\)
beginning in column \(i\) and ending in column \(\lambda_i+i-1\). A
shifted set-valued tableau fills each cell with a nonempty finite subset
of \(1'<1<2'<2<\cdots\). Call \(k'\) and \(k\) the primed and
unprimed ranks of absolute value \(k\). Along a row from left to right and a column from
bottom to top, the maximum of each cell is at most the minimum of the
next cell. A primed rank may occur at most once in a row and an unprimed
rank at most once in a column. Let \(\Q(\lambda)\) be the set of such
tableaux. Let \(\Ptab(\lambda)\) be the subfamily in which every
entry of each diagonal cell \((i,i)\) is unprimed. Content counts occurrences of \(k\) and \(k'\) together
for each \(k\).
\end{definition}

\begin{definition}
For strict partitions \(\mu,\lambda\), let \(E(\mu,\lambda)\) be empty
unless \(\lambda\) extends \(\mu\) by at most one cell in each row, with
the number of rows fixed. An element of \(E(\mu,\lambda)\) is this
vertical strip together with one binary mark for each unextended row.
Its sign is
\[
 (-1)^{|\lambda/\mu|-\col(\lambda/\mu)},
\]
where \(\col(\lambda/\mu)\) counts the distinct shifted columns of the
added cells. Write $E_{\mu\lambda}=E(\mu,\lambda)$.
Read from right to left, a strip takes its larger shape $\lambda$
to its smaller shape $\mu$.
\end{definition}
\begin{claim}
Fix strict partitions $\mu,\lambda$ such that $\lambda$ extends
$\mu$ by at most one cell in each row without changing the number
of rows. The pairs in $E(\mu,\lambda)\times\Ptab(\lambda)$
correspond bijectively to tableaux of shape
$\lambda$ allowing a prime on the diagonal only on the largest
rank of an unextended row's diagonal cell. The map preserves content.
\end{claim}
\begin{proof}
To read the marks on a tableau in $\Ptab(\lambda)$, prime
the largest diagonal rank in every row marked \(1\). In an unextended
row this gives the option of a single prime, which must be the largest
rank in its cell. In an extended row all diagonal ranks remain unprimed.
Toggling in an unextended row is reversible. In the direction that
unprimes \(k'\), the cell immediately to its right cannot contain
\(k'\), by row uniqueness. Any entry below the diagonal cell is
at most \(k'\), so unpriming introduces no repeated \(k\) in the
column. In the direction that primes \(k\), every
entry to the right is at least \(k\), so no other \(k'\) occurs in
the row. The diagonal cell is topmost in its column. Any entry
below it is strictly less than \(k\) by column uniqueness and
therefore at most \(k'\). The decorated tableaux so
obtained are the family \(\Ptab(\lambda:\mu)\)
of Chiu and Marberg~\cite[Corollary 4.1]{CM}.
\end{proof}

\begin{definition}
Throughout this appendix keep the summand, each intermediate
bit and all individual choices in a product. A factor $2$ gives
a free bit, and $4$ gives two independent bits. Neither adds
an occurrence. Each local matching preserves the boundary data
and the number of occurrences.
\end{definition}

\subsection{The one-letter passage}

\begin{definition}
For $D=Q,P$ let $D(\mu//\nu;k)$ be the following family of
patterns, empty unless $\nu\subseteq\mu$. Put a placeholder
smaller than $k'$ in every old cell of $\nu$. Add a subset of
$\{k',k\}$ in each cell of $\mu$, requiring a nonempty subset
in each new cell. Check the order inequalities with the placeholders
present. Check row and column uniqueness only for the two new ranks,
and forbid $k'$ on the diagonal for $P$. Call the pattern of
added ranks a \emph{layer}. It is defined even when no tableau of
shape $\nu$ uses only earlier letters.
\end{definition}

\begin{definition}
Write $Q_i,P_i$ for the families of patterns at absolute value $i$,
indexed by new shape first and old shape second. Products join at
a common shape and retain every intermediate shape and choice.
Read a sequence of additions from right to left.
\end{definition}
\begin{claim}
Fix $D\in\{Q,P\}$ and an alphabet bound $k$. Sequences of
$D$-patterns, one for each $i=1,\ldots,k$, starting at the empty
shape and joining at common shapes, correspond bijectively to
$D$-tableaux with that bound, preserving every rank multiplicity.
\end{claim}
\begin{proof}
In an actual tableau the cells containing earlier letters form a
shifted subdiagram. Replacing the placeholders by any such older
tableau gives the same tests, since all its entries precede $k'$.
Thus a sequence of patterns starting at the empty shape recovers
the tableau uniquely.
\end{proof}

\begin{definition}
For fixed $\mu,\kappa,k$ we will compare the following two families,
with an extension strip on opposite sides of the layer.
\begin{equation}\label{eq:passage}
 \bigsqcup_\nu Q(\mu//\nu;k)\times E(\nu,\kappa)
 \quad\text{and}\quad
 \bigsqcup_\lambda E(\mu,\lambda)\times P(\lambda//\kappa;k).
\end{equation}
The shapes \(\mu,\kappa\) remain fixed throughout and will be called
the anchors.
\end{definition}
We first find the rank choices in each row from its own
endpoints and those of the row above.

\begin{definition}
Let \(r=\ell(\mu)\). For \(1\le i\le r\) let \(U_i,V_i\) be the
last columns of rows \(i\) of \(\mu,\kappa\), respectively, using
\(i-1\) for an absent row. Define the difference \(n_i\) and, for
\(i<r\), the gap \(h_i\) by
\[
 U_i=\mu_i+i-1,\qquad V_i=\kappa_i+i-1,\qquad
 n_i=U_i-V_i,\qquad h_i=V_i-U_{i+1}.
\]
Here \(\kappa_i=0\) for a missing part and \(h_i\) is used for \(i<r\).
\end{definition}
\begin{claim}
A nonempty side of \eqref{eq:passage} requires all $n_i\ge-1$
and $r-\ell(\kappa)\in\{0,1\}$.
\end{claim}
\begin{proof}
If \(\ell(\kappa)>r\) or some \(n_i<-1\), both families in
\eqref{eq:passage} are empty. Each newly added cell must contain at
least one rank of this layer. At most one row can be created by
one letter. If two rows were new, the first cell of the upper new row
would share a column with the second new cell in the lower new
row. A plain $k$ in the lower cell would force a second plain
$k$ above it in the same column. Hence the lower cell must be primed,
and the row rule permits a prime only in the first new cell.
\end{proof}
Assume these conditions from now on. For $r=0$ the empty records
match, so we work with $r>0$.

\begin{definition}
On the left, the old endpoint in row \(i\) is \(V_i-d_i\) and the new
one is \(U_i\), where \(d_i\) is the extension bit in \(\kappa/\nu\).
On the right the corresponding endpoints are \(V_i\) and \(U_i+e_i\),
where \(e_i\) is the bit in \(\lambda/\mu\). The widths, meaning the numbers of newly added cells, are
$n_i+d_i$ and $n_i+e_i$. On each side call the row occupied if
its width on that side is positive. Let $w_i$ be its occupancy
indicator. The gap from the old endpoint of row $i$ to the new
endpoint of row \(i+1\) is \(h_i-d_i\) on the left and \(h_i-e_{i+1}\)
on the right.
Call the last old cell of a row, if present, its \emph{old corner}.
Call each new cell mandatory.
\end{definition}

\begin{definition}
The three cases are $n_i=-1$, when the bit must be one,
$n_i=0$, when the bit determines occupancy, and $n_i>0$, when
the row grows for either value of the bit.
In the last case at least $n_i$ new cells in row $i$ each require
one occurrence. Define the reduced occurrence count on each
side by subtracting $\sum_{n_i>0}n_i$ from the occurrence count.
For the remaining choices use three small sets.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
 & Choices & Additional occurrences\\
\midrule
$\mathsf X$ & one required entry & $1$\\
$\mathsf O$ & omit or include an entry & $0,1$\\
$\mathsf B$ & two empty choices or one entry & $0,0,1$\\
\bottomrule
\end{tabular}
\end{center}
In the tables, $\varnothing$ means no choice and $\mathbf m$
denotes $m$ distinct blanks. A coefficient $m$ on a set $X$
means $\mathbf m\times X$ with the copy index retained. In particular,
$\mathsf O=1_{0,\ldots,0}\sqcup\mathsf X$ and
$\mathsf B=\mathbf2\sqcup\mathsf X$. A variable extension bit gives two choices when zero, for
its free mark, and $\mathsf X$ when one, for its additional mandatory rank.
At $n_i=-1$ the bit is fixed at one on both sides and merely offsets
the deficit against the anchors. It gives a single empty choice.
\end{definition}

\begin{claim}\label{cl:rowgap}
On the $P$ side suppose the old corner exists off the diagonal.
On the $Q$ side suppose only that it exists.
Let $g$ be the gap and $w,w'$ the lower and upper occupancy
indicators. After removing
one occurrence per mandatory cell, the remaining rank choices of
the lower row correspond to $F(g,w,w')$ below, preserving the
extra count. Use a positive gap for a top row with no row above.
When $\kappa_r=1$ or $0$, use the end rules in Section~\ref{sec:caps}
for the last row and its interaction with the preceding row.
\begin{equation}\label{eq:gap}
 F(g,w,w')=
 \begin{cases}
  \varnothing,&g<-1\text{ or }(g=-1\text{ and }ww'=0),\\
  1_{0,\ldots,0},&g=-1,\ w=w'=1,\\
  \left(\begin{smallmatrix}1_{0,\ldots,0}&\mathsf O\\ \mathsf B&2\mathsf O\end{smallmatrix}\right)_{w,w'},
     &g=0,\\
  \mathsf O^2,&g>0,\ w=0,\\
  \mathsf O\times\mathsf B,&g>0,\ w=1,
 \end{cases}
\end{equation}
The indices are $0,1$ in that order.
\end{claim}
\begin{proof}
An old corner can receive a prime if the cell above it is
outside the old shape and no mandatory cell of its row contains
a prime. An optional
plain rank can occupy that corner when there is no cell directly
above it in the final shape. If two mandatory cells share a column, the lower cell must
contain a prime and must be the first mandatory cell in its row.
Thus a gap less than $-1$ is impossible, since two shared columns
would require two primes in that row. If the first mandatory cell
contains a prime, the only possible extra rank is its plain
partner in that cell, provided that column is unshared. When the first
mandatory rank is plain, allowed extras can occur at the old corner.
At gap $-1$ the new upper endpoint is one column beyond
the old lower endpoint. Both rows must be occupied, since the
old upper endpoint is at most the old lower one and the new lower
endpoint is at least the new upper one. The two rows share a
mandatory column. Its lower cell must contain just the prime,
so every other mandatory entry there is plain and the old corner
receives neither rank. This gives the single choice at gap $-1$.

At gap zero with $w=0$, an old cell above the corner forbids
both ranks if $w'=0$. If $w'=1$, the cell above is new and the
corner may receive a prime. These are the entries $1,\mathsf O$.
At gap zero with
\((w,w')=(1,0)\), the cell above the old corner is old, and the
first mandatory cell admits a plain rank, a prime, or both. This
gives the entry \(\mathsf B\). In the \(2\mathsf O\) entry the first
mandatory rank can be primed with an optional plain partner, or plain
with an optional prime at the old corner. At \(g>0\) in an occupied
row, a prime in the first mandatory cell allows its plain partner
($\mathsf O$). Starting with a plain rank allows either or both
ranks at the old corner ($\mathsf O^2$). To read these choices
as $\mathsf O\times\mathsf B$, use $\mathsf O$ for the optional plain
rank. The first blank of $\mathsf B$ specifies a primed start.
The other blank and the occurrence specify a plain start without
or with a prime at the corner. In an empty row only the corner
choices $\mathsf O^2$ remain.
These rules also apply when removing a cell from $\kappa$
leaves an old diagonal corner on the $Q$ side, since $Q$
allows both ranks there.
\end{proof}

\begin{claim}
The gap tests ensure that the shifted row ends $V_i-d_i$ of
$\nu$ on the left and $U_i+e_i$ of $\lambda$ on the right
are weakly decreasing from bottom to top among the rows present.
On either side of \eqref{eq:passage} the strip contributes one
minus sign per adjacent pair of selected extension bits in the same column.
\end{claim}
\begin{proof}
The shifted-shape conditions are included in these gap rules. On the
left, if \(V_i=V_{i+1}\) and the lower bit is selected, then
\(h_i=-n_{i+1}\). For \(n_{i+1}>0\) the gap is infeasible. For
\(n_{i+1}=0\) the gap is \(-1\) and the upper row must be occupied,
forcing its bit to be selected. At \(n_{i+1}=-1\) the upper bit is
already fixed at one. On the right, if $U_i=U_{i+1}$ and the upper bit is selected, the
gap is $-n_i-1$. A positive $n_i$ is impossible, $n_i=0$ forces
the lower bit to be selected, and $n_i=-1$ already fixes it at one. The sign of the layer is negative on an edge when
both extension bits are selected and the two added cells share a
shifted column. The tie condition is \(h_i+n_{i+1}=0\) on the left
and \(h_i+n_i=0\) on the right. Within a tied block the selected cells
are consecutive, so the product of these signs is the strip sign.
\end{proof}

\subsection{Passing one row at a time}\label{sec:caps}
Only a row with $n_i=0$ can change its occupancy when its bit
changes. As we pass from the left side of \eqref{eq:passage}
to the right, we will allow the two neighbors of such a row to
see different bits.

\begin{definition}
Call a row negative, zero or positive according to the sign of
$n_i$. The state of a zero row is its bit. Every other row and
each exterior end have a single state. In the tables below use
$O,B,X$ for $\mathsf O,\mathsf B,\mathsf X$, respectively,
and $1$ for a blank, $0$ for no choices. Products retain all
choices. A plus denotes disjoint union and a minus reverses sign.

At each gap take the ranks of the lower row. On the left attach
the lower bit to the gap and on the right attach the upper bit.
For the attached bit use the following choice $p$.
\[
\begin{array}{c|cc}
&\text{bit zero}&\text{bit one}\\\hline
\text{negative row}&0&1\\
\text{zero or positive row}&2&X
\end{array}
\]
Use the state at a zero row and bit one at a negative row.
At a positive row try both values when attaching its bit.
At its other gap use bit zero and occupancy one.

At a gap $h$ let $s,t$ be the lower and upper differences.
In each reading let $d,e$ be its lower and upper bits and $u,v$
their occupancies. Use $p$ from $d$ in $L$ and from $e$ in $R$.
\[
L=(-1)^{de\ind{h+t=0}}p F(h-d,u,v),\qquad
R=(-1)^{de\ind{h+s=0}}p F(h-e,u,v).
\]
Index the tables by lower then upper state. To join consecutive
tables, choose the common state and retain both choices.

At the lower end take no ranks and attach the bottom bit only
on the right. At an ordinary upper end use the positive-gap
ranks and attach the last bit only on the left. Thus at the two
ends of a zero row the pairs $(L,R)$ are respectively
\[
((1,1),(2,X)),\qquad
\left(\binom{2O^2}{XOB},\binom{O^2}{OB}\right).
\]
At either ordinary end group the two alternatives of a positive
row's attached bit as $B$.
\end{definition}

\begin{claim}
At fixed anchors the joined left and right choices give the
respective families of \eqref{eq:passage}, with the stated
signs and reduced occurrence counts, using the following exceptions
at the upper end.
For $\kappa_r=1$ a zero row gives
$\left(\binom{2O^2}{0},\binom{O}{2O}\right)$
and a positive row gives $(2OB,2O)$.
For $\kappa_r=0$ the pair is $(B,1)$.
A gap $h\ge2$ can be split into an ordinary upper end for the
rows below it and a lower end for those above.
\end{claim}
\begin{proof}
Each bit is attached once. On the right the extra mandatory entry
of a selected positive row is its last plain entry, since there
is already a mandatory cell before it. At the other gap of a
positive row the bit can affect only the tie sign. A tie there
requires $h<0$, so selecting the attached bit would give a gap
below $-1$. Thus using bit zero for the positive row there is
valid. The remaining choices and signs follow from \eqref{eq:gap}
and the shape tests. At $h\ge2$ even a reduced gap is positive
and the lower ranks ignore the upper occupancy.

Suppose $\kappa_r=1$ and $n_r=0$. The last left bit is zero because the old
row must exist.
Both ranks are allowed at the old diagonal corner on the left.
On the right that corner can carry only a plain rank. If a new
cell follows it, we can put a prime in the new cell and optionally
add the plain rank there, or put the plain rank in the new cell
and optionally add it at the old corner. This gives the stated vectors.

Suppose $\kappa_r=1$ and $n_r>0$. Again the last left bit is zero. The top exterior
contribution on the left is \(2\mathsf O\times\mathsf B\), from the free
mark and the rank
choices. The right contribution is \(2\mathsf O\), since the old diagonal
prime is forbidden and the right bit is attached below. Thus the left side
has one extra $\mathsf B$ choice.

Suppose $\kappa_r=0$, so the layer creates the top row. There is no old corner
in that row. Its first cell on the left can contain a prime, a plain
rank, or both. On the right the first cell is plain. The exterior
contributions are \(\mathsf B\) and \(1_{0,\ldots,0}\), respectively, again giving one
extra $\mathsf B$ choice on the left. If $r>1$ and row $r-1$ of the old
shape on the side under consideration
ends on its diagonal,
feasibility forces its gap to the new row to be \(-1\). The first
mandatory rank there is prime, so the old diagonal corner receives
neither rank. This gives the same edge rule \eqref{eq:gap}.
\end{proof}

\begin{definition}
Label binary marks $0,1$ by $a,b$, respectively. Use the same
labels for the two blanks of $B$ and the two copies in $2O$.
When these alternatives distinguish a primed from a plain start,
$a$ means primed and $b$ means plain. In $O^2$ at an old corner
the first choice concerns the prime and the second the plain rank.
Use these conventions also at the two ends.
Define the passing choice $T$ to be $1$ at an exterior end or a negative row
and $B$ at a positive row. At a zero row put
\[
                       T=\begin{pmatrix}-2O&2O\\2B&-B\end{pmatrix}.
\]
The first index is the state used at the gap below the row and the second is
the state at the gap above it. Use order $0,1$ for both indices.
\end{definition}
\begin{remark}
To see why these choices arise, consider a zero row at the diagonal top
corner. When the state on the lower side of $T$ is one, the left reading is
impossible. The upper bits on the right offer $O$ and $2O$, so the second
row of $T$ pairs $2B$ copies of the first against $B$ copies of the second.
For lower bit zero, the first row uses one of the two copies in $2O$ to pair
with $O$ and leaves $2O^2$. At the bottom end these choices have to recover
$2$ and $X$. The two blank labels in $B$ do exactly that.
\end{remark}

\begin{claim}
For each gap there is a signed matching
\[
                        L T_{\rm upper}\sm T_{\rm lower}R
\]
at fixed lower and upper outside states and fixed occurrence count,
including at either end. In each product join at the common state and retain
it.
\end{claim}
\begin{proof}
Use the following three bijections.
\[
                     B\longleftrightarrow 2+X,\qquad
B\longleftrightarrow 1+O,\qquad 2O\longleftrightarrow B+X.
\]
Keep the labels in the first. In the second send $a$ to the single empty
choice and $b$ to omission in $O$. In the third keep the labels of the empty
choices, and send a present entry with bit $a$ to $B$, with bit $b$ to $X$.

For each pair of outside states, list the factors $2,O,B,X$
in each branch, taking the attached choice first, then the ranks
and then the passing choice. For each factor keep the minimum number of copies it has
among all branches on both sides. For repeated factors take their first
occurrences in that order. Carry the actual choices with them.
If the remaining branches agree, match like choices.

Use one outside bit per zero row. For $0,+$ only the zero row
supplies a bit. Both positive row choices are already included.
We omit settings where the readings agree, including $00,11$ at
$0,0$ for $h=0$. Either row order uses the same comparison up to interchange.
Both ordinary ends give the same comparisons after removal of
the common factors. The diagonal cases are the upper end with
$\kappa_r=1$ and $n_r=0$.
{\small
\[
\begin{array}{cccllc}
\toprule
\text{Types}&h&\text{Zero row bits}&\text{One reading}&\text{Other reading}&\text{Retain}\\
\midrule
0,0&0&01,10&2-B&-X&-X\\
0,0&1&01,10&2O-B&-X+2X&X\\
0,+&0&0&B&-2O+4O-X&B\\
0,+&0&1&X&4O-4O+X&X\\
0,+&1&0&B&-2O-X+2B+2X&B\\
0,+&1&1&X&2O+X-B-X&X\\
0,-&1&0&O&-1+B&O\\
0,-&1&1&-X&2-B&-X\\
+,-&1& &B&2O-X&B\\
\text{ordinary end},0&&0&1&-O+B&1\\
\text{ordinary end},0&&1&X&2O-B&X\\
\text{diagonal},0&&0&1&-1+2&1\\
\text{diagonal},0&&1&0&1-1&0\\
\bottomrule
\end{array}
\]}
Here $4O$ carries two free bits. Within each reading first pair opposite
identical branches. To pair a branch with one carrying an extra bit, take
value $a$ of the first extra bit, leaving value $b$. Use the three
bijections above on the remaining unmatched choices. In the fifth line this
pairs $-X$ with the $a$ copy of $2X$, then $-2O$ with the $a$ copy of $2B$
and the remaining $X$. This leaves the $b$ copy of $B$ as prescribed.

For example, with zero rows, $h=1$ and outside bits $01$, the first route
has the two branches $2O^2(2O)$ and $-2O^2B$, and the other route has
$-XO(2O)$ and $2XO(2O)$. Keeping $2O^2$ gives the second line. The table
follows by the same substitution for each bit. Indeed $h+s,h+t\ge0$ by the
anchor shapes, so $h=-1$ requires two positive rows and $h=0$ rules out a
negative row. At like nonzero types the two routes already carry identical
choices. This accounts for all possibilities.
\end{proof}

\begin{lemma}[One-letter passage]\label{lem:passage}
For any fixed \(\mu,\kappa\) and any letter \(k\), there is a
signed matching \(\phi_k\) between
the two families in \eqref{eq:passage}.
It preserves the total number of occurrences of \(k',k\) in the layer.
\end{lemma}
\begin{proof}
Split the gaps $h\ge2$ as above and treat each resulting group separately.
Include both ends as gaps. Form a family for each place between consecutive
gaps, using the left reading below that place, its passing choice, and the
right reading above it. Include the two exterior places, whose passing
choices are unique. Consecutive families have the signed matching just
proved. Compose from the top down at fixed anchors and restore the common
number of mandatory entries. Each family is finite. A pair on the same side
of a local matching makes the walk turn back.
\end{proof}

\begin{samepage}
\begin{remark}
Take $\mu=(5,4,2)$, $\kappa=(5,3,2)$. The row types are $0,+,0$, with gaps
$0,0$. From bottom to top call the four comparisons bottom, lower gap, upper
gap, top. On the left take $\nu=(4,3,1)$. The new entries from bottom to top
are a prime, a plain entry and a prime, with the middle free mark $a$. We
trace the passage through both gaps. In the table write $*$ for an entry, a
dot for omission and $a,b$ for distinct empty alternatives. For example
$2B(ba)$ uses copy $b$ with the empty choice $a$ of $B$. Within a gap put
the attached choice first. Read each line in the indicated direction,
replacing the old gap choice by the new one. The final column gives the
passing choice after the move. Its subscript specifies the two states of a
zero row.
{\small
\[
\begin{array}{@{}llcll@{}}
\toprule
& &\text{Before}&\text{After}&\text{Pass}\\\midrule
\text{Top}& L\to R&XOB(*{\cdot}a)&OO({\cdot}*)&2B_{10}(ba)\\
\text{Upper gap}&L\to R&4O(ab{\cdot})&2B(aa)&B(b)\\
\text{Lower gap}&L\to R&X(*)&-X(*)&-B_{11}(b)\\
\text{Bottom}&L\to L&1&1&2O_{01}(b{\cdot})\\
\text{Lower gap}&R\to R&-X(*)&4O(bb{\cdot})&2O_{01}(b*)\\
\text{Bottom}&L\to R&1&X(*)&1\\\bottomrule
\end{array}
\]}
The fourth move pairs the empty choice $b$ in $-B$ with omission in copy $b$
of $2O$. It changes the lower bit and reverses direction. The fifth moves
the entry from the gap to the passing choice and turns back again. The final
move sends the present entry with label $b$ to $X$. The right shape is
$\lambda=(6,4,2)$ with a plain entry, a prime and a plain entry from bottom
to top. The two free marks are $b,a$. There are three entries throughout,
including the common mandatory entry. The reverse walk reads the table
upwards.
\end{remark}
\end{samepage}

\begin{theorem}\label{th:tab}
For every strict partition $\mu$ there is a content-preserving
signed matching
\[
 \Q(\mu)\sm\bigsqcup_{\lambda:E(\mu,\lambda)\ne\varnothing}
 E(\mu,\lambda)\times\Ptab(\lambda).
\]
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:tab}]
For zero content only the empty shape has any tableau, and the
empty records correspond. Otherwise restrict to the finite alphabet
through the largest index $k$ of positive multiplicity.
Lemma~\ref{lem:passage} reads $Q_iE\sm EP_i$.
Let $\mathbf e$ be the column with one positive choice at the
empty shape and no choices elsewhere. The empty strip is the
only strip with empty outer shape, so $E\mathbf e=\mathbf e$.
Starting at $Q_1E$, move $E$ through the layers in increasing
order of $i$. At each application of $\phi_i$ keep the two boundary
shapes and every other layer fixed. This gives
\[
 Q_k\cdots Q_1\mathbf e
 =Q_k\cdots Q_1 E\mathbf e
 \sm E P_k\cdots P_1\mathbf e .
\]
At fixed content of total size $N$, any shape built from the
empty shape by layers alone has at most $N$ cells, since each
new cell receives at least one occurrence. Reading the products
from the right, an $E$ step removes cells. Hence all intermediate
shapes and choices range over finite sets. Each layer retains
its count, and the intermediate shapes
reconstruct the tableaux. Read the marks as diagonal primes.
\end{proof}

\begin{remark}
For fixed content $(m_k)$, count entries in excess of one per cell.
On the decorated side also count the added strip cells. The two
counts agree since
\[
 \sum_k m_k-|\lambda|+|\lambda/\mu|=\sum_k m_k-|\mu|.
\]
This gives the refinement of \cite[Theorem 1.1]{CM}.
\end{remark}

\subsection{Keeping both boundary shapes}

\begin{definition}
For strict partitions $\nu\subseteq\mu$ define $Q_{\mu//\nu}$
and $P_{\mu//\nu}$ by keeping the placeholders of $\nu$ throughout
the construction. Each old cell may receive any set of ranks,
including the empty set. Each new cell must receive a nonempty
set. Every placeholder precedes every rank and only the added
ranks count for content and uniqueness. Use the order and diagonal
conditions of the corresponding straight tableaux. An old cell
can receive a rank only at a removable corner, since otherwise
a placeholder follows it in its row or column. Choosing the occupied
old corners gives the double-slash convention
of \cite[(5.4)]{CM} at $\beta=1$. Set both families to be empty
if $\nu\not\subseteq\mu$.

Let $o(\nu/\kappa)$ count vertically adjacent pairs of cells of
the shifted skew diagram. Define $F_{\kappa\nu}$ to be empty unless
$\kappa\subseteq\nu$ with $\ell(\kappa)=\ell(\nu)$. Otherwise
an element assigns one bit to each nondiagonal cell of $\kappa$
and each vertically adjacent pair of cells of $\nu/\kappa$.
Its sign is $(-1)^{|\nu/\kappa|}$. These bits index the
$2^{|\kappa|-\ell(\nu)+o(\nu/\kappa)}$ copies.
In $2^{|\nu|} Q_{\mu//\nu}$ the copies are indexed by one bit
on each cell of $\nu$.
\end{definition}

\begin{theorem}\label{th:skew}
At fixed outer shape $\mu$, inner shape $\nu$ and content, there are
signed matchings
\begin{align}
 \bigsqcup_\eta Q_{\mu//\eta}\times E_{\eta\nu}
 &\sm\bigsqcup_\lambda E_{\mu\lambda}\times P_{\lambda//\nu},
 \label{eq:skewa}\\
 2^{|\nu|} Q_{\mu//\nu}
 &\sm\bigsqcup_{\kappa,\lambda}
 E_{\mu\lambda}\times P_{\lambda//\kappa}\times F_{\kappa\nu}.
 \label{eq:skewb}
\end{align}
The second is the integral form obtained by clearing $2^{|\nu|}$
in the skew expansion of Chiu and Marberg \cite[Theorem 5.3]{CM}.
\end{theorem}
\begin{proof}
Reading a filling by absolute values gives the
successive choices $Q_b\cdots Q_1$ and $P_b\cdots P_1$ when $b$
bounds the alphabet. In each intermediate shape keep the original
old cells, even those receiving no rank. The remaining occupied
cells are forced by the ranks already read. A later rank can be
added to an old cell precisely when it passes the corresponding
placeholder tests. Hence these products have no extra choices of
intermediate shapes. Apply Lemma~\ref{lem:passage} in increasing order of $i$,
at the two current boundary shapes, and take entry $(\mu,\nu)$.
This proves \eqref{eq:skewa}, including empty content.

We construct the cancellation for
\begin{equation}\label{eq:EF}
 (EF)_{\eta\nu}\sm 2^{|\nu|}\ind{\eta=\nu}.
\end{equation}
In a nonempty summand $\eta\subseteq\kappa\subseteq\nu$ all
lengths coincide. Call the bits on vertically adjacent pairs
in $\nu/\kappa$ the overlap bits and leave them in their columns.
We give each cell of $\eta$ a bit. Keep its nondiagonal bits
from $F$. For the diagonal cell of each unextended row use
the row bit from $E$. For an extended row use the bit from $F$
on its newly added cell, which is nondiagonal. This uses each
bit exactly once. The sign is
$(-1)^{|\nu/\eta|+\operatorname{col}(\kappa/\eta)}$.
For $\eta=\nu$ this gives the stated free bits.

Otherwise choose the leftmost column of $\nu/\eta$ and let $h$
count its cells in $\nu/\eta$. Fix the strip and overlap bits
outside that column and all bits on $\eta$. The cells of
$\nu/\kappa$ in the chosen column form
a top segment of length $l$, where $0\le l\le h$. All $h+1$
lengths are possible. Indeed each of the $h$ rows ends in $\eta$
immediately before that column, so none can extend again in the
strip. The weak order of the shifted row ends requires exactly a
bottom segment of extensions. This is the column decomposition of
\cite[Lemma 5.1]{CM}.

Read overlap bits from bottom to top. Only $l=h$ leaves the column
out of $\kappa/\eta$, reversing its sign relative to shorter segments.
Pair its all-zero word with $l=0$. Otherwise let $l$ be the position
of the last one, counting from one. Take the top $l$ cells and give
their $l-1$ pairs the bits preceding that one. For $l>0$ invert by appending
one and padding with zeros to length $h-1$. For $l=0$ restore
$h-1$ zeros. Return each diagonal bit to its row or new cell.
This proves
\eqref{eq:EF}.

For each $\kappa$ apply \eqref{eq:skewa} at $(\mu,\kappa)$,
keeping a choice of $F_{\kappa\nu}$ fixed. Take the union over
$\kappa$. On the left, for each $\eta$ the two factors
$E_{\eta\kappa}$ and $F_{\kappa\nu}$ now give $(EF)_{\eta\nu}$.
By \eqref{eq:EF} only $\eta=\nu$ survives, with one bit per
cell of $\nu$. The right side is already that of \eqref{eq:skewb}.
Only finitely many subshapes of $\nu$ and extensions of $\mu$
occur, and the content is fixed.
\end{proof}

\begin{remark}
For $\nu=\varnothing$ the only inner strip is empty and both
matchings give Theorem~\ref{th:tab}.
\end{remark}
\begin{remark}
For $\eta=(3,2,1)$ and $\nu=(4,3,2)$ the three new cells lie in
column four. For $l=3$ the words $00,10,01,11$ pair respectively
with $(0,\emptyset),(1,\emptyset),(2,0),(2,1)$. All six common
bits stay fixed. The power of two on the left of \eqref{eq:skewb}
is part of the statement. Individual coefficients in the unscaled
formula can be fractional.
\end{remark}

\section{Ranks and residues of partitions}\label{app:pt}

\begin{definition}
Fix integers \(M,r\) with \(0<r<M/2\). Write \(\lambda'\) for the
conjugate of a partition \(\lambda\) and \(|\lambda|\) for its weight.
At each diagonal cell $(i,i)$ the successive rank is $\lambda_i-\lambda'_i$.
We define $\Srank_n$ by requiring all ranks of a partition of $n$
to lie in $[2-r,M-r-2]$. For $\Tres_n$ we instead exclude every
part congruent to $0,r$ or $-r$ modulo $M$.
\end{definition}

We use the Durfee rectangle of the Jacobi triple product
\cite{Sudler} to give two readings of one signed set for the
Andrews--Bressoud theorem \cite{Andrews,Bressoud,BCPS}.
\begin{definition}
Put
\[
 E(k)=M k(k-1)/2+rk,\qquad
 \A_n=\{(k,\lambda): k\in\ZZ,\ |\lambda|+E(k)=n\}.
\]
Call $k$ the charge of $(k,\lambda)$ and give this record sign
$(-1)^k$.
\end{definition}
\begin{remark}
We use two cancellations on $\A_n$. Their survivors have charge
zero and are indexed respectively by $\Srank_n$ and $\Tres_n$.
\end{remark}

\sect{Two rows}
\begin{definition}
Draw the longest row on top and align the rows on the left.
For $h\in\ZZ$ put $q=p-h$ and take the largest integer
$p\ge\max(0,h)$ subject to $q\le\lambda_p$ if $p>0$.
Missing parts are zero. The rectangle of height $p$ and width
$q$ may have a zero dimension.
Read $\rows_h(\lambda)=(A,B)$ by
\[
 A_i=\lambda_{p+1-i}-q+i-1\quad(i\in[p]),\qquad
 B_j=\lambda'_{q+1-j}-p+j-1\quad(j\in[q]).
\]
Write $\|A\|$ for the sum of the entries of $A$.
\end{definition}
\begin{claim}
For fixed $h$, $\rows_h$ is a bijection from partitions to pairs
of strictly increasing rows of nonnegative integers with lengths
$p,q$ satisfying $p-q=h$. Moreover,
\begin{equation}\label{eq:size}
 \|A\|+\|B\|=|\lambda|-pq+\binom p2+\binom q2
     =|\lambda|+\tfrac12(h^2-p-q).
\end{equation}
\end{claim}
\begin{proof}
The dimensions exist since the smallest admissible height works
and sufficiently large heights fail. Maximality gives
$\lambda_{p+1}\le q$. Subtract $0,1,\ldots,p-1$ from $A$ and $0,1,\ldots,q-1$
from $B$ term by term. Reverse each list. The first gives the row
lengths to the right of the rectangle and the second gives the
column lengths below it. The part below has width at most $q$, ensuring
maximality. Summing the entries and using $p-q=h$ gives \eqref{eq:size}.
\end{proof}

\subsection{The rank reflection}
\begin{definition}
Let $c=r-2$, $d=M-r-2$ and $(A,B)=\rows_{2k}(\lambda)$.
Find the first index $i$ with $A_i+c<B_i$ or $B_i+d<A_i$,
using infinity for a missing entry in these tests. Stop when
both rows end. For the second failure interchange $(A,c)$
and $(B,d)$ and negate $k$.

For a failure define the rank reflection $\alpha$ as follows.
Plot $U=A+c$ and $B$ as two rows on the integer line. Exchange
all points strictly to the right of $u=U_i$ between the rows.
Undo the shift. For the second failure now exchange the rows
back. In the original row order take half the new length
difference as charge and reconstruct the partition by the two-row inverse.
\end{definition}
\begin{lemma}\label{lem:rank}
The rank reflection $\alpha$ is a sign-reversing partial involution on $\A_n$ with
survivors $(0,\lambda)$ for $\lambda\in\Srank_n$.
\end{lemma}
\begin{proof}
The two failures are incompatible since $c+d=M-4\ge-1$.
In the chosen order exactly $i$ points of $U$ and $i-1$ of
$B$ lie at or before $u$. Indeed $B_i>u$ and, if $i>1$,
$B_{i-1}\le U_{i-1}<u$. The cut thus preserves the two
prefixes. All moved points exceed $u\ge c$, so subtracting
$c$ in the first row is legal and even when $c=-1$ no negative
point enters the second row. The earlier tests are unchanged and
the second row still has just $i-1$ points through $u$.
Thus the same cut restores both rows.

In the chosen order the lengths change from $p,q$ to $q+1,p-1$,
so the charge changes from $k$ to $1-k$. Thus an original charge
$k_0$ becomes $1-k_0$ for the first failure and $-(1+k_0)$ for
the second. Both reverse sign. Still in the chosen order, put
$e=p-q-1=2k-1$. The $p-i$ points moving from the first row
to the second each gain $c$, and the $q-i+1$ moving back each
lose $c$. The row sums therefore gain $ce$ in total.

The rectangle gains $e$ cells. Indeed, after transposing the new
rectangle we have removed a row of $q$ cells and added a column
of $p-1$ cells. The two staircases subtracted from the row sums
lose a step of length $p-1$ and gain one of length $q$, giving
another $e$ cells to the partition. By \eqref{eq:size} its total gain is
$(c+2)e=re$. The term $Mk(k-1)/2$ in $E(k)$ stays fixed and
$rk$ loses $re$. For the other failure the same count applies
with $M-r$ and $-k$, since this substitution preserves $E(k)$.

Without a failure the rows have equal lengths and give the
Frobenius arms and legs in reverse order, with differences
in $[-c,d]$.
\end{proof}

\subsection{The residue toggle}
\begin{definition}
Given $(k,\lambda)\in\A_n$, proceed as follows.
Remove the multiples of $M$ from $\lambda$, leaving $\mu$.
Divide the removed parts by $M$ to obtain $\nu$.
For $(U,V)=\rows_k(\nu)$ mark the distinct sizes
\[
 D=\{Mu+r:u\in U\}\cup\{M(v+1)-r:v\in V\}.
\]
Call a size eligible if it occurs in $\mu$ or $D$ and is congruent
to $r$ or $-r$ modulo $M$. Let $\beta$ move the least eligible
size from $D$ to $\mu$ if marked and move one copy from $\mu$
to $D$ otherwise. Decode the two residues to recover $U,V$,
set $k$ equal to their length difference, invert $\rows_k$
and restore the multiples of $M$.
\end{definition}
\begin{lemma}
The residue toggle $\beta$ is a sign-reversing partial involution
on $\A_n$ with survivors $(0,\lambda)$ for $\lambda\in\Tres_n$.
\end{lemma}
\begin{proof}
The two residues recover the rows from any such set, their length
difference recovers $k$ and the two-row inverse recovers $\nu$.
With lengths $p,q$, \eqref{eq:size} gives
\[
 \sum_{z\in D}z=M(\|U\|+\|V\|+q)+rk=M|\nu|+E(k).
\]
Thus $(\mu,D)$ has weight $n$ and sign $(-1)^{|D|}$ since
$p+q\equiv k\pmod 2$. Ordinary and marked copies are independent.

The combined multiplicities are unchanged, so
the same size is selected again. This reverses the sign and
preserves the weight.
Only pairs with no eligible size survive. Then $D=\varnothing$,
$k=0$ and $\nu=\varnothing$, giving precisely $(0,\lambda)$ for
$\lambda\in\Tres_n$.
\end{proof}

\subsection{The bijection between the partition families}\label{sec:walk}
\begin{theorem}\label{th:part}
For every \(n\ge0\) there are mutually inverse maps
\(\phi:\Srank_n\to\Tres_n\) and
\(\phi^*:\Tres_n\to\Srank_n\).
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:part}]
Put $X=\{(0,\lambda):\lambda\in\Srank_n\}$ and
$Y=\{(0,\lambda):\lambda\in\Tres_n\}$. Starting in $X$, stop
on reaching $Y$ (possibly at once). Otherwise take both steps
\[
 \A_n^+\setminus Y\xrightarrow{\ \beta\ }\A_n^-
 \xrightarrow{\ \alpha\ }\A_n^+\setminus X
\]
and test again for membership in $Y$. Since $E(k)\to\infty$ as
$|k|\to\infty$, the archive is finite. Garsia--Milne cancellation
against the identity on $\A_n^+$~\cite{GM} gives the bijection
$\phi$ after dropping the zero charges. For $\phi^*$ start in $Y$
and reverse the arrows until reaching $X$.
\end{proof}

\begin{remark}
For \(M=7,r=2\) the allowed ranks lie in \([0,3]\).
The partition \((4,4,2,2)\) has both ranks zero. Its path is shown
below, with \(1^j\) denoting \(j\) copies of one.
\[
\begin{array}{@{}crlc@{}}
\toprule
\text{Move into record} & k & \lambda & E(k)\\
\midrule
  - &0 &(4,4,2,2)&0\\
  \beta &1 &(4,4,2)&2\\
  \alpha &0 &(5,3,1^4)&0\\
  \beta &-1 &(3,1^4)&5\\
  \alpha &0 &(10,2)&0\\
  \beta &1 &(10)&2\\
  \alpha &0 &(1^{12})&0\\
\bottomrule
\end{array}
\]
For the first reflection the rows are \((1,4,5)\) and \((0)\).
The missing second entry of the latter gives $A_i+c<B_i$
at \(i=2\), yielding \((1,4)\) and \((0,5)\). At the last record no
part has residue \(0,2,5\) modulo \(7\).
\end{remark}

\section{Sibling classes and leaves in connected graphs}\label{app:p26}

\begin{definition}
All graphs are finite, simple, connected and unlabeled. Vertices are
siblings if they have equal closed neighborhoods, where the closed
neighborhood of $v$ consists of $v$ and its neighbors. Call a vertex
of degree one a leaf. Write \(s(G)\) for
one less than the size of the largest sibling class, and \(t(G)\) for the largest
number of degree-one neighbors at any vertex. Let \(R(G)\) be the result
of the following iteration on graphs of order at least three.
In each round delete all current leaves simultaneously and then
contract each sibling class to a vertex. If deletion leaves a
single edge, the contraction identifies its endpoints in that
same round. Repeat until the graph no longer changes. For the two smaller starting graphs set
\(R(K_1)=K_1\) and \(R(K_2)=K_2\).
When a graph of order at least three is reduced one deletion at
a time, always reduce an intermediate $K_2$ to one vertex.
\end{definition}

This gives a bijective proof of the refined symmetry in
\cite[Theorem~3]{FGR}. We first impose upper bounds on $s(G)$ and
$t(G)$. To exchange the bounds we mark vertices with too many leaf
neighbors, delete a prescribed number of those leaves, and then
contract sibling classes. Several marked vertices
may contract to the same vertex. We must therefore keep multiplicities
and make every cancellation independent of the names of vertices.
To pass from bounds to exact values we use two bits, one for each
bound.

\sect{A cancellation on levels}
The following operation on multisets is related to the use
of closure operators on chains~\cite{Kozlov,Lehmann}.
\begin{definition}
On a finite set of sites define a level to be a nonempty multiset of sites.
Give a list of $k$ levels sign $(-1)^k$. Fix a nonempty set $T$ of sites.
Take the longest prefix missing a site of $T$. Let $U$ contain
one copy of each missing site. If the prefix is the whole list,
append $U$. If the next level equals $U$, merge it with its
successor or delete it if last. Otherwise split $U$ off that
level and place it immediately before the remainder.
\end{definition}
\begin{claim}
This move reverses sign and undoes itself for fixed $T$. It changes the
total multiplicity of a site only by exchanging zero and one at some sites
of $T$.
\end{claim}
\begin{proof}
The selected prefix remains the longest one missing a site of $T$. Thus the
same $U$ is selected on the return. Splitting and merging are inverse, as
are appending and deleting. Only the latter pair changes multiplicities, and
every affected site is absent from the prefix.
\end{proof}

\sect{Bounded graphs}
\begin{definition}
Fix the number $n\ge3$ of vertices, a reduction $R_0$ and
nonnegative integer bounds $s,t$. Put $a=s+2$,
$b=t+2$. Begin with $G$ satisfying $R(G)=R_0$ and $s(G)\le s$.
A bad vertex has at least $b-1$
leaf neighbors. Choose $k\ge0$ disjoint nonempty subsets of the bad vertices in
a specified order. Call these subsets levels and their members
marked vertices. The sign is $(-1)^k$. Two choices agree if a
graph isomorphism carries each level of the first onto the
corresponding level of the second.
\end{definition}
\begin{claim}
The marked family admits a cancellation $\beta$ leaving precisely
unmarked graphs satisfying $t(G)\le t$.
\end{claim}
\begin{proof}
Take $T$ to be all bad vertices whenever there are any.
Since each is marked at most once, the rule appends the unused
bad vertices or deletes the last level when all are used.
With no bad vertices only the unmarked graph remains.
\end{proof}

\begin{claim}
Starting at order at least three, deleting leaves or single
members of nonsingleton sibling classes one at a time gives
the same terminal isomorphism type $R(G)$ in every order.
\end{claim}
\begin{proof}
Two
leaf deletions commute except on an edge, where either choice agrees.
Two sibling deletions commute unless the class has size two and both
members were chosen, when the results are isomorphic. In a connected
graph of order at least three neither a leaf nor its neighbor has a
sibling, so a mixed pair commutes. Thus any two first moves lead
to isomorphic graphs or admit a common next graph. Induction on
the order now gives the same terminal graph up to isomorphism.
Simultaneous leaf removal followed by sibling contraction can be
performed by these steps. Contraction leaves a graph with distinct
closed neighborhoods since every old neighborhood is a union of
classes. Thus a round cannot end at $K_2$, whose two vertices
are siblings. For our starting orders this gives the stated reduction.
\end{proof}

\sect{Compression and its inverse}
\begin{lemma}\label{lem:compress}
The marked graphs above correspond bijectively, preserving sign,
to the following records. Take a connected graph $D$ with distinct
closed neighborhoods, positive integer weights $w_v$, and an
ordered list of nonempty multisets of its vertices. Let $m_v$
count occurrences of $v$ across the levels and put $r_v=w_v-bm_v$.
These count marked and unmarked members of the class, respectively. Require
\[
 R(D)=R_0,\qquad \sum_v w_v=n,\qquad 0\le r_v<a .
\]
Use the intermediate reduction convention. Identify records by graph
isomorphisms preserving each weight and the multiset at each level.
The sign is $(-1)^k$ for $k$ levels.
\end{lemma}
\begin{proof}
Delete $b-1$ leaf neighbors of each marked vertex. Any choices
give isomorphic graphs because leaves at a common center can be
permuted freely. Then contract
equal closed neighborhoods to a graph $D$. Retain the levels
as multisets of sites. Give each class $v$ weight $w_v=r_v+bm_v$.
The graph $D$ is connected and has distinct closed neighborhoods.
The deleted leaves account for $(b-1)\sum_v m_v$ vertices.
Hence the weights sum to $n$, and the deletion argument above
gives $R(D)=R(G)$.
Only marked centers changed their neighborhoods among the surviving
vertices, so the unmarked members of a class were already siblings.
This proves the bound.

Conversely replace $v$ by a clique of $r_v+m_v$ vertices and join
adjacent cliques completely. Assign the marks and give each marked
vertex $b-1$ new leaves. The choices of representatives are
immaterial. Each marked center has a neighbor in the expanded
graph before the leaves are attached, unless that graph consists
of this center alone. In that case the center receives $n-1\ge2$
leaves. In either case the center has degree at least two, so
neither it nor any of its new leaves has a sibling.
Two unmarked clique members are siblings exactly when they belong
to the same clique, since $D$ has distinct closed neighborhoods.
This recovers the bound and inverts compression, including when the
center had further leaf neighbors. Any permutation of the representatives within a clique extends
to an isomorphism of the corresponding expansions by matching the
attached leaves. Thus both operations respect the stated equivalence.
\end{proof}

\sect{Cancellation on the records}
\begin{definition}
Define $\mathcal A_{s,t}$ by retaining $D,w$ and an ordered
partition into nonempty levels of the sites in the second range below.
Each site must meet one of the two tests.
\[
 1\le w_v<\min(a,b)\ \text{at unmarked sites},\qquad
 \max(a,b)\le w_v<a+b\ \text{at marked sites}.
\]
Keep the sign $(-1)^k$ for $k$ levels.
\end{definition}
\begin{claim}
A cancellation $\beta'$ on the compressed records leaves
precisely $\mathcal A_{s,t}$.
\end{claim}
\begin{proof}
Fix $D,w$. Apply the cancellation on levels with
\[
 T=\{v:m_v\ge2\}\ \cup\ \{v:b\le w_v<a\}
\]
whenever $T$ is nonempty. The set of repeated sites is invariant since a
change of multiplicity can only exchange zero and one. Consequently $T$ is
invariant. Each site that changes multiplicity belongs to the second set,
exactly where both choices are legal. The rule commutes with isomorphisms
since it uses only the weights and levels.

When $T$ is empty, each site occurs at most once. An unused site has $w_v<a$
and cannot lie in $[b,a)$, so $w_v<\min(a,b)$. A used site has $b\le
w_v<a+b$ and cannot lie in $[b,a)$, so $w_v\ge\max(a,b)$. Conversely, the
two ranges in the definition of $\mathcal A_{s,t}$ exclude
$b\le w_v<a$, and its levels have no repetitions.
\end{proof}

\begin{remark}
A repeated site can also satisfy $b\le w_v<a$.
For $a=6,b=2$ take a three-site
path $x,y,z$ with weights $4,2,1$ and levels $\{x,x\},\{y\}$.
Then $T=\{x,y\}$. Delete the last level. On return $x$ is
still repeated and $y$ is the only missing site of $T$.
\end{remark}
\sect{From bounds to exact values}
\begin{definition}
Fix $n\ge3$, a reduction $R_0$ and distinct nonnegative
integers $s,t$. On side zero use targets $(S,T)=(s,t)$ and
on side one use $(S,T)=(t,s)$. Choose bits $i,j$ and take a
marked graph with bounds
\[
                       S-i,\qquad T-j .
\]
Omit choices with a negative bound. Use the following two moves.

\begin{enumerate}
\item \emph{On the graph.} If any vertex has at least $T-j+1$
leaf neighbors, apply $\beta$. Otherwise toggle $i$ if $s(G)<S$
or $j$ if $t(G)<T$.
When both inequalities hold, toggle only the bit for the larger
target. If neither holds, there is no graph move.

\item \emph{On the compressed record.} Compress the marked graph
by Lemma~\ref{lem:compress} with the current bounds. Apply
$\beta'$ if possible. Otherwise keep the record unchanged,
exchange sides and interchange $i,j$. In either case expand
with the resulting bounds.
\end{enumerate}
Keep all data not mentioned in a move.
\end{definition}

\begin{theorem}\label{th:graph}
On all finite connected unlabeled graphs there is an explicit
involution $\Phi$ preserving the order and $R(G)$ such that
\[
   (s(\Phi G),t(\Phi G))=(t(G),s(G)).
\]
\end{theorem}
\begin{proof}
Fix every graph with $s(G)=t(G)$, including $K_1$ and $K_2$.
Otherwise start with the unmarked graph on side zero, taking
$(s,t)=(s(G),t(G))$ and $i=j=0$. Alternate the compressed
move and the graph move until there is no graph move.
Define $\Phi(G)$ to be the graph at that endpoint.

Each move undoes itself. When there is no bad vertex there are
no levels. A strict inequality permits either value of the
corresponding bit without violating the sibling bound or
creating a bad vertex. The choice of bit uses $S,T$ before
subtracting the bits, so it is the same on return.
The compressed move can exchange sides because the two weight
ranges defining $\mathcal A_{S-i,T-j}$ are symmetric in the
bounds. Both moves preserve order and reduction and respect
graph isomorphisms.

The sum of the side number, $i+j$ and the number of levels
changes parity at each move. A graph has no graph move exactly
when it is unmarked, both bits are zero and its statistics are
the targets. The starting graph is such an endpoint. At fixed
order the marked families are finite, so the alternating path
ends at another endpoint. It begins and ends with a compressed
move and hence has odd length. The two endpoints therefore lie
on opposite sides. Starting again at the final graph exchanges
the names of the sides and the initial targets. This leaves
$(S,T)$ at each graph unchanged, so the same two moves retrace
the path. Hence $\Phi$ is an involution.
\end{proof}

\begin{claim}\label{cl:graphbounds}
For fixed order and reduction let $X_{s,t}$ consist of the
graphs satisfying $s(G)\le s$ and $t(G)\le t$. For nonnegative
integers $s,t$
there are bijections $f_{s,t}:X_{s,t}\to X_{t,s}$ with
$f_{t,s}=f_{s,t}^{-1}$.
\end{claim}
\begin{proof}
For equal bounds or order at most two use the identity.
Otherwise omit the bits and stop whenever there is no bad
vertex. The endpoints are now precisely the unmarked graphs
satisfying both bounds. The same parity argument uses only
the side number and the number of levels.
\end{proof}

\begin{remark}
At order three the triangle $K_3$ has $(s,t)=(2,0)$, and the
three-vertex path has $(s,t)=(0,2)$. Both reduce to a single
vertex. For bounds $(2,0)$ we have $(a,b)=(4,2)$.
Compression of the unmarked triangle gives a single site of weight
three, which is optional. Append this site as one level. Expansion
now has one unmarked and one marked clique member, with one
attached leaf. The result is a three-vertex path whose center
is marked. The other cancellation removes this mark and returns
the unmarked path. Compressing again gives the path with three
sites of weight one. These survive $\beta'$, so the compressed move exchanges sides
and returns the path in the opposite reading.

Starting from the star $K_{1,3}$, record just the stages with
no bad vertex. The last column shows the bits before the graph
move. Here $e$ is an edge of $K_4$ and $P_4$ is the four-vertex path.
\[
\begin{array}{c|c|c|c|c}
\text{Compressed moves so far}&G&(s(G),t(G))&(S,T)&(i,j)\\\hline
0 &K_{1,3}&(0,3)&(0,3)&(0,0)\\
2 &K_4\setminus e&(1,0)&(3,0)&(0,0)\\
8 &P_4&(0,1)&(0,3)&(0,1)\\
12&K_4&(3,0)&(3,0)&(0,0)
\end{array}
\]
At the second line toggle $i$ to one. The next exchange of
sides interchanges the bits. At the third line toggle $j$
back to zero. The last line gives $\Phi(K_{1,3})=K_4$.
\end{remark}

\section{Transposition of parallelogram polyominoes}\label{app:p5}

\begin{definition}
A parallelogram polyomino of box $m\times n$, for $m,n\ge1$, is
the region between two north-east lattice paths from $(0,0)$ to
$(m,n)$ having only their endpoints in common. Its area counts unit
cells.
\end{definition}
For related maps
using reduced polyominoes and two-car parking functions see
\cite[Proposition~1.40, Theorems~6.6 and~6.11]{DIV}.

We encode the polyomino by a plane tree, then encode the tree by
heights and bits. The bits determine the two dimensions. To transpose
the box we will keep the heights and interchange the multiplicities
of the two bits.

\begin{definition}
Call the two boundary paths the upper path and the lower path. For $1\le x\le m$ let $u_x$ be the number of north steps before
the $x$th east step of the upper path. For $1\le y\le n$ let $l_y$
be the number of east steps before the $y$th north step of the lower
path. Both lists are weakly increasing, all their entries
are positive, and $u_m=n$, $l_n=m$.
\end{definition}
\begin{claim}
For $1\le x<m$ strict separation at $x$ is equivalent to
\[
 u_x>\#\{y:l_y\le x\},\qquad\text{equivalently}\quad l_{u_x}>x.
\]
For $1\le x\le m$ and $1\le y\le n$ the cell $(x,y)$ lies
inside exactly when $y\le u_x$ and $x\le l_y$.
\end{claim}
\begin{proof}
At an interior abscissa $x$, $u_x$ is the lowest upper height
and the count is the highest lower height. The equivalence
follows since $l$ is weakly increasing. Column $x$ ends at
height $u_x$ and row $y$ ends at abscissa $l_y$, giving the cell test.
\end{proof}

\sect{The tree}
\begin{definition}
We construct a rooted tree with ordered children. Its vertices
are the east vertices $E_1,\ldots,E_m$ and the north vertices
$N_1,\ldots,N_n$. Root the tree at $E_1$. Set $u_0=0,l_0=1$. In breadth-first order
give $E_x$ exactly $u_x-u_{x-1}$ children
and $N_y$ exactly $l_y-l_{y-1}$ children. Attach the next unused
vertices of the other kind in increasing order.
\end{definition}
\begin{claim}
This is a bijection to plane trees with $m$ vertices of even
depth and $n$ of odd depth.
\end{claim}
\begin{proof}
The first $x$ east vertices together
produce $u_x$ north vertices. These produce east vertices through
$l_{u_x}$, so the construction cannot stop early.
Conversely in any plane tree with at least one edge, give even depths
type $E$, odd depths type $N$ and number each type in breadth-first
order. The parent of $E_{x+1}$ must have been produced by the first
$x$ east vertices. Hence $l_{u_x}>x$ and the two cumulative child
counts recover $u$ and $l$ after adding one to the second count
for the root. Thus we recover valid boundary paths. This proves bijectivity.
\end{proof}

\sect{Both statistics}
\begin{definition}
Starting with one east step, the bounce path alternates from the
current abscissa $x$ to height $u_x$ and then to abscissa $l_{u_x}$,
stopping at the endpoint. Define bounce as the sum of the run
lengths after the initial east step with weights $1,1,2,2,\ldots$.
Visit each vertex before its children, taking their subtrees from
left to right. In this preorder write depth minus one at every
nonroot vertex. Omit the initial zero and put $N=m+n-2$.
Divide each remaining code $z_i$ by two to get height $h_i$ and bit $b_i$,
\[
 z_i=2h_i+b_i,\qquad 0\le i<N,\quad h_i\in\ZZ_{\ge0},\quad b_i\in\{0,1\}.
\]
Put $c=m+n-1$.
\end{definition}
\begin{claim}
There are $m-1$ ones and $n-1$ zeros among the bits. Moreover,
\begin{equation}\label{eq:tree}
 \op{bounce}=c+\sum_i h_i,\qquad
 \area=c+\#\{i<j:z_i=z_j+1\}.
\end{equation}
\end{claim}
\begin{proof}
An east vertex other than the root has even depth and contributes
a one. A north vertex has odd depth and contributes a zero, one of
which we removed. Thus there are $m-1$ ones and $n-1$ zeros.
The successive cumulative child counts $u_x,l_{u_x}$ give the
generation sizes by differences. Thus the bounce runs after the
first step count the successive nonroot generations. A vertex
at depth $d>0$ contributes $\lceil d/2\rceil$.
For area, the condition $y\le u_x$ means the parent of $N_y$ is at
or before $E_x$ in east order. Similarly $x\le l_y$ means the parent
of $E_x$ is at or before $N_y$ in north order, with the second
condition automatic for the root. The depths must therefore differ
by exactly one, since they have opposite parity and neither can
exceed the other by more than one. For each deeper vertex, its
partners are precisely its parent and the later vertices at the
parent's depth. Each edge contributes one. Each extra partner gives
a pair in preorder with the deeper vertex first. Indeed, at fixed
depth the breadth-first and preorder lists agree, and preorder visits
the entire subtree of a parent before the next vertex at that depth.
Conversely, a later vertex one level shallower must follow the parent
at that depth. The removed zero contributes none.
\end{proof}

\sect{Ranks and contact conditions}
\begin{claim}
For $N>0$ the heights $h_i$ of a tree code start at zero,
stay nonnegative and rise by at most one. Each rise $h_{i+1}=h_i+1$
requires $(b_i,b_{i+1})=(1,0)$, ruling out consecutive rises.
These conditions suffice. For a fixed box also impose the bit counts.
\end{claim}
\begin{proof}
With the initial zero restored the codes are exactly the
nonnegative sequences starting at zero with rises at most one.
The parent of each new vertex is the most recent vertex one level
shallower, including the root. Substitute $z_i=2h_i+b_i$.
\end{proof}

\begin{definition}
For distinct sites on the real line with threshold $N>0$,
call a pair an \emph{attack} at distance less than $N$ and a
\emph{contact} at distance $N$. Read in increasing coordinate order.
The comparison bit of a pair is one if its first bit exceeds its
second and zero otherwise. An attack with comparison bit one
is an \emph{attack inversion}.

For fixed tree heights and $N>0$ place bit $b_i$ at rank
$r_i=Nh_i+(i-h_i)$.
\end{definition}
\begin{claim}
The contacts are exactly the required unit rises and
$\area-c$ counts the attacks with comparison bit one.
\end{claim}
\begin{proof}
The numbers $x_i=i-h_i$ are weakly increasing in $[0,N-1]$.
At a fixed height the ranks are strictly increasing, and two
different heights occupy disjoint rank intervals. A contact occurs
precisely at a rise of height one in consecutive positions. Indeed
it requires the same $x_i$ and consecutive heights, hence consecutive
indices. Its comparison bit must be true.

At equal heights an inversion of bits in rank order is a pair of
codes $2h+1,2h$ in preorder. At consecutive heights an attack occurs
exactly when the higher site comes first in preorder. Indeed,
if $h_i=h_j+1$, the rank difference $r_i-r_j=N+i-j-1$ is less
than $N$ exactly when $i<j$. An inversion
then gives $2h+2,2h+1$ in preorder. No other pair can contribute.
Thus $\area-c$ is exactly the number of attacks whose comparison
bit is true.
\end{proof}

\sect{Interchanging the two counts}
\begin{lemma}\label{lem:bits}
For any finite set of sites with threshold $N>0$, there is a
bijection $\gamma$ on binary fillings interchanging the two
multiplicities and preserving the number of attack inversions
and the comparison bit at each contact.
\end{lemma}
\begin{proof}
Order the sites by increasing coordinate. Fix two multiplicities
$r,s$ with sum the number of sites.
Take ordinary letters $c_0,a,b$ and a barred letter $\bar d$ and use all fillings
with $r$ copies of $a$ and $s$ other letters in the orders
\[
 L:\quad c_0<\bar d<a<b,\qquad
 R:\quad c_0<a<\bar d<b .
\]
We first switch the order of $a$ and $\bar d$. Outside these
two letters keep all entries fixed. In attacks and contacts
count a tie as an inversion exactly for two copies of $\bar d$.

Let $T$ consist of the sites holding either letter, with coordinates
$t_1<\cdots<t_m$. Within $T$ let $d^+(i)$ and $d^-(i)$ count the
later and earlier sites attacking $i$, respectively.
In the order $a<\bar d$ an attack within $T$ is inverted exactly
when the earlier letter is barred. In the other order the later
letter decides. Thus to switch from $a<\bar d$ to $\bar d<a$
we seek a permutation $\pi$ with $d^+(i)=d^-(\pi(i))$.

Sweep the
intervals $[t_i,t_i+N)$ from left to right, starting with an
empty stack. At a lone left endpoint push its index $j$. At a
lone right endpoint of $i$ pop the top index $j$ and put
$\pi(i)=j$. When the right endpoint of $i$ coincides with the
left endpoint of $j$, put $\pi(i)=j$ immediately and leave the
stack unchanged.

Between events the stack height is the number of intervals
covering the current point. Every pop is therefore possible,
and the stack ends empty. Each left endpoint supplies one target
and each right endpoint one source, so $\pi$ is a permutation.
Once the sites are ordered, merging the two sorted endpoint lists
takes linear time.

Just before a lone push of $j$ the height is $d^-(j)$. Just after
a lone pop at $i$ it is $d^+(i)$. A push and its matching pop
have these heights equal by nesting. At a coincidence both
degrees count the sites strictly between the two sites in contact.
Thus $d^+(i)=d^-(\pi(i))$ and every contact has its prescribed
image.

Move the letter at $i$ to $\pi(i)$ when changing from
$a<\bar d$ to $\bar d<a$. Each bar contributes
$d^+(i)=d^-(\pi(i))$ attack inversions, and each contact keeps
its bit. All other comparisons agree by adjacency. The reverse
change uses $\pi^{-1}$ on the same $T$.

Use the attack total and contact bits as grade and give a filling
with $q$ bars sign $(-1)^q$. The reverse change just constructed
gives $\alpha:L\to R$. On the left toggle the last occurrence
of $c_0$ or $\bar d$ between those letters if either occurs.
On the right toggle the first occurrence of $\bar d$ or $b$.
For a pair of letters from $\{c_0,\bar d\}$ on the left,
the earlier letter decides the comparison, so toggling the
last occurrence preserves it. For a pair from $\{\bar d,b\}$
on the right, the later letter decides, so we toggle the first
occurrence. Comparisons with other letters are unchanged.
Both toggles $\beta,\beta'$ reverse sign.

Let $X$ be the fillings using only $a,b$ on the left and $Y$
those using only $c_0,a$ on the right. We have bijections
\[
 \alpha:L^+\longrightarrow R^+,\qquad
 \beta'\alpha\beta:L^+\setminus X\longrightarrow R^+\setminus Y .
\]
Indeed $\beta$ takes $L^+\setminus X$ onto $L^-$ and $\beta'$
takes $R^-$ onto $R^+\setminus Y$. Cancelling the second
bijection against the first gives $X\to Y$. Relabel the two
letters in each family by $0,1$ in order. Their counts are
$r,s$ in $X$ and $s,r$ in $Y$.
\end{proof}

\begin{claim}\label{cl:forcedcontacts}
For fixed heights arising from a tree, remove both sites of
every contact, keeping all other coordinates and the threshold
$N$. Any bijection on the remaining bits that interchanges
multiplicities and preserves the number of attack inversions
extends by restoring every removed pair as $10$ to a bijection
of tree codes preserving the heights and attack inversion count
and exchanging the two bit counts.
\end{claim}
\begin{proof}
A contact forces its left bit to be one and its right bit zero.
No site can therefore belong to two contacts. Remove a contact
at $x,x+N$. A site outside this interval contributes no attack
inversion with either endpoint. Each intervening site attacks
both and contributes exactly once, with the $1$ if it is zero
and with the $0$ otherwise. Thus the removed contribution is
independent of the other bits. Repeat with the remaining sites.
Each removal takes one of each bit and the same contributions
return in reverse order.
\end{proof}

\begin{proposition}\label{prop:box}
There is a bijection between parallelogram polyominoes of boxes
$m\times n$ and $n\times m$ preserving area and bounce. The bijection
preserves the entire sequence $(h_i)_{0\le i<N}$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:box}]
For $m=n$ use the identity. Otherwise remove the contacts by
Claim~\ref{cl:forcedcontacts}. In rank order split at gaps of
at least $N$. No attack joins distinct groups. In each group
use the first applicable rule.
\begin{enumerate}
\item If the counts agree, keep the word. If it is constant, complement it.
\item For a nonconstant word with unequal counts, if reversal preserves
the attack relation, reverse and complement the word. A pair reads $10$
exactly when its reflected pair reads $10$ after this operation.
\item Otherwise use $\gamma$ of Lemma~\ref{lem:bits} when
there are fewer ones and its inverse when there are fewer zeros.
\end{enumerate}
The coordinates determine the groups and the reversal test.
Exchanging the counts selects the inverse rule on return.
Restore the contacts. The preorder now has $n-1$ ones and $m-1$ zeros.
The heights and attack total are unchanged, so \eqref{eq:tree}
preserves bounce and area. Reconstruct the tree and paths.
\end{proof}

\begin{remark}
The paths \texttt{NNNENNEEE} and \texttt{ENNENEENN} bound a
$4\times5$ polyomino with heights $0001111$. Underline the
contact in preorder. In either direction remove it, act on the
two groups in rank order, and restore it.
\[
 00\underline{10}110\ \longleftrightarrow\ (00,110)
 \ \longleftrightarrow\ (11,100)\ \longleftrightarrow\ 11\underline{10}100 .
\]
Complement the first group and reverse and complement the second.
The new paths are \texttt{NEEENNNEE} and \texttt{EEEENENNN}.
Both regions have area $10$ and bounce $12$.
\end{remark}

\clearpage
\phantomsection

\end{document}